\documentclass[11pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{booktabs,array}
\usepackage{needspace}
\usepackage{enumitem}
\usepackage[margin=1.15in]{geometry}
\usepackage[hidelinks]{hyperref}
\usepackage[capitalise,nameinlink]{cleveref}
\usepackage{microtype}

\numberwithin{equation}{section}

\theoremstyle{plain}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}

\newtheorem{conjecture}[theorem]{Conjecture}
\newtheorem{hypothesis}[theorem]{Hypothesis}
\newtheorem*{theoremA}{Theorem A}
\newtheorem*{theoremB}{Theorem B}
\newtheorem*{theoremC}{Theorem C}
\newtheorem*{theoremD}{Theorem D}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}

\AddToHook{env/proposition/begin}{\crefalias{theorem}{proposition}}
\AddToHook{env/lemma/begin}{\crefalias{theorem}{lemma}}
\AddToHook{env/corollary/begin}{\crefalias{theorem}{corollary}}
\AddToHook{env/claim/begin}{\crefalias{theorem}{claim}}
\AddToHook{env/conjecture/begin}{\crefalias{theorem}{conjecture}}
\AddToHook{env/definition/begin}{\crefalias{theorem}{definition}}
\AddToHook{env/remark/begin}{\crefalias{theorem}{remark}}
\AddToHook{env/example/begin}{\crefalias{theorem}{example}}
\crefname{conjecture}{Conjecture}{Conjectures}
\crefname{claim}{Claim}{Claims}
\crefname{hypothesis}{Hypothesis}{Hypotheses}
\AddToHook{env/hypothesis/begin}{\crefalias{theorem}{hypothesis}}

\newcommand{\N}{\mathbb{N}}
\newcommand{\Z}{\mathbb{Z}}
\newcommand{\Q}{\mathbb{Q}}
\newcommand{\R}{\mathbb{R}}
\newcommand{\CC}{\mathbb{C}}
\newcommand{\T}{\mathbb{T}}           
\newcommand{\eps}{\varepsilon}
\newcommand{\dist}[1]{\lVert #1\rVert} 
\newcommand{\abs}[1]{\lvert #1\rvert}
\newcommand{\Ac}{\mathcal{A}}          
\newcommand{\Sob}{\mathcal{S}}         
\newcommand{\ind}{\mathbf{1}}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\SL}{\mathrm{SL}}
\newcommand{\PGL}{\mathrm{PGL}}
\newcommand{\GL}{\mathrm{GL}}
\newcommand{\vol}{\operatorname{vol}}
\newcommand{\inj}{\operatorname{inj}}
\newcommand{\lcm}{\operatorname{lcm}}
\DeclareMathOperator{\E}{\mathbb{E}}

\makeatletter
\renewcommand{\@settitle}{%
  \begin{center}\fontsize{14}{17}\selectfont\bfseries\@title\par\end{center}}
\renewcommand{\l@part}{\@tocline{-1}{6pt plus1pt}{0pt}{}{\bfseries}}
\makeatother
\hypersetup{bookmarksnumbered=true,bookmarksopen=false,pdflinkmargin=0.35pt}

\newcommand{\statementspace}{\Needspace{4\baselineskip}}
\AddToHook{env/theorem/before}{\statementspace}
\AddToHook{env/proposition/before}{\statementspace}
\AddToHook{env/lemma/before}{\statementspace}
\AddToHook{env/corollary/before}{\statementspace}
\AddToHook{env/claim/before}{\statementspace}
\AddToHook{env/definition/before}{\statementspace}
\AddToHook{env/remark/before}{\statementspace}
\AddToHook{env/example/before}{\statementspace}
\AddToHook{env/conjecture/before}{\statementspace}
\AddToHook{env/hypothesis/before}{\statementspace}

\title[Square-root progression discrepancy]{Sign sequences with square-root progression discrepancy:\\ counts, local laws and a vector solution}
\author{Dev Pratap Singh}
\date{27 December 2026}

\hypersetup{pdfauthor={Dev Pratap Singh},pdftitle={Sign sequences with square-root progression discrepancy: counts, local laws and a vector solution}}
\begin{document}

\begin{abstract}
Can a single infinite sequence of signs have sums bounded in absolute
value by $C\sqrt d$ on every finite arithmetic progression of step $d$?
This case of Erd\H{o}s's Problem~177 remains open. For fixed $C\ge1$, let
$\Ac_N(C)$ be the set of sign words of length $N$ satisfying this bound on
all their internal progressions. We prove that
\[
   \log\max\{1,\abs{\Ac_N(C)}\}
   \le K_C N\exp\!\bigl(-a(\log\log N)^2\bigr)
   \qquad (N\ge3)
\]
for an absolute $a>0$. The proof combines a sieve on rational arcs with
effective equidistribution and a recursive count of short blocks.

Following a construction proposed by Davis, we prove the square-root bound
for unit vectors. For each integer $k\ge2$ we construct consistent sign laws
on sets of at most $k$ sites. Their common correlation kernel has sum
$O(d\log(2k))$ over pairs of sites in any progression of step $d$.
The logarithm is necessary near square-wave rotation covariances.
We characterize the uniform lower bounds on arc mass at dyadic scales
allowed by the spectral moment condition and prove a rigidity theorem
for each fixed finite set of primes.
\end{abstract}

\maketitle
\setcounter{tocdepth}{1}
\vspace{-11pt}
\begingroup
\fontsize{9.5}{10.5}\selectfont
\tableofcontents
\endgroup
\clearpage

\section{Introduction}\label{sec:intro}

\subsection{The endpoint question}
Fix a common difference $d$. Along each residue class modulo $d$, we want
the number of plus signs and the number of minus signs in any finite interval
to differ by at most $C\sqrt d$. The difficulty is to do this for every $d$
with the same sequence of signs.

For $x=(x_n)_{n\ge0}$ with $x_n\in\{-1,1\}$, write
\begin{equation}\label{eq:Dx}
  D_x(d)=\sup_{a\ge0,\ m\ge1}\Bigl|\sum_{j=0}^{m-1}x_{a+jd}\Bigr| .
\end{equation}
Erd\H{o}s asked how slowly a bound for $D_x(d)$ can grow
\cite{Erdos1973,ErdosGraham1979,ErdosGraham1980,Bloom177}.
Roth's theorem \cite{Roth1964} gives $D_x(d)\ge c\sqrt d$ for infinitely many
$d$ for each $x$. In the other direction, Korsky \cite{Korsky2026} showed that
$\sum_{d\ge1}g(d)^{-2}<\infty$ suffices for a coloring with $D_x(d)=O(g(d))$.
Thus every exponent greater than $1/2$ is attainable. At $g(d)=\sqrt d$
the series becomes the harmonic series.

\emph{Endpoint question.} Is there a finite $C$ and a sequence $x$ with
$D_x(d)\le C\sqrt d$ for all $d\ge1$?

For $H\colon\N\to(0,\infty)$, let $\Ac_N(H)$ be the set of sign words
$x=(x_0,\ldots,x_{N-1})$ such that
\begin{equation}\label{eq:AN}
 \Bigl|\sum_{j=0}^{m-1}x_{a+jd}\Bigr|\le H(d)
 \qquad(a\ge0,\ d,m\ge1,\ a+(m-1)d<N).
\end{equation}
Write $\Ac_N(C)=\Ac_N(C\sqrt{\cdot})$. For fixed $C$, the existence question
is equivalent to asking whether $\Ac_N(C)$ is nonempty for every $N$.
Indeed, every prefix of an admissible word is admissible, so compactness
gives an infinite sequence as soon as arbitrarily long words exist.

How many admissible words can there be? Theorem~A gives an upper bound,
but it leaves open whether any words survive at arbitrarily large lengths.
We also ask what happens when signs are replaced by unit vectors (Theorem~B),
which correlations can be realized by consistent laws on small sets of sites
(Theorem~C), and how varied the blocks of an infinite signing would have to
be (Theorem~D).

\subsection{Results}
Throughout, $\T=\R/\Z$, $e(t)=\exp(2\pi i t)$ and $\dist{t}$ is the distance from $t$ to $\Z$.

\begin{theoremA}[Counting endpoint words]
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2em]
\item For every positive nondecreasing $H$, with $B=\sum_{d\le\sqrt N}(d+H(d)^2)^{-1}$,
 \[\log\max(1,\abs{\Ac_N(H)})\ll \frac{N}{1+B},\]
 with an absolute implied constant \textup{(\cref{thm:general-H})}. At $H(d)=C\sqrt d$ this is
 $O((1+C^2)N/\log(2N))$.
\item For every $C\ge1$ and $\nu>0$, $\log\max(1,\abs{\Ac_N(C)})\ll_{C,\nu}N(\log N)^{-2+\nu}$
 \textup{(\cref{thm:two-logs})}.
\item For every $C\ge1$ and $A>0$, $\log\max(1,\abs{\Ac_N(C)})\ll_{C,A}N(\log N)^{-A}$
 \textup{(\cref{thm:all-logs})}.
\item There is an absolute $a>0$ and, for each $C\ge1$, a constant $K_C$ with
 \[\log\max(1,\abs{\Ac_N(C)})\le K_C\,N\exp\bigl(-a(\log\log N)^2\bigr)\qquad(N\ge3)\]
 \textup{(\cref{thm:main-count})}.
\end{enumerate}
\end{theoremA}

At the square root, the previous estimate in \cite[\S7.2]{Ivaj1} was
$O_C(N\log\log N/\log N)$ for the logarithm of the count. Part~(i) removes
the factor $\log\log N$. Part~(iv) saves more than any fixed power of
$\log N$, although its right side is still $N^{1-o(1)}$.

Suppose we know a word up to a small number of errors. How much information
do we need to recover it? Listing all the error positions costs too much. We partition the words
into classes of small Hamming diameter and refine the classes by sampling
short blocks. In the last refinement, we record separately the few blocks
on which a word differs substantially from a representative. Each such block
is itself admissible, so the same counting problem reappears at a shorter length.

Parts~(i) and~(ii) use Fourier analysis, continued fractions and elementary
probability. For parts~(iii) and~(iv) we need a twisted correlation estimate
uniform in the shift (\cref{prop:twisted,prop:dilated}). The effective
equidistribution theorem of Lindenstrauss, Mohammadi and Wang
\cite[Theorem~1.1]{LMW} gives the estimate away from an exceptional rational
case, which we treat using the Weil bound. Sieving the denominators in
part~(iv) removes the contributions from small nonzero rational shifts.
The resulting thresholds are too large for numerical use.

\begin{theoremB}[A vector solution, \cref{thm:vector-measure,cor:vector-sums}]
There is a symmetric nonatomic Borel probability $\sigma$ on $\T$, supported on a compact set of
badly approximable numbers, such that
\[\int_{\T}\dist{dt}^{-2}\,d\sigma(t)\le C_0\,d\qquad(d\ge1).\]
The support can be chosen with Hausdorff dimension arbitrarily close to $1$. Consequently the unit
vectors $v_n(t)=(\cos2\pi nt,\sin2\pi nt)$ in $L^2(\sigma;\R^2)$ satisfy
$\bigl\|\sum_{j<m}v_{a+jd}\bigr\|\ll\sqrt d$ for all $a\ge0$ and $d,m\ge1$.
\end{theoremB}

Davis proposed Theorem~B and its proof strategy in a working draft of
12~December 2026 \cite{DavisVectorDraft}. We give the details, including the
Fourier decay needed for the local sign laws. The exponent is optimal in
any Hilbert space (\cref{prop:vector-optimal}). No stationary finite-valued
process has spectral measure $\sigma$ (\cref{cor:bsw}).

The Gram matrix of these vectors is stationary, positive semidefinite and
has unit diagonal. Its progression sums have the required second-moment
bound. To distinguish signs from vectors, we can ask whether the entries of
this matrix, or of another kernel with a comparable bound, are correlations of signs on small sets.

\begin{theoremC}[Local sign laws, \cref{thm:local-laws,thm:lower-bound-local}]
For each integer $k\ge2$ there is a real even positive semidefinite kernel $G$ on $\Z$ with $G(0)=1$ such
that every set of at most $k$ sites carries a law of unbiased signs with pair correlations
$G(i-j)$, these laws are stationary and agree on overlaps, and every finite progression $P$ of step
$d$ has $\sum_{i,j\in P}G(i-j)\ll d\log(2k)$ with an absolute constant. The factor $\log k$ cannot be
removed for kernels within $O(1/k)$ of a square-wave rotation covariance on $\abs h<k$.
\end{theoremC}

These laws give every pattern positive probability. They control the second
moment of a progression sum on at most $k$ sites, whereas the endpoint
question asks for a bound on every sum in one infinite sequence.

\Cref{sec:arc-tests} tests the resulting spectral measures against the
arc-product inequality in \cite{DavisArcMass}. For instance, among probabilities
$\xi$ satisfying the inverse-square bound of Theorem~B, the requirement
that every arc of length $2^{-j}$ have mass at least $cb_j$ for all $j\ge1$
is feasible for some $c>0$ exactly when $\sum_{j\ge1}4^jb_j<\infty$
(\cref{prop:dyadic-profile}, with $b_j\ge0$). This separates what the
moment condition permits from the question of realizing a measure by signs.

\begin{theoremD}[Rigidity for a finite set of primes, \cref{thm:rigidity-finite,cor:aligned-blocks}]
Let $\mu$ be a probability on $\T$ with $\int\dist{d\theta}^{-2}d\mu(\theta)\le K_0d$ for all $d\ge1$, and
let $S$ be a nonempty finite set of primes, $P=\prod_{p\in S}p$. Then $\mu$ is carried by countably many compact
sets, each meeting every coset of $\Z[1/P]/\Z$ in at most one point. For an endpoint sequence $x$ and
each fixed $S$ there are $c,\rho>0$ such that, for every $q$ composed of primes in $S$ and every
$b\ge0$, the aligned blocks $(x_{b+qj},\dots,x_{b+qj+q-1})$, $j\ge0$, cannot be covered by fewer than
$c\sqrt q$ Hamming balls of radius $\rho q$.
\end{theoremD}

In particular, at lengths $q$ with prime factors in $S$, one cannot build
an endpoint sequence from a bounded list of blocks even if a small proportion
of the signs in each block may be changed. The fixed set of primes matters.
We conjecture uniform orthogonality to multiplicative functions
$f$ satisfying $\abs{f(n)}\le1$ for all $n$
(\cref{conj:uniform-orth}) and prove it under a hypothesis on the full
projective rational Hecke relation (\cref{hyp:hecke,prop:conditional}).
The missing step is described in \cref{r:rem-missing}.

\subsection{Relation to prior work}
The principal contributions are the counting bounds in Theorem~A and the
local laws and matching lower bound near square-wave rotations in Theorem~C.
For fixed nondecreasing $H$ with $B\to\infty$, Theorem~A(i) improves the
$O(N\log B/B)$ estimate of \cite[\S7.2]{Ivaj1} to $O(N/B)$. The closest
results we found to Theorem~C concern unit-diagonal matrices and rounding
over a cube of biases \cite{Ivaj1}. Here a single kernel must supply consistent
joint laws on all sets of at most $k$ sites.

We claim no priority for the vector endpoint or the finite-prime rigidity
argument. Theorem~B follows the approach in \cite{DavisVectorDraft}.
For Theorem~D, Davis's draft \cite{DavisRational} gives a dimension bound
for the span of aligned blocks. Our formulation gives a covering bound in
Hamming distance. \Cref{sec:prior} describes the overlap and the distinction
between a fixed finite set of primes and all primes.

\subsection{Reading guide}
Part~I proves Theorem~A and can be read independently. Part~II constructs
the measure of Theorem~B, uses it to prove Theorem~C and examines arc
masses. Part~III derives Theorem~D directly from the spectral moment
condition. \Cref{sec:verification} lists the finite checks and the precise
scope of the Lean proofs.

\section{Prior work}\label{sec:prior}

\subsection{The problem and the exponent}
In 1966 Erd\H{o}s \cite[p.~137]{Erdos1966} reported independent constructions
by Cantor, Schreiber, Straus and himself giving $h(d)\le c^d d!$. Erd\H{o}s returned to the question in \cite{Erdos1973} and
with Graham in \cite{ErdosGraham1979,ErdosGraham1980}. The problem is listed
as Problem~177 in Bloom's database \cite{Bloom177}. Beck and Spencer
\cite{BeckSpencer1984} obtained, for each cutoff $D\ge2$, discrepancy $O(\sqrt d(\log D)^{7/2})$ for
all steps $d\le D$, and Beck \cite{Beck2017} obtained $h(d)\ll_\eps d^{8+\eps}$
for all $d$. For positive $g$ with $V^2=\sum_dg(d)^{-2}<\infty$, Korsky
\cite[Theorem~1.1]{Korsky2026} gives a single coloring with $D_x(d)\le CVg(d)$.

For the lower bound, Roth \cite{Roth1964} finds in every two-coloring of
$\{1,\dots,N\}$ a progression with step $d\le\sqrt N$ and discrepancy
$\gg N^{1/4}$. Since $\sqrt d\le N^{1/4}$, this gives the square-root
obstruction. If each $D_x(d)$ is finite, these steps must be unbounded as
$N\to\infty$. If $D_x(d)=\infty$ for some $d$, then $D_x(rd)=\infty$
for every $r\ge1$, since a progression of step $d$ splits into at most
$r$ progressions of step $rd$ \cite[p.~1]{Korsky2026}.

\subsection{Recent work on the endpoint}
The following comparisons concern public notes and working drafts available
in December 2026.

\emph{Entropy and counting.}
Davis \cite{DavisCollection} showed that for positive nondecreasing $g$ the
constraint $D_x(d)\le Cg(d)$ permits positive entropy for some $C$ exactly when
$\sum_d g(d)^{-2}<\infty$. A key step is the spectral test
$\int\dist{dt}^{-2}d\mu\le2\pi^2C^2g(d)^2$ for the coordinate spectral measure
of a stationary law obeying this constraint. The finite estimate in the same
collection gives $\log\max(1,\abs{\Ac_N(H)})=O(N(\log B)^2/B)$ for large $B$.
We use its continued-fraction estimate in \cref{lem:nohit}.
For fixed nondecreasing $H$ with $B\to\infty$, the triangular predictor
in \cite[\S7.2]{Ivaj1} gives $O(N\log B/B)$. At $H(d)=C\sqrt d$ these
estimates are $O_C(N(\log\log N)^2/\log N)$ and $O_C(N\log\log N/\log N)$,
respectively. The same repository \cite{Ivaj1} proves that every block of
$211$ signs contains a progression of step $d\le11$ with absolute sum
at least $3\sqrt d$.

\emph{Vectors and signs.}
Davis's draft \cite{DavisVectorDraft} of 12~December proposes a measure on
numbers with bounded continued-fraction digits, with dimension arbitrarily
close to one and inverse-square moments $O(d)$. Its argument estimates
whole shells of denominators and removes cylinders at overloaded denominators.
It also treats the converse and the optimal exponent.
\Crefrange{sec:vector}{sec:v:construction} give the full argument used here.
A later note in the same collection \cite{DavisArcMass} bounds the product of
arc masses from below for finite sign words. We examine this condition in \cref{sec:arc-tests}.

\emph{Rigidity.}
The draft \texttt{BLOCKS.md} \cite{DavisRational} uses
\cite[Theorem~1.1]{Lindenstrauss2006} to bound the dimension spanned by
aligned blocks of length $M$ from below by $c\sqrt M$ when the prime factors
of $M$ lie in a fixed finite set. The companion draft \texttt{RATIONAL.md}
states the dimension bound for all $M$ and gives an approximation
estimate for stationary laws. Its argument requires an extension of
\cite[Theorem~7.1]{Lindenstrauss2006} that we have been unable to justify
(\cref{r:rem-missing}). Davis \cite{DavisCollection} also proves uniform
orthogonality to each fixed automatic sequence and a fixed-step theorem
for automatic sequences.

\subsection{Tools}
The vector construction rests on the theory of continued-fraction Cantor sets and congruence counting:
Bourgain--Kontorovich \cite{BourgainKontorovich} (minor arcs for Zaremba's problem, and the dimension
$\delta_A\to1$), Magee--Oh--Winter \cite{MageeOhWinter} (renewal and congruence counting for Schottky
semigroups, based on Bourgain--Gamburd--Sarnak \cite{BGS}), Selberg's theorem in the form of property
$(\tau)$ \cite[Theorem~2.12, Definition~2.14]{Lubotzky}, and the Weil--Estermann bound for Kloosterman
sums \cite{Weil1948,Estermann1961}, \cite[Corollary~11.12]{IwaniecKowalski}. Fourier decay of
measures on badly approximable numbers goes back to Kaufman \cite{Kaufman1980} and Queff\'elec--Ramar\'e
\cite{QueffelecRamare}; we use Jordan--Sahlsten \cite[Corollary~1.4]{JordanSahlsten}. For the inverse-square moment we also need upper bounds on the mass of $qx$
near zero, down to scale $1/q$, uniformly in $q$. The consequence for stationary
processes uses Borichev--Sodin--Weiss \cite[Theorem~3]{BSW}.

Tao \cite{TaoEDP} proved that for every sequence of unit vectors the norms of
the sums over $d,2d,\dots,md$ are unbounded as $d$ and $m$ vary.
This is consistent with Theorem~B, whose bound grows with $d$.

The rigidity results follow the method of Einsiedler--Fishman--Shapira \cite{EFS}, who push measures
along the geodesic flow and apply Lindenstrauss's theorem; here invariance is replaced by the moment
bound. The passage from disjointness of dilations to orthogonality with multiplicative functions is the
K\'atai--Bourgain--Sarnak--Ziegler criterion \cite{Katai1986,BSZ}, used in a spectral form by el
Abdalaoui, Lema\'nczyk and de la Rue \cite{ALR}. El Abdalaoui and Nerurkar \cite{AbdalaouiNerurkar}
study M\"obius disjointness for systems in which every invariant measure has singular spectrum.
The singularity result of \cite{DavisCollection} concerns the spectral measure of the coordinate
function. It does not by itself establish the hypothesis on the full dynamical spectrum.

\part*{Part I. Counting endpoint words}

\section{Word counts: setup and the continued-fraction input}\label{sec:counting-setup}

\subsection{Words and envelopes}
Throughout this part $N\ge2$ is an integer, positions are indexed by $[0,N)=\{0,1,\dots,N-1\}$, and all logarithms are natural. For a function $H\colon\N\to(0,\infty)$ let
\[
 \Ac_N(H)=\Bigl\{x\in\{-1,1\}^{N}:\ \Bigl|\sum_{j=0}^{m-1}x_{a+jd}\Bigr|\le H(d)\ \text{ whenever } a\ge0,\ d,m\ge1,\ a+(m-1)d<N\Bigr\},
\]
and $\Ac_N(C)=\Ac_N(C\sqrt{\cdot})$ for a constant $C\ge1$. Every contiguous subword of a word in $\Ac_N(H)$ of length $n$ lies in $\Ac_n(H)$, because its internal progressions are internal progressions of the whole word. If $x,x'\in\Ac_N(H)$ we call
\[
 y=\tfrac12(x-x')\in\{-1,0,1\}^N
\]
a \emph{difference}. Its support is the set where $x$ and $x'$ disagree, so $\abs{\supp y}=\|y\|_2^2$ is the Hamming distance, and every progression sum of $y$ of step $d$ is at most $H(d)$ in absolute value.

On the circle $\T=\R/\Z$ we use Haar probability measure, write $e(t)=\exp(2\pi it)$, $\dist{t}$ for the distance from $t$ to the nearest integer, and $\widehat f(n)=\int_\T f(t)e(-nt)\,dt$. For a real vector $y$ indexed by $[0,N)$ put $P_y(t)=\sum_{i}y_ie(it)$, so $\int_\T\abs{P_y}^2=\|y\|_2^2$. We write $\tau(n)$ for the number of divisors of $n\ge1$ (and $\tau(-n)=\tau(n)$), $\varphi$ for Euler's function, $\mu_{\mathrm M}$ for the M\"obius function, $\omega(n)$ for the number of distinct prime factors, and
\[
 c_q(h)=\sum_{\substack{r\bmod q\\(r,q)=1}}e(hr/q),\qquad \abs{c_q(h)}\le\sum_{t\mid (q,h)}t ,
\]
for the Ramanujan sum; the bound follows from $c_q(h)=\sum_{t\mid(q,h)}t\,\mu_{\mathrm M}(q/t)$. We use $\tau(n)\ll_\eta n^\eta$ for every $\eta>0$. The \emph{Fej\'er kernel} of order $J\ge1$ is
\[
 K_J(t)=\frac1J\Bigl|\sum_{j=0}^{J-1}e(jt)\Bigr|^2=\sum_{\abs h<J}\Bigl(1-\frac{\abs h}{J}\Bigr)e(ht)\ \ge0,
\qquad K_J(t)\ge \frac{4J}{\pi^2}\ \text{ if } \dist t\le\frac1{2J},
\]
the last inequality because $\abs{\sin(\pi Jt)/\sin(\pi t)}\ge 2J/\pi$ for $\dist t\le 1/(2J)$.

The \emph{cost} of a partition into nonempty \emph{cells} is the logarithm of the number of cells. We assign cost zero to the empty partition. In proving an upper bound for a count we may always assume that the family is nonempty. If every cell has at most $Z$ elements then the set has at most $\exp(\text{cost})\cdot Z$ elements. We shall repeatedly encode words by short records; the following form of the binomial estimate covers all such records. For integers $0\le s\le n$,
\begin{equation}\label{eq:c-binomial}
 \log\sum_{j\le s}\binom nj 3^j\le s\log\frac{3en}{s}\qquad(s\ge1),
\end{equation}
which follows from $\sum_{j\le s}\binom nj 3^j\le (3en/s)^s$.

\subsection{Elementary analytic inputs}

\begin{lemma}\label{lem:c-fejer}
There is an absolute $C_*$ such that for every integer $L\ge1$ and every $u\in\T$,
\[
 \min\bigl(L^2,\dist u^{-2}\bigr)\le \frac{C_*}{L}\sum_{m=1}^{L}\Bigl|\sum_{j=0}^{m-1}e(ju)\Bigr|^2 .
\]
\end{lemma}

\begin{proof}
Write $S_m(u)=\sum_{j<m}e(ju)$. If $L\le 8$ the right side is at least $C_*/8$ (from $m=1$) and the left side at most $64$. Let $L>8$. If $\dist u\le 1/L$, then for $L/4\le m\le L/2$ we have $m\dist u\le1/2$, so $\abs{S_m(u)}=\abs{\sin(\pi m u)/\sin(\pi u)}\ge 2m/\pi\ge L/(2\pi)$; there are at least $L/4-1\ge L/8$ such $m$, so the average is $\ge L^2/(32\pi^2)$. If $\dist u>1/L$, then $\abs{S_m(u)}^2\ge \sin^2(\pi m u)/(\pi\dist u)^2$ and
\[
 \sum_{m=1}^L\sin^2(\pi mu)=\frac L2-\frac12\sum_{m=1}^L\cos(2\pi mu)\ge\frac L2-\frac1{2\abs{\sin\pi u}}\ge \frac L2-\frac1{4\dist u}\ge\frac L4,
\]
so the average is at least $1/(4\pi^2\dist u^2)$.
\end{proof}

\begin{lemma}[Parseval at one step]\label{lem:c-parseval}
Let $y$ be a real vector on $[0,N)$ all of whose progression sums of step $d$ are bounded in absolute value by $H(d)$, and put $L_d=\lfloor N/d\rfloor$. Then for $1\le d\le N$,
\[
 \int_\T \abs{P_y(t)}^2\min\bigl(L_d^2,\dist{dt}^{-2}\bigr)\,dt\le 2C_*\,N\,H(d)^2 .
\]
\end{lemma}

\begin{proof}
By \cref{lem:c-fejer} it suffices to show $\int\abs{P_y(t)S_m(dt)}^2\,dt\le 2NH(d)^2$ for $1\le m\le L_d$. The trigonometric polynomial $P_y(t)S_m(dt)$ has coefficient $\sum_{j<m,\ 0\le n-jd<N}y_{n-jd}$ at $e(nt)$. This is a sum of $y$ along consecutive terms of an internal progression of step $d$, hence bounded by $H(d)$, and it vanishes unless $0\le n<N+(m-1)d\le 2N$. Parseval gives the claim.
\end{proof}

\begin{lemma}[Two grids of reduced fractions]\label{lem:c-grid}
Let $d\ne b$ be positive integers, $g=(d,b)$, $\theta\in\T$ and $\Delta>0$. The number of pairs of reduced fractions $a/d$, $a'/b$ modulo one with $\dist{a'/b-a/d-\theta}\le\Delta$ is at most $2db\Delta+g\,\ind_{\mathcal E}$, where $\mathcal E$ is the event that at least one such pair exists. If $\theta=0$ the bound is $2db\Delta$.
\end{lemma}

\begin{proof}
As $(a,a')$ runs over all residues modulo $d$ and $b$, the difference $a'/b-a/d=(a'd-ab)/(db)$ runs over the grid $(g/db)\Z/\Z$, each point exactly $g$ times. Restricting to reduced numerators only lowers multiplicities. An interval of length $2\Delta$ meets at most $2\Delta db/g+1$ grid points. If $\mathcal E$ fails, there are no reduced pairs to count. If $\theta=0$, the point $0$ is excluded because distinct reduced fractions with distinct denominators never coincide, and the interval minus its centre meets at most $2\Delta db/g$ grid points.
\end{proof}

\begin{lemma}[Bernstein's inequality]\label{lem:c-bernstein}
Let $X_1,\dots,X_n$ be independent real random variables with $\E X_j=0$, $\abs{X_j}\le M$ and $\sum_j\E X_j^2\le\sigma^2$. Then for $s>0$,
$\Pr(\sum_jX_j\ge s)\le\exp\bigl(-s^2/(2\sigma^2+2Ms/3)\bigr)$.
\end{lemma}

This is classical. We shall use it in the following form: there is an absolute $C_B$ such that for every $F\ge1$, outside an event of probability at most $2e^{-F}$,
\begin{equation}\label{eq:c-bern-form}
 \Bigl|\sum_j X_j\Bigr|\le C_B\bigl(\sigma\sqrt F+MF\bigr).
\end{equation}
Indeed with $s=C_B(\sigma\sqrt F+MF)$ one has $s^2\ge C_B^2\sigma^2F$ and $s\ge C_BMF$, so $s^2/(2\sigma^2+2Ms/3)\ge\min(s^2/(4\sigma^2),3s/(4M))\ge F$ once $C_B\ge2$.

\begin{lemma}[Counting along a tree]\label{lem:c-tree}
Suppose a finite set $\mathcal F$ is split recursively: each node $v$ of a rooted tree is a subset of $\mathcal F$ (the root being $\mathcal F$), the children of a node partition it, an internal node $v$ has at most $b(v)$ children, and every leaf has at most $Z$ elements. Then $\abs{\mathcal F}\le Z\max_\pi\prod_{v\in\pi}b(v)$, the maximum over root-to-leaf paths $\pi$ (internal nodes only).
\end{lemma}

\begin{proof}
By induction from the leaves, $\abs v\le b(v)\max_{w\text{ child of }v}\abs w$.
\end{proof}

\subsection{The continued-fraction input}

The next lemma is the probabilistic input behind all of our counting results. It is the same estimate as the no-hit lemma in the finite counting theorem of \cite{DavisCollection}; we include a complete proof because the constants matter below.

\begin{lemma}[No-hit lemma]\label{lem:nohit}
Let $(v_d)_{d\ge1}$ be positive, nonincreasing, with $dv_d\le1$. For $Q\ge1$ put $B_Q=\sum_{d\le Q}v_d$. If $B_Q\ge 8$ and $M\ge8$, then
\[
 \Bigl|\bigl\{t\in\T:\ \dist{dt}>v_d/M\ \text{ for all }1\le d\le Q\bigr\}\Bigr|\le 2\exp\Bigl(-\frac{B_Q}{384\,M}\Bigr).
\]
\end{lemma}

\begin{proof}
Let $t\in(0,1)$ be uniformly distributed; rational $t$ form a null set. Write $t=[0;a_1,a_2,\dots]$, let $p_n/q_n$ be the convergents ($q_{-1}=0$, $q_0=1$) and $\mathcal F_n=\sigma(a_1,\dots,a_n)$. Given $a_1,\dots,a_n$ write $t=(p_n+zp_{n-1})/(q_n+zq_{n-1})$ with $z=[0;a_{n+1},a_{n+2},\dots]\in[0,1)$. The Jacobian of $z\mapsto t$ is $(q_n+zq_{n-1})^{-2}$, so conditionally on $\mathcal F_n$ the variable $z$ has density proportional to $(1+rz)^{-2}$, $r=q_{n-1}/q_n\in[0,1]$. Since $\int_0^x(1+rz)^{-2}dz=x/(1+rx)$,
\begin{equation}\label{eq:c-cf-tail}
 \Pr(a_{n+1}\ge h\mid\mathcal F_n)=\Pr(z\le 1/h\mid \mathcal F_n)=\frac{1+r}{h+r}\ \ge\frac1h\qquad(h\in\Z,\ h\ge1).
\end{equation}

\emph{Occupation of scales.} For $j\ge1$ put $L_j=4^j$ and let $n_j$ be the last index with $q_{n_j}<L_j$. Let $\mathcal G_j$ be the $\sigma$-algebra generated by the events $\{n_j=n,\ (a_1,\dots,a_n)=\mathbf a\}$; each such atom equals $\{(a_1,\dots,a_n)=\mathbf a,\ a_{n+1}\ge h_1\}$ with $h_1=\lceil (L_j-q_{n-1})/q_n\rceil$. Let $I_j$ be the indicator that some $q_k$ lies in $[L_j,4L_j)$, i.e.\ that $q_{n_j+1}<4L_j$. On an atom of $\mathcal G_j$, with $u=L_j/q_n>1$, the conditional probability that $I_j=0$ is, by \eqref{eq:c-cf-tail},
\[
 \frac{h_1+r}{h_2+r}\le\frac{u+1}{4u}\le\frac12,\qquad h_2=\lceil 4u-r\rceil,\ h_1=\lceil u-r\rceil\le u-r+1 .
\]
The $\sigma$-algebras increase with $j$ and $I_j$ is $\mathcal G_{j+1}$-measurable: an atom of $\mathcal G_{j+1}$ reveals $a_1,\dots,a_{n_{j+1}}$ and the bound $q_{n_{j+1}+1}\ge 4L_j$, and $n_j\le n_{j+1}$. Put $w_j=L_jv_{4L_j}\in[0,1]$ and let $J$ be the largest $j$ with $4L_j\le Q$. Using $\tfrac12(1+e^{-w})\le e^{-w/4}$ for $0\le w\le1$ and conditioning successively,
\[
 \E\exp\Bigl(-\sum_{j\le J}w_jI_j\Bigr)\le e^{-A_0/4},\qquad A_0=\sum_{j\le J}w_j,
\]
hence $\Pr(\sum_jw_jI_j<A_0/8)\le e^{-A_0/8}$. By monotonicity, $\sum_{4L_j\le d<16L_j,\ d\le Q}v_d\le 12L_jv_{4L_j}=12w_j$, and $\sum_{d<16}v_d\le\sum_{d<16}1/d<4$, so $B_Q\le4+12A_0$ and $A_0\ge B_Q/24$. If $I_j=1$ and $q_k\in[L_j,4L_j)$ then $q_kv_{q_k}\ge L_jv_{4L_j}=w_j$, and distinct $j$ give distinct $k$. Hence on the event $\{\sum w_jI_j\ge A_0/8\}$,
\begin{equation}\label{eq:c-occupied}
 \sum_{k\ge1:\ q_k\le Q}q_kv_{q_k}\ge A_0/8 .
\end{equation}

\emph{Successes.} Call stage $k\ge1$ a success if $q_k\le Q$ and $a_{k+1}\ge h_k:=\lceil M/(q_kv_{q_k})\rceil$. A success produces a hit at $d=q_k$, because $\dist{q_kt}<1/q_{k+1}\le1/(a_{k+1}q_k)\le v_{q_k}/M$. Let $\pi_k=\Pr(\text{success at }k\mid\mathcal F_k)$; it is $\mathcal F_k$-measurable, and by \eqref{eq:c-cf-tail} and the bound $h_k\le \tfrac98 M/(q_kv_{q_k})$, valid as $M/(q_kv_{q_k})\ge M\ge8$, we have $\pi_k\ge q_kv_{q_k}/(2M)$ when $q_k\le Q$. The process
\[
 Z_k=\ind\{\text{no success at stages }1,\dots,k\}\exp\Bigl(\sum_{i\le k}\pi_i\Bigr)
\]
is a supermartingale for $(\mathcal F_{k+1})$, since $(1-\pi_k)e^{\pi_k}\le1$; hence $\E Z_{\lfloor Q\rfloor}\le1$. Since $q_k\ge k$, any stage with $q_k\le Q$ has $k\le\lfloor Q\rfloor$. On the event \eqref{eq:c-occupied}, $\sum_{k\le Q}\pi_k\ge A_0/(16M)$. Therefore the probability of no hit is at most
\[
 e^{-A_0/8}+e^{-A_0/(16M)}\le 2e^{-A_0/(16M)}\le 2\exp\bigl(-B_Q/(384M)\bigr).
\]
\end{proof}

\section{A bound for general envelopes}\label{sec:c-general}

\begin{theorem}\label{thm:general-H}
Let $H\colon\N\to(0,\infty)$ be nondecreasing and put
\[
 v_d=\frac1{d+H(d)^2},\qquad B=\sum_{d\le\sqrt N}v_d .
\]
Then, with an absolute implied constant,
\[
 \log\max\bigl(1,\abs{\Ac_N(H)}\bigr)\ll\frac{N}{1+B}.
\]
In particular $\log\max(1,\abs{\Ac_N(C)})\ll (1+C^2)N/\log(2N)$.
\end{theorem}

For $H(d)=C\sqrt d$ we have $v_d=1/((1+C^2)d)$ and $B\ge\log N/(2(1+C^2))$, which gives the second statement. For fixed $H$ with $B\to\infty$, the finite counting theorem of \cite{DavisCollection} gives $\exp(O(N(\log B)^2/B))$ for the same family, and \cite[\S7.2]{Ivaj1} gives $\exp(O(N\log B/B))$; \cref{thm:general-H} removes the remaining factor $\log B$. The argument uses two Fourier estimates at different scales. The first, through a projection, produces a centre that differs from the unknown word in relatively few places. The second uses a Fourier matrix with small off-diagonal entries to locate the discrepancies recursively without listing them.

Since $v_d$ is nonincreasing and $dv_d\le1$, \cref{lem:nohit} applies to $(v_d)$. If $B$ is bounded by an absolute constant $B_0$, the theorem is trivial, so we assume that $B$ is larger than a suitable absolute constant. Put $k=N/B$ and
\[
 L_d=\lfloor N/d\rfloor,\qquad W(t)=1+\sum_{d\le\sqrt N}v_d^2\min\bigl(L_d^2,\dist{dt}^{-2}\bigr).
\]

\subsection{A small exceptional set}
\begin{lemma}\label{lem:c-W}
For every difference $y$ of two words of $\Ac_N(H)$ we have $\int W\abs{P_y}^2\le C_WNB$ with $C_W$ absolute.
\end{lemma}
\begin{proof}
Apply \cref{lem:c-parseval} for each $d\le\sqrt N$ and use $v_d^2H(d)^2\le v_d$.
\end{proof}

For $0<\eps<1$ let $Q(\eps)$ be the largest $d\le\sqrt N$ with $2d/v_d\le N\eps$, or $0$ if there is none. Since $d/v_d=d^2+dH(d)^2$ increases with $d$, the condition holds exactly for $d\le Q(\eps)$.

\begin{lemma}\label{lem:c-Qeps}
If $N\eps\ge4$, then $\sum_{d\le Q(\eps)}v_d\ge B-2-\log(2/\eps)$.
\end{lemma}
\begin{proof}
For $Q(\eps)<d\le\sqrt N$ we have $v_d<2d/(N\eps)$; the sum of these bounds over $d\le X=\sqrt{N\eps/2}$ is at most $(X^2+X)/(N\eps)\le1$. For $X<d\le\sqrt N$ we use $v_d\le1/d$, whose sum is at most $1+\tfrac12\log(2/\eps)$.
\end{proof}

\begin{lemma}\label{lem:c-smallT}
There is an absolute $c_T>0$ with the following property. For $8\le M\le B$ let $T_M=\{t\in\T: W(t)<M^2\}$. Then $T_M$ is symmetric,
\[
 \abs{T_M}\le 2\exp(-c_TB/M),\qquad \int_{\T\setminus T_M}\abs{P_y}^2\le C_WNB/M^2
\]
for every difference $y$.
\end{lemma}

\begin{proof}
Symmetry holds because $W$ is even, and the second bound is \cref{lem:c-W} together with $W\ge M^2$ off $T_M$. Let $Q=Q(1/M)$; as $N/M\ge4$ for large $B$, \cref{lem:c-Qeps} gives $B_Q\ge B-2-\log(2M)\ge B/2$. For $d\le Q$ we have $L_d\ge N/(2d)\ge M/v_d$, so if $\dist{dt}\le v_d/M$ then $v_d^2\min(L_d^2,\dist{dt}^{-2})\ge M^2$ and $t\notin T_M$. Hence $T_M$ is contained in the no-hit set of \cref{lem:nohit}, of measure at most $2\exp(-B/(768M))$.
\end{proof}

\subsection{A Fourier matrix with small off-diagonal entries}
Fix a parameter $z$ with $z_0\le z\le B$, where $z_0$ is a large absolute constant fixed in \cref{sec:c-iter}, and put
\[
 \ell=\log z,\qquad \rho=\ell^{-4},\qquad \eps=\rho/B,\qquad D_0=\lceil\exp(c_0B)\rceil ,
\]
with a small absolute constant $c_0>0$. Note that $\ell\le\log B$. For $D_0\le d\le Q(\eps)$ let $A_d$ be the indicator of the union of the arcs $\dist{t-a/d}\le r_d$, $(a,d)=1$, with $r_d=\eps v_d/d$, and let
\[
 A=\sum_{D_0\le d\le Q(\eps)}A_d,\qquad \mu=\int_\T A,\qquad G_{ij}=\widehat A(i-j)/\mu\quad(0\le i,j<N).
\]
Since $r_d<1/(2d)$ the arcs with a fixed denominator are disjoint, so $\int A_d=2r_d\varphi(d)$.

\begin{lemma}\label{lem:c-G1}
For $B$ larger than an absolute constant, $G$ is a real positive semidefinite matrix and
\begin{align}
 &G_{ii}=1,\qquad \max_{i\ne j}\abs{G_{ij}}\le\gamma:=e^{-c_1B},\qquad \sum_{i}G_{ij}^2\le C_G/\rho, \label{eq:c-G1a}\\
 &y^{\mathsf T}Gy\le C_Gk\rho\quad\text{for every difference } y,\label{eq:c-G1b}
\end{align}
with absolute constants $c_1,C_G>0$.
\end{lemma}

\begin{proof}
\emph{Mass.} Clearly $\mu=2\eps\sum_d\varphi(d)v_d/d\le2\eps B=2\rho$. For the lower bound let $\Phi(X)=\sum_{d\le X}\varphi(d)/d$. From $1-\varphi(d)/d\le\sum_{p\mid d}1/p$ and $\sum_p p^{-2}<\pi^2/6-1$ we get $\Phi(X)\ge c'\lfloor X\rfloor$ with $c'=2-\pi^2/6$, while $\Phi(X)\le X$. Partial summation with the nonincreasing $v_d$ gives, for $Q=Q(\eps)$,
\[
 \sum_{D_0\le d\le Q}\frac{\varphi(d)}dv_d\ge c'\Bigl(D_0v_{D_0}+\sum_{D_0<d\le Q}v_d\Bigr)-(D_0-1)v_{D_0}\ge c'\sum_{D_0<d\le Q}v_d-1 .
\]
By \cref{lem:c-Qeps}, $\log(1/\eps)=O(\log B)$ and $\sum_{d\le D_0}v_d\le1+c_0B$, the last sum is at least $B/3$ when $c_0\le1/2$ and $B$ is large. Thus $\mu\ge c'\eps B/2=c'\rho/2$.

\emph{Square integral.} By \cref{lem:c-grid} with $\theta=0$, for $d\ne b$ we have $\int A_dA_b\le 2db(r_d+r_b)\cdot2\min(r_d,r_b)\le 8(dr_d)(br_b)$. Hence $\int A^2\le\mu+8(\sum_d dr_d)^2\le\mu+8\rho^2\ll\rho$.

\emph{Positivity and the column bound.} $A$ is real and even, so $G$ is real symmetric, $G_{ii}=1$ and $\sum_{i,j}c_ic_jG_{ij}=\mu^{-1}\int A\,\abs{\sum_jc_je(jt)}^2\ge0$. By Parseval $\sum_iG_{ij}^2\le\mu^{-2}\int A^2\ll1/\rho$.

\emph{Quadratic form.} On an arc of $A_d$ we have $\dist{dt}\le dr_d=\eps v_d$, and $d\le Q(\eps)$ gives $L_d\ge N/(2d)\ge1/(\eps v_d)$; so $v_d^2\min(L_d^2,\dist{dt}^{-2})\ge\eps^{-2}$ there. Hence $A\le\eps^2W$ pointwise, overlaps included, and by \cref{lem:c-W}
\[
 y^{\mathsf T}Gy=\mu^{-1}\int A\abs{P_y}^2\le\eps^2\mu^{-1}C_WNB\ll k\rho .
\]

\emph{Off-diagonal entries.} For an integer $h\ne0$,
\[
 \widehat A(h)=\sum_d c_d(h)\frac{\sin(2\pi hr_d)}{\pi h},\qquad \Bigl|\frac{\sin(2\pi hr_d)}{\pi h}\Bigr|\le\min\Bigl(2r_d,\frac1{\pi\abs h}\Bigr).
\]
Let $R=\max(D_0,\abs h^{1/3})$. Denominators $d<R$ occur only if $\abs h^{1/3}>D_0$; they carry at most $\sum_{d<R}d\le\abs h^{2/3}$ arcs, contributing at most $\abs h^{-1/3}\le D_0^{-1}$. For $d\ge R$, using $r_d\le\eps/d^2$ and $\abs{c_d(h)}\le\sum_{t\mid(d,h)}t$,
\[
 \sum_{d\ge R}\frac{2\eps}{d^2}\sum_{t\mid (d,h)}t\le 2\eps\sum_{t\mid h}\frac1t\sum_{n\ge R/t}\frac1{n^2}\le\frac{4\eps\tau(h)}R\ll\eps R^{-1/2},
\]
by $\sum_{n\ge x}n^{-2}\le 2/x$ for $x\ge1$, $\sum_{n\ge1}n^{-2}<2$, and $\tau(h)\ll\abs h^{1/6}\le R^{1/2}$. Thus $\abs{\widehat A(h)}\ll D_0^{-1/2}$, and dividing by $\mu\gg(\log B)^{-4}$ gives the off-diagonal bound with $c_1=c_0/3$.
\end{proof}

\subsection{One splitting step}
A \emph{node} is a nonempty subfamily $\mathcal F\subset\Ac_N(H)$ together with a set $U\subset[0,N)$ such that all words of $\mathcal F$ agree outside $U$; we write $\abs U=zk$. All differences of words of $\mathcal F$ are supported on $U$.

\begin{proposition}\label{prop:c-split}
There are absolute constants $z_0,C_3,C_4$ such that, if $B$ is large, every node with $z_0\le z\le B$ can be partitioned into at most $\exp(C_3k/(\log z)^2)$ nodes $(\mathcal F',U')$ with $\abs{U'}\le C_4k(\log z)^{13}$.
\end{proposition}

The proof occupies the rest of this subsection. Fix the node and let $\ell=\log z$, $n=\abs U=zk$.

\emph{Step 1: a centre.} Apply \cref{lem:c-smallT} with $M=B/(K\ell)$, $K$ an absolute constant; $8\le M\le B$ for large $B$ since $\ell\le\log B$. Then $T=T_M$ satisfies $\abs T\le2z^{-c_TK}\le z^{-10}$ for $K\ge 11/c_T$, and $\int_{\T\setminus T}\abs{P_y}^2\le C_WK^2k\ell^2$. Let $R$ be the real symmetric matrix $R_{ij}=\int_Te((i-j)t)\,dt$ on $U$. Then $0\le R\le I$ and $\operatorname{tr}R=n\abs T$. Let $E_+$ be the span of eigenvectors with eigenvalue $>1/2$ and $E_-$ its orthogonal complement in $\R^U$; $\dim E_+\le2\operatorname{tr}R\le2nz^{-10}$. Let $y$ be a difference of two words in this node and let $y_-$ be its component in $E_-$. Since $y$ is supported on $U$,
\[
 \|y_-\|^2\le 2\langle (I-R)y_-,y_-\rangle\le2\langle (I-R)y,y\rangle=2\int_{\T\setminus T}\abs{P_y}^2\le 2C_WK^2k\ell^2 .
\]
The vectors $\pi_+(x|_U)$, $x\in\mathcal F$, lie in the ball of radius $\sqrt n$ of $E_+$, which is covered by at most $(1+2\sqrt z)^{\dim E_+}$ balls of radius $\sqrt k$. Assign each word to one such ball and pick a representative $x'$ in each nonempty class. The logarithm of the number of classes is at most $2kz^{-9}\log(1+2\sqrt z)\le k/\ell^2$ for $z\ge z_0$, and for $x$ in the class of $x'$ the difference $y=(x-x')/2$ satisfies $\|\pi_+y\|\le\sqrt k$, hence
\begin{equation}\label{eq:c-supp}
 \abs{\supp y}=\|y\|^2\le k+2C_WK^2k\ell^2\le C_1k\ell^2 .
\end{equation}

\emph{Step 2: an approximation of $Gy$.} Fix a class and its centre $x'$, and let $G$ be the matrix of \cref{lem:c-G1} for the present $z$. Write $G_{ij}=\langle u_i,u_j\rangle$ with vectors $u_i$ in a real Hilbert space, and put $f=\sum_{j\in U}y_ju_j$, so $\|f\|^2=y^{\mathsf T}Gy\le C_Gk\rho$ by \eqref{eq:c-G1b}. Starting from $g_0=0$, while some $i\in U$ has $\abs{\langle f-g_s,u_i\rangle}>1/8$, put $g_{s+1}=g_s\pm u_i/8$ with the sign of that inner product. Then $\|f-g_{s+1}\|^2\le\|f-g_s\|^2-1/64$, so the procedure stops after at most $64C_Gk\rho$ steps, and $b_i=\langle g,u_i\rangle$ for the final $g$ satisfies
\begin{equation}\label{eq:c-b}
 \abs{b_i-(Gy)_i}\le 1/8\qquad(i\in U).
\end{equation}
The vector $b$ is determined by the multiset of signed indices used. The number of multisets of size at most $m=\lfloor64C_Gk\rho\rfloor$ drawn from $2n$ symbols is at most $\binom{2n+m}m$, whose logarithm is $O(k\rho\log(z/\rho))=O(k/\ell^3)$.

\emph{Step 3: sampling.} Let $p=\ell^{-6}$, $\vartheta=c_2p/\ell$ with a small absolute $c_2$, and let $(\xi_j)_{j\in U}$ be independent Bernoulli variables of mean $p$. For $i\in U$ put
\[
 a_i=\sum_{j\in U\setminus\{i\}}G_{ij}y_j,\quad V_i=\sum_{j\in U\setminus\{i\}}G_{ij}^2y_j^2,\quad \widehat a_i=\frac1p\sum_{j\in U\setminus\{i\}}\xi_jG_{ij}y_j,\quad \widehat V_i=\frac1p\sum_{j\in U\setminus\{i\}}\xi_jG_{ij}^2y_j^2 .
\]
Call $i$ \emph{bad} if either $V_i\le2\vartheta$ and $\abs{\widehat a_i-a_i}>1/8$, or $V_i>2\vartheta$ and $\widehat V_i\le\vartheta$. In the first case $p(\widehat a_i-a_i)$ is a sum of independent centred terms bounded by $\gamma$ with variance at most $pV_i$, so by \cref{lem:c-bernstein} the probability is at most $2\exp(-p/(128(V_i+\gamma/24)))\le2\exp(-\ell/(384c_2))$, using $\gamma\le c_2p/\ell$ (true for large $B$, as $\ell\le\log B$). In the second case $p\widehat V_i$ has mean $pV_i$, its centred summands are bounded by $\gamma^2$ and its variance is at most $p\gamma^2V_i$, so the probability is at most $\exp(-3pV_i/(28\gamma^2))\le\exp(-p\vartheta/(5\gamma^2))$. For $c_2$ small both are at most $z^{-4}$. The expected number of sampled nonzero coordinates is $p\abs{\supp y}$ and the expected number of bad coordinates is at most $nz^{-4}$; by Markov's inequality some realisation has at most $4pC_1k\ell^2$ sampled nonzeros and a set $F$ of at most $4kz^{-3}$ bad coordinates. Record the signed sampled nonzeros $(j,y_j)$ and the set $F$. By \eqref{eq:c-binomial} the logarithm of the number of records is $O(k\ell^{-4}\log z+kz^{-3}\log z)=O(k/\ell^2)$. The record determines every $\widehat a_i$ and $\widehat V_i$.

\emph{Step 4: the new support.} Put
\[
 U'=F\cup\{i\in U:\widehat V_i>\vartheta\}\cup\{i\in U:\abs{b_i-\widehat a_i}>1/2\},
\]
which is determined by the class, $b$ and the record. It contains $\supp y$: if $i\notin F$ and $y_i\ne0$, then either $V_i>2\vartheta$ and $\widehat V_i>\vartheta$, or $V_i\le2\vartheta$, in which case $(Gy)_i=y_i+a_i$, \eqref{eq:c-b} and $\abs{\widehat a_i-a_i}\le1/8$ give $\abs{b_i-\widehat a_i-y_i}\le1/4$ and so $\abs{b_i-\widehat a_i}\ge3/4$. By the same computation, an index $i\notin F$ with $V_i\le2\vartheta$ and $y_i=0$ is not in the third set. Hence
\[
 \abs{U'}\le\abs F+\abs{\supp y}+\#\{i:V_i>2\vartheta\}+\#\{i:\widehat V_i>\vartheta\}.
\]
By \eqref{eq:c-G1a} and \eqref{eq:c-supp}, $\sum_iV_i\le\sum_jy_j^2\sum_iG_{ij}^2\ll k\ell^2/\rho$, and likewise $\sum_i\widehat V_i\le p^{-1}\sum_j\xi_jy_j^2\sum_iG_{ij}^2\ll k\ell^2/\rho$. So the last two counts are $O(k\ell^2/(\rho\vartheta))=O(k\ell^{13})$, which proves the bound on $\abs{U'}$.

The new nodes are the sets of words with the same class, the same $b$ and the same record; all of them equal $x'$ outside $U'$. The total cost of the three choices is at most $C_3k/\ell^2$. This proves \cref{prop:c-split}.

\subsection{Iteration}\label{sec:c-iter}
Choose $z_0$ so large that $C_4(\log z)^{13}\le\sqrt z$ for $z\ge z_0$ and \cref{prop:c-split} applies. Start from the node $(\Ac_N(H),[0,N))$, for which $z=B$. Apply \cref{prop:c-split} to every node with $z\ge z_0$; a node with $z<z_0$ is a leaf and has at most $2^{z_0k}$ elements. Along a root-to-leaf path the parameters of the internal nodes satisfy $\log z_{s+1}\le\frac12\log z_s$ and $z_s\ge z_0$, so, summing from the last one, $\sum_s(\log z_s)^{-2}\le\frac43(\log z_0)^{-2}$. By \cref{lem:c-tree},
\[
 \log\abs{\Ac_N(H)}\le z_0k\log2+\tfrac43C_3k(\log z_0)^{-2}\ll N/B ,
\]
which proves \cref{thm:general-H}.

\section{Fourier matrices at the square-root envelope}\label{sec:c-matrix}

From now on $H(d)=C\sqrt d$ with a fixed $C\ge1$, $L=\log N$, and $N$ is larger than a constant depending on $C$ and on the other fixed parameters in play. Let $\mathcal D$ be the set of powers of two $D$ with $N^{1/8}\le D$ and $2D\le N^{1/4}$; thus $\abs{\mathcal D}\asymp L$. Let $m=\lfloor N^{1/32}\rfloor$.

\subsection{The arcs}
For $N^{-1/3}\le\eps\le1/L$ and an integer $d\ge1$ let $A_d=A_d^{(\eps)}$ be the indicator of $\bigcup_{(a,d)=1}\{t:\dist{t-a/d}\le\eps/d^2\}$, and put
\begin{equation}\label{eq:c-A}
 F_{D,\eps}=\sum_{D\le d<2D}A_d,\qquad A=\sum_{D\in\mathcal D}F_{D,\eps},\qquad \mu=\int_\T A,\qquad G_{ij}=\widehat A(i-j)/\mu .
\end{equation}

\begin{lemma}\label{lem:c-G2}
The matrix $G$ is real, symmetric and positive semidefinite, and
\begin{enumerate}[label=\textup{(\alph*)}]
\item $0\le F_{D,\eps}\le1$ for $D\in\mathcal D$, and $\mu\asymp\eps L$;
\item $\int A^2\ll\mu$;
\item $\abs{\widehat A(h)}\le C_\eta\,\eps\,N^{-1/8+\eta}$ for $0<\abs h<N$ and every $\eta>0$; in particular $G_{ii}=1$ and $\max_{i\ne j}\abs{G_{ij}}\le N^{-1/9}$;
\item $y^{\mathsf T}Gy\le C_QC^2N\eps$ for every difference $y$ of two words of $\Ac_N(C)$, with $C_Q$ absolute.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Distinct reduced fractions with denominators in $[D,2D)$ are at distance at least $1/(4D^2)$, while the radii are at most $\eps/D^2<1/(8D^2)$; so $F_{D,\eps}\le1$. Next $\int A_d=2\eps\varphi(d)/d^2$, and $\sum_{D\le d<2D}\varphi(d)/d\ge D-\sum_{p\le 2D}\frac1p(\frac Dp+1)\ge D/2$ for large $D$, as $\sum_pp^{-2}<1/2$ and $\sum_{p\le x}1/p\ll\log\log x$. Hence $\int F_{D,\eps}\asymp\eps$, and $\mu\asymp\eps L$.

(b) By \cref{lem:c-grid} with $\theta=0$, $\int A_dA_b\le8\eps^2/(db)$ for $d\ne b$; so
\[
 \int A^2\le\mu+8\eps^2\Bigl(\sum_{D\in\mathcal D}\sum_{D\le d<2D}\frac1d\Bigr)^2\le\mu+O(\eps^2L^2)\ll\mu,
\]
because $\eps L\le1$ and $\mu\gg\eps L$.

(c) As in \cref{lem:c-G1}, $\abs{\widehat A(h)}\le\sum_d\abs{c_d(h)}2\eps/d^2\le 2\eps\sum_{d\ge N^{1/8}}d^{-2}\sum_{t\mid(d,h)}t\le 4\eps\tau(h)N^{-1/8}$. Divide by $\mu\gg\eps L$.

(d) On an arc of $A_d$, $\dist{dt}\le\eps/d$, while $L_d=\lfloor N/d\rfloor\ge d/\eps$ because $2d^2\le2N^{1/2}\le N\eps$. So $A_d\le(\eps/d)^2\min(L_d^2,\dist{dt}^{-2})$, and \cref{lem:c-parseval} gives $\int A_d\abs{P_y}^2\le2C_*C^2\eps^2N/d$. Summing over $d$ gives $O(C^2\eps^2NL)$; divide by $\mu$.
\end{proof}

\subsection{The autocorrelation}
Let $R(\theta)=\int_\T A(t)A(t+\theta)\,dt$. For $U\ge1$ put
\[
 Z_U(\theta)=\sum_{q\le U^{100}}\frac1q\sum_{\substack{r\bmod q\\(r,q)=1}}\ind\bigl\{\dist{\theta-r/q}\le N^{-1/16}\bigr\}.
\]

\begin{proposition}\label{prop:c-autocorr}
Let $b\ge1$ and $\eta>0$ be fixed and $U=L^b$. Uniformly for $N^{-1/3}\le\eps\le1/L$ and $\theta\in\T$,
\[
 R(\theta)\le\mu^2+C_{b,\eta}\bigl(\eps^2L^{1+\eta}+\eps L^{3}U^{-4}+\eps L^{1+\eta}Z_U(\theta)\bigr).
\]
\end{proposition}

Write $R=\sum_{d,b'}R_{d,b'}$ with $R_{d,b'}(\theta)=\int A_d(t)A_{b'}(t+\theta)dt$. If $r_d=\eps/d^2$ and $\kappa(x)$ denotes the length of $[-r_d,r_d]\cap[x-r_{b'},x+r_{b'}]$ (for real $x$, extended periodically from $\abs x\le1/2$), then
\begin{equation}\label{eq:c-Rdb}
 R_{d,b'}(\theta)=\sum_{\substack{a\bmod d\\(a,d)=1}}\ \sum_{\substack{a'\bmod b'\\(a',b')=1}}\kappa\Bigl(\frac{a'}{b'}-\frac ad-\theta\Bigr),
\end{equation}
where $\kappa$ is a trapezoid of integral $4r_dr_{b'}$, height at most $2\min(r_d,r_{b'})$ and support $\abs x\le r_d+r_{b'}$. Note $R_{d,b'}(\theta)=R_{b',d}(-\theta)$ and $Z_U(-\theta)=Z_U(\theta)$. Pairs $(D,E)\in\mathcal D^2$ are \emph{separated} if $\max(D,E)/\min(D,E)>U^{10}$ and \emph{comparable} otherwise.

\begin{lemma}[Separated scales]\label{lem:c-sep}
For $d\ne b'$ and every $\theta$,
\[
 R_{d,b'}(\theta)=\Bigl(\int A_d\Bigr)\Bigl(\int A_{b'}\Bigr)+O\bigl(\eps\max(d,b')^{-2}\tau(d)\tau(b')(d,b')\bigr).
\]
Consequently $\sum R_{d,b'}(\theta)$ over $d\sim D$, $b'\sim E$ and all separated pairs $(D,E)$ is at most $\sum(\int A_d)(\int A_{b'})+O(\eps L^7U^{-10})$.
\end{lemma}

\begin{proof}
First replace the reduced sums in \eqref{eq:c-Rdb} by full sums over residues modulo $u$ and $v$. The differences $a'/v-a/u$ run over the grid of spacing $s=(u,v)/(uv)$, each point $(u,v)$ times, and for a function of total variation $V$ one has $\abs{s\sum_k\kappa(ks-\theta)-\int\kappa}\le sV$; here $V\le4\min(r_d,r_{b'})$. So the full sum equals $4uvr_dr_{b'}+O((u,v)\min(r_d,r_{b'}))$. M\"obius inversion, $\sum^*_{a\bmod d}=\sum_{e\mid d}\mu_{\mathrm M}(e)\sum_{a\bmod d/e}$, then gives the main term $4r_dr_{b'}\varphi(d)\varphi(b')=(\int A_d)(\int A_{b'})$ and an error at most $\sum_{e\mid d,\,f\mid b'}(d/e,b'/f)\min(r_d,r_{b'})\le\tau(d)\tau(b')(d,b')\,\eps\max(d,b')^{-2}$.

For the sum, assume $D\le E$. Using $(d,b')\le\sum_{s\mid d,\,s\mid b'}s$, $\tau(sn)\le\tau(s)\tau(n)$ and $\sum_{n\le x}\tau(n)\le x(1+\log x)$,
\[
 \sum_{d\sim D,\ b'\sim E}\tau(d)\tau(b')(d,b')\le\sum_{s\le2D}s\,\tau(s)^2\frac{2D}{s}\frac{2E}{s}(1+\log2E)^2\ll DEL^2\sum_{s\le 2D}\frac{\tau(s)^2}s\ll DEL^6 .
\]
So each pair $(D,E)$ contributes $O(\eps(D/E)L^6)$, and summing over $E>U^{10}D$ and $D\in\mathcal D$ gives $O(\eps L^7U^{-10})$.
\end{proof}

For comparable pairs we may assume $D\le E\le U^{10}D$ by the symmetry just noted. If $(d,b')=g$, write $d=ga$, $b'=gf$ with $(a,f)=1$. For a power of two $G'\le2D$ let
\[
 \mathfrak B=\mathfrak B(D,E,G')=\{(g,a,f)\in\Z^3:\ G'\le g<2G',\ D\le ga<2D,\ E\le gf<2E\},
\]
and $H=DE/G'$.
Put $Y_1=G'$, $Y_2=D/G'$, $Y_3=E/G'$; all $Y_i\ge1/2$ and $Y_1Y_2Y_3=H$. Let $I_1=[G',2G')$, $I_2=(D/(2G'),2D/G')$ and $I_3=(E/(2G'),2E/G')$. Then $\mathfrak B\subseteq\Pi=(I_1\times I_2\times I_3)\cap\Z^3$. Each $I_i\subset[Y_i/2,2Y_i]$ contains at most $4Y_i$ integers, so $\abs\Pi\le64H$. Let $X=\max_iY_i\ge H^{1/3}$ and $P=H/X$. Note $H\ge E/2$, so $X\gg N^{1/24}$, and $gaf=db'/g<4H$ for $(g,a,f)\in\mathfrak B$.

\begin{lemma}[Triple counts]\label{lem:c-triple}
Let $b\ge1$, $U=L^b$, $\theta\in\T$, $(D,E)$ comparable with $D\le E$, $G'$ as above and $\delta>0$. Let $\mathfrak N$ be the number of $(g,a,f)\in\Pi$ with $\dist{gaf\theta}\le\delta$.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For every $\eta>0$, $\mathfrak N\le C_{b,\eta}H\bigl(\delta+U^{-5}+U^{\eta}Z_U(\theta)\bigr)$.
\item Suppose $\delta\le U^{-300}$ and $E/G'>4U^{100}$, and let $\mathfrak N^*$ be the number of $(g,a,f)\in\mathfrak B$ with $(a,f)=1$ for which there are reduced fractions $u/(ga)$ and $v/(gf)$ with $\dist{v/(gf)-u/(ga)-\theta}\le\delta/(4H)$. Then $\mathfrak N^*\le C_bHU^{-4}$.
\end{enumerate}
\end{lemma}

\begin{proof}
If $\delta>1/2$, (i) is trivial, so let $\delta\le1/2$. By Dirichlet's theorem choose coprime $r,q$ with $1\le q\le HU^{-100}$ and $\abs{\theta-r/q}\le U^{100}/(qH)$ (for a real lift of $\theta$), and put $\lambda=H(\theta-r/q)$, so $\abs\lambda\le U^{100}/q$ and $\abs{\theta-r/q}\le1/q^2$. In each case below we fix the two coordinates of $\Pi$ other than the longest one; their product $w$ satisfies $P/4\le w\le4P$, and the longest coordinate $x$ runs through one of the intervals $I_i$, of length at most $4X$. There are at most $16P$ such pairs.

\emph{Case $q>U^{100}$: exponential sums.} We show that for $1\le h\le U^5$,
\begin{equation}\label{eq:c-expsum}
 \Bigl|\sum_{(g,a,f)\in\Pi}e(h\theta gaf)\Bigr|\ll HU^{-6}.
\end{equation}
If $P<U^{30}$, then $hw\le4U^{35}<q$, so $\dist{hwr/q}\ge1/q$, and $\abs{hw(\theta-r/q)}\le 4U^{135}/(qH)\le1/(2q)$; hence $\dist{hw\theta}\ge1/(2q)$ and the geometric sum over $x$ is at most $q$. Summing over $O(P)$ values of $w$ gives $O(Pq)=O(HU^{-70})$, as $q/X\le PU^{-100}$. If $P\ge U^{30}$, group the pairs by $w$ with multiplicities $c_w\le\tau(w)$, so $\sum_wc_w^2\ll PL^3$. By Cauchy--Schwarz over $x$ and expansion,
\[
 \begin{aligned}
 \Bigl|\sum_x\sum_wc_we(h\theta wx)\Bigr|^2&\le 4X\sum_{w,w'}c_wc_{w'}\min\Bigl(4X,\frac1{2\dist{h\theta(w-w')}}\Bigr)\\
 &\ll XPL^3\sum_{0\le t\le 4P}\min\bigl(X,\dist{ht\theta}^{-1}\bigr),
\end{aligned}
\]
using $\sum_wc_wc_{w-t}\le\sum_wc_w^2$. Split $0\le t\le4P$ into $O(1+hP/q)$ intervals of length at most $q/(4h)$. On one of them distinct $t,t'$ satisfy $0<\abs{h(t-t')}<q$, so $\dist{h(t-t')r/q}\ge1/q$ while $\abs{h(t-t')(\theta-r/q)}\le1/(4q)$; the points $ht\theta$ are therefore $\frac1{2q}$-separated and contribute $O(X+q\log2q)$. Altogether
\[
 \begin{aligned}
 \frac{\abs{\sum e(h\theta gaf)}^2}{H^2}&\ll\frac{L^3}{XP}\Bigl(1+\frac{hP}q\Bigr)(X+q\log2q)\ll L^3\Bigl(\frac1P+\frac hq\Bigr)\Bigl(1+\frac{q\log2q}X\Bigr)\\
 &\ll L^3U^{-30}+L^4U^{-100}+L^4U^5X^{-1},
 \end{aligned}
\]
where we used $q\le HU^{-100}=XPU^{-100}$. As $U\ge L$ this proves \eqref{eq:c-expsum}. Now let $J=\lfloor\min(U^5,1/(2\delta))\rfloor\ge1$. Since $K_J\ge4J/\pi^2$ on $\dist t\le\delta$,
\[
 \mathfrak N\le\frac{\pi^2}{4J}\sum_{\Pi}K_J(\theta gaf)\le\frac{\pi^2}{4J}\Bigl(64H+\sum_{0<\abs h<J}\Bigl|\sum_{\Pi}e(h\theta gaf)\Bigr|\Bigr)\ll H(\delta+U^{-5}).
\]
The first inequality uses $K_J\ge0$ throughout $\T$. Counting on $\Pi$ makes the range of the long variable independent of the other two. Every triple counted by $\mathfrak N^*$ lies in $\mathfrak B\subseteq\Pi$ and satisfies $\dist{gaf\theta}\le gaf\,\delta/(4H)\le\delta$, since $gaf$ clears both denominators. Thus $\mathfrak N^*\le\mathfrak N$, proving (i) and (ii) for $q>U^{100}$ since $\delta\le U^{-300}$ in (ii).

\emph{Case $q\le U^{100}$.} Then $\dist{\theta-r/q}\le U^{100}/(qH)\le N^{-1/16}$, so $Z_U(\theta)\ge1/q$. Fix $w$. Divide the interval of $x$ into complete blocks of $q$ consecutive integers and at most $q$ leftover integers. On a block the drift $wx\lambda/H$ varies by at most $\eta_0=16q\abs\lambda/X$, and $wxr/q$ runs through the grid of spacing $(w,q)/q$, each point $(w,q)$ times. So a block contains at most $2(\delta+\eta_0)q+(w,q)$ admissible $x$, and the number of admissible $x$ is $O(X(\delta+\eta_0+(w,q)/q)+q)$. Next, for an interval $I\subset[Y/2,2Y]$ with $Y\ge1/2$, multiples of $t$ occur in $I$ only if $t\le 2Y$, so $\sum_{y\in I\cap\Z}(y,q)\le\sum_{t\mid q,\ t\le2Y}t(\abs I/t+1)\le\tau(q)(\abs I+2Y)\ll\tau(q)Y$. Since $(yz,q)\le(y,q)(z,q)$, the sum of $(w,q)$ over the $O(P)$ pairs is $O(\tau(q)^2P)$. Hence
\[
 \mathfrak N\ll H\Bigl(\delta+\frac{(1+\abs\lambda)q}X+\frac{\tau(q)^2}q\Bigr)\ll H\bigl(\delta+N^{-1/25}+C_\eta U^{100\eta}Z_U(\theta)\bigr),
\]
which gives (i) after renaming $\eta$.

For (ii) suppose also $\delta\le U^{-300}$ and $E/G'>4U^{100}$. If $\abs\lambda\ge1/(32q)$, split $x$ into residue classes modulo $q$; on each class $wxr/q$ is constant modulo one and $x\mapsto wx\lambda/H$ is linear with slope of size $\asymp\abs\lambda/X$, so it meets $O(1+\abs\lambda)$ intervals $[k-\delta,k+\delta]$, each for an $x$-interval of length $O(\delta X/\abs\lambda)$. Hence the class contains $O((1+\abs\lambda)(1+\delta X/(\abs\lambda q)))$ admissible $x$, and summing over the $q$ classes,
\[
 \mathfrak N\ll H\Bigl(\frac{(1+\abs\lambda)q}{X}+\delta\Bigl(1+\frac1{\abs\lambda}\Bigr)\Bigr)\ll H\bigl(U^{100}X^{-1}+U^{-200}\bigr)\ll HU^{-4}.
\]
If $\abs\lambda<1/(32q)$, we show $\mathfrak N^*=0$. Let $(g,a,f)\in\mathfrak B$ be counted and $\zeta=v/(gf)-u/(ga)$ the corresponding difference. Then $\dist{\zeta-r/q}\le\delta/(4H)+\abs\lambda/H$, and $\zeta-r/q$ lies in the grid $\frac1{gafq}\Z$. As $gaf<4H$, $gaf\dist{\zeta-r/q}<\delta+4\abs\lambda<1/q$, which forces $\zeta\equiv r/q$. But $\zeta=(va-uf)/(gaf)$, and $(va-uf,f)=(va,f)=1$ because $(v,gf)=1$ and $(a,f)=1$. Hence $f$ divides the reduced denominator $q$ of $\zeta$, whereas $f>E/(2G')>2U^{100}\ge q$. This contradiction completes the proof.
\end{proof}

\begin{proof}[Proof of \cref{prop:c-autocorr}]
Separated pairs are handled by \cref{lem:c-sep}; their main terms are a subsum of $\sum_{d,b'}(\int A_d)(\int A_{b'})=\mu^2$, and the diagonal $d=b'$ only occurs for comparable pairs. Fix a comparable pair, $D\le E$, and put $\Delta=2\eps/D^2\ge r_d+r_{b'}$. By \eqref{eq:c-Rdb} and \cref{lem:c-grid} (whose proof also covers $d=b'$ with $g=d$), using $\kappa\le2\eps/E^2$,
\[
 R_{d,b'}(\theta)\le\frac{2\eps}{E^2}\bigl(2\Delta db'+(d,b')\ind\{\text{some reduced difference lies within }\Delta\text{ of }\theta\}\bigr).
\]
The first term sums to at most $32\eps^2$ over $d\sim D$, $b'\sim E$. In the second, group by $g=(d,b')\in[G',2G')$; a counted pair gives a triple counted by $\mathfrak N^*$ of \cref{lem:c-triple}(ii) with $\delta=4H\Delta=8\eps E/(DG')$, and also by $\mathfrak N$ with the same $\delta$. So the second term is at most $\sum_{G'}(4\eps G'/E^2)\,\mathfrak N^*(D,E,G')$, and $(4\eps G'/E^2)H=4\eps D/E$. There are $O(b\log L)$ values $G'$ with $G'\le U^{320}$ or $E/G'\le4U^{100}$; for them \cref{lem:c-triple}(i) and $(D/E)\delta=8\eps/G'$ give a total $O(\eps^2+\eps\log L\,(U^{-5}+U^\eta Z_U(\theta)))$. For the $O(L)$ remaining values $\delta\le8\eps U^{10-320}\le U^{-300}$, and \cref{lem:c-triple}(ii) gives $O(\eps LU^{-4})$. Summing over the $O(bL\log L)$ comparable pairs,
\[
 R(\theta)\le\mu^2+O\bigl(\eps L^7U^{-10}+\eps^2L(\log L)^2+\eps L(\log L)^2(U^{-5}+U^\eta Z_U(\theta))+\eps L^2\log L\,U^{-4}\bigr),
\]
which implies the proposition since $U^\eta=L^{b\eta}$ and $\eta$ is arbitrary.
\end{proof}

\subsection{Sparse pairs}
\begin{proposition}\label{prop:c-sparse}
Let $\alpha\ge0$, $\beta>0$ with $\beta-\alpha\le1$, let $\eps=L^{-1-\alpha}$, and let $\Lambda\ge1$. Suppose $S\subset[0,N)$ has at most $\Lambda mL^{-\beta}$ points in every interval of $m$ consecutive integers. Then for every $\eta>0$,
\[
 \sum_{\substack{i,j\in S\\ i\ne j}}G_{ij}^2\le C_{\alpha,\beta,\eta}\,\Lambda\,\abs S\,L^{-\beta+\alpha+\eta}.
\]
\end{proposition}

\begin{proof}
Since $\widehat R(n)=\abs{\widehat A(n)}^2$ for the real function $A$, and $\int\abs{P_S}^2=\abs S$ for $P_S=\sum_{i\in S}e(i\theta)$,
\begin{equation}\label{eq:c-pairs-identity}
 \sum_{\substack{i,j\in S\\i\ne j}}G_{ij}^2=\int_\T\abs{P_S(\theta)}^2\Bigl(\frac{R(\theta)}{\mu^2}-1\Bigr)d\theta .
\end{equation}
Take $b=1+\beta$ and $U=L^b$ in \cref{prop:c-autocorr}. As $\mu\asymp\eps L=L^{-\alpha}$, the bracket is at most $C(L^{-1+\eta}+L^{2+\alpha}U^{-4}+L^{\alpha+\eta}Z_U(\theta))$, and $L^{-1+\eta}+L^{2+\alpha-4b}\le 2L^{-\beta+\alpha+\eta}$ because $\beta-\alpha\le1$. It remains to show $\int\abs{P_S}^2Z_U\le C\Lambda\abs SL^{-\beta+\eta}$.

Let $Q=\lfloor U^{100}\rfloor$. Since $N^{-1/16}\le1/(2m)$, each arc of $Z_U$ is majorised by $\frac{\pi^2}{4m}K_m(\theta-r/q)$, and $\int\abs{P_S}^2K_m(\theta-\xi)\,d\theta=\sum_{i,j\in S,\ \abs{i-j}<m}(1-\abs{i-j}/m)e((i-j)\xi)$ up to the sign of the phase. Summing over reduced $r$ first, and then taking absolute values,
\[
 \int\abs{P_S}^2Z_U\le\frac{\pi^2}{4m}\sum_{i\in S}\sum_{\substack{j\in S\\\abs{i-j}<m}}\sum_{q\le Q}\frac{\abs{c_q(i-j)}}q .
\]
For $i=j$ the inner sum is at most $Q$, contributing $O(\abs SQ/m)$, which is negligible. For $h\ne0$, $\sum_{q\le Q}\abs{c_q(h)}/q\le\sum_{t\mid h,\ t\le Q}\sum_{s\le Q/t}1/s\le(1+\log Q)\tau_{\le Q}(\abs h)$, where $\tau_{\le Q}(n)$ counts the divisors of $n$ not exceeding $Q$. For a fixed integer $u\ge1$,
\[
 \frac1m\sum_{1\le h\le m}\tau_{\le Q}(h)^u\le\sum_{t_1,\dots,t_u\le Q}\frac1{\lcm(t_1,\dots,t_u)}\le\prod_{p\le Q}\Bigl(1+\sum_{e\ge1}\frac{(e+1)^u-e^u}{p^e}\Bigr)\ll_u(1+\log Q)^{2^u},
\]
by counting common multiples and grouping each prime by its largest exponent. For fixed $i\in S$ there are at most $2\Lambda mL^{-\beta}$ indices $j\ne i$ with $\abs{i-j}<m$, so by H\"older's inequality
\[
 \sum_{\substack{j\in S\\0<\abs{i-j}<m}}\tau_{\le Q}(\abs{i-j})\le(2\Lambda mL^{-\beta})^{1-1/u}\bigl(2mC_u(1+\log Q)^{2^u}\bigr)^{1/u}\ll_u\Lambda mL^{-\beta+\beta/u}(\log L)^{2^u/u}.
\]
Since $\log Q\ll_b\log L$, choosing $u>2\beta/\eta$ completes the proof.
\end{proof}

\subsection{Local initial cells}

\begin{lemma}\label{lem:c-initial}
For every $a\ge10$ there is $K_{C,a}$ such that, for $N$ large, $\Ac_N(C)$ has a partition of cost at most $K_{C,a}(NL^{-a}\log L+m)$ into cells with the following property: for $x,x'$ in one cell, $\supp(x-x')$ has at most $K_{C,a}m(\log L)^2/L$ points in every interval of $m$ consecutive integers, and at most $K_{C,a}N(\log L)^2/L$ points in all.
\end{lemma}

\begin{proof}
Split $[0,N)$ into $\lfloor N/m\rfloor$ complete blocks of length $m$ and a remainder of length less than $m$. Apply Step 1 of the proof of \cref{prop:c-split} to the node $(\Ac_m(C),[0,m))$, with the envelope $C\sqrt d$ at length $m$, $z=B_m=\sum_{d\le\sqrt m}1/((1+C^2)d)\asymp_CL$, $k_m=m/B_m$, and $K\ge(a+1)/c_T$, so that $\abs T\le z^{-a}$. This partitions $\Ac_m(C)$ at cost $O(mz^{-a}\log z)=O_{C,a}(mL^{-a}\log L)$ into classes whose words differ from the class representative in at most $C_1k_m\ell^2=O_{C,a}(m(\log L)^2/L)$ places. A word of $\Ac_N(C)$ is assigned the tuple of classes of its complete blocks (each block word lies in $\Ac_m(C)$) together with its remainder. Two words with the same tuple differ in at most twice that many places in each block, and an interval of $m$ consecutive integers meets at most two complete blocks and the common remainder.
\end{proof}

\section{Two logarithms}\label{sec:c-twologs}

\begin{theorem}\label{thm:two-logs}
For every fixed $C\ge1$ and $\nu>0$,
\[
 \log\max\bigl(1,\abs{\Ac_N(C)}\bigr)\ll_{C,\nu}\frac N{(\log N)^{2-\nu}} .
\]
\end{theorem}

The proof refines the cells of \cref{lem:c-initial} repeatedly. The point is to bound the diameter of the set of words that share a short random record; no approximation of the vector $Gy$ itself has to be transmitted.

\begin{proof}
Fix $1<\gamma<2$; we show $\log\abs{\Ac_N(C)}\le NL^{-\gamma+o(1)}$, where here and below $o(1)$ denotes a quantity tending to zero as $N\to\infty$ with $C,\gamma$ fixed. Start from the partition of \cref{lem:c-initial} with $a=10$ and let $\Lambda=K_{C,10}(\log L)^2$. Every cell $\mathcal C$ we construct is contained in one initial cell, so for $x,x'\in\mathcal C$ the support of $x-x'$ has at most $\Lambda mL^{-1}$ points in every interval of length $m$. Suppose that the current partition has cost at most $NL^{-\gamma+o(1)}$ and that all its cells have Hamming diameter at most $NL^{-\beta+o(1)}$, where $1\le\beta<\gamma$; initially $\beta=1$.

Put $\alpha=\beta-\gamma/2$, $r=\gamma-\beta$, $p=L^{-r}$; then $0<\alpha<1$. Let $G$ be the matrix of \cref{lem:c-G2} with $\eps=L^{-1-\alpha}$. In each cell choose a representative $x_0$. For $x$ in the cell let $y=(x-x_0)/2$, sample each $j\in\supp y$ independently with probability $p$ (indicators $\xi_j$), and put
\[
 a_i(y)=\sum_{j\ne i}G_{ij}y_j,\qquad\widehat a_i=\frac1p\sum_{j\ne i}\xi_jG_{ij}y_j,\qquad V_i(y)=\sum_{j\ne i}G_{ij}^2y_j^2 .
\]
The centred summands of $\widehat a_i-a_i$ are bounded by $N^{-1/9}/p$ and its variance is at most $V_i/p$, so by \eqref{eq:c-bern-form} with $F=7\log L$,
\begin{equation}\label{eq:c-bern-two}
 \abs{\widehat a_i-a_i}\le C_0\Bigl(\sqrt{V_i(y)\log L/p}+N^{-1/9}\log L/p\Bigr)
\end{equation}
outside an event of probability at most $L^{-6}$. By Markov's inequality choose a realisation with at most $4p\abs{\supp y}$ sampled indices and a set $E_x$ of at most $4NL^{-6}$ indices where \eqref{eq:c-bern-two} fails. The record of $x$ consists of the signed sampled indices, the set $E_x$ and the values $y_i$ for $i\in E_x$. It determines $\widehat a_i$ for every $i$. As $p\abs{\supp y}\le NL^{-\gamma+o(1)}$, \eqref{eq:c-binomial} shows that the number of records per cell has logarithm at most $NL^{-\gamma+o(1)}$. The new cells are the sets of words of an old cell with the same record.

Let $x,x'$ lie in one new cell, with $y,y'$ their differences from $x_0$, $z=y-y'=(x-x')/2$, $T=\supp z$, $t=\abs T$ and $S=\supp y\cup\supp y'$. The exceptional sets coincide and $z$ vanishes on them, so \eqref{eq:c-bern-two} holds for $y$ and $y'$ at every $i\in T$. The estimates $\widehat a_i$ agree, and $a_i(y)-a_i(y')=((G-I)z)_i$; hence for $i\in T$
\[
 \abs{((G-I)z)_i}\le C_0\sqrt{\frac{\log L}{p}}\Bigl(\sqrt{V_i(y)}+\sqrt{V_i(y')}\Bigr)+o(1),\qquad V_i(y),V_i(y')\le W_i:=\sum_{j\in S\setminus\{i\}}G_{ij}^2 .
\]
The set $S$ has at most $2\Lambda mL^{-1}$ points in each interval of length $m$, so \cref{prop:c-sparse} with $\beta_0=1$ in place of $\beta$ gives $\sum_{i\in T}W_i\le\abs SL^{-1+\alpha+o(1)}$. Using $t=z^{\mathsf T}z=z^{\mathsf T}Gz-z^{\mathsf T}(G-I)z$, \cref{lem:c-G2}(d) and Cauchy--Schwarz,
\[
 t\le C_QC^2NL^{-1-\alpha}+2C_0\sqrt{\frac{\log L}p}\sqrt{t\sum_{i\in T}W_i}+o(t)\le C_QC^2NL^{-1-\alpha}+\sqrt{t\,NL^{-\beta-1+\alpha+r+o(1)}}+o(t),
\]
since $\abs S\le2NL^{-\beta+o(1)}$. Absorbing, $t\le NL^{-\min(1+\alpha,\ \beta+1-\alpha-r)+o(1)}$. Both exponents equal $\beta+1-\gamma/2$. So the new cells have diameter at most $NL^{-\beta'+o(1)}$ with $\beta'=\beta+(1-\gamma/2)$, and the cost has grown by $NL^{-\gamma+o(1)}$.

After a number of rounds depending only on $\gamma$ we reach $\beta\ge\gamma$. Every cell then lies in a Hamming ball of radius $NL^{-\gamma+o(1)}$ about its representative, which has at most $\exp(NL^{-\gamma+o(1)})$ elements by \eqref{eq:c-binomial}. The initial partition costs $O_C(NL^{-10}\log L+m)$. Hence $\log\abs{\Ac_N(C)}\le NL^{-\gamma+o(1)}$, and $\gamma$ was arbitrary in $(1,2)$.
\end{proof}

\begin{remark}\label{rem:c-earlier}
The same matrices give weaker exponents with simpler bookkeeping. Using only the autocorrelation bound off the major arcs and a single round of sampling and decoding gives the exponent $10/9-\nu$; keeping the weighted major arcs $Z_U$ and resampling the undecoded coordinates gives $3/2-\nu$. The exponent $2-\nu$ comes from the refinement argument above, in which only the diameter of cells, not an approximation of $Gy$, is controlled. We do not use the weaker statements.
\end{remark}

\section{Twisted correlations and every power of the logarithm}\label{sec:c-twisted}

To go beyond two logarithms we sample whole blocks of consecutive positions rather than single positions. The cross terms inside a sampled block are controlled by a twisted autocorrelation of $A$, uniformly in the shift, and this is where effective equidistribution of unipotent flows enters.

\subsection{The dynamical input}\label{sec:c-LMW}
Let $\mathbf G=\SL_2(\R)\times\SL_2(\R)$, $\Gamma=\SL_2(\Z)\times\SL_2(\Z)$, $X=\mathbf G/\Gamma$ with Haar probability $m_X$, and let $H_\Delta=\{(g,g):g\in\SL_2(\R)\}$. Put
\[
 a_s=\begin{pmatrix}e^{s/2}&0\\0&e^{-s/2}\end{pmatrix},\qquad n_v=\begin{pmatrix}1&v\\0&1\end{pmatrix},
\]
acting on $X$ diagonally unless stated otherwise. Fix a right-invariant Riemannian metric on $\mathbf G$; it induces the metric $d_X(g\Gamma,g'\Gamma)=\min_{\gamma\in\Gamma}d(g,g'\gamma)$ on $X$, and $\inj(x)$ denotes the injectivity radius at $x$.

\begin{theorem}[{Lindenstrauss--Mohammadi--Wang \cite[Theorem~1.1 and (14.2)]{LMW}}]\label{thm:c-LMW}
There are constants $A_0\ge1$, $\eta_0>0$, $R_*\ge1$ and a Sobolev norm $\Sob$ on $C_c^\infty(X)$, depending only on $X$, such that the following holds. Let $x_0\in X$, $R\ge R_*(1+\inj(x_0)^{-2})$ and $T\ge R^{A_0}$. Then at least one of the following holds.
\begin{enumerate}[label=\textup{(\arabic*)}]
\item For every $\Phi\in C_c^\infty(X)$, $\bigl|\int_0^1\Phi(a_{\log T}n_vx_0)\,dv-\int_X\Phi\,dm_X\bigr|\le\Sob(\Phi)R^{-\eta_0}$.
\item There is $x\in X$ such that $H_\Delta x$ is periodic, $\vol(H_\Delta x)\le R$, and
\[
 d_X(x,x_0)\le R^{A_0}(\log T)^{A_0}T^{-1}.
\]
\end{enumerate}
\end{theorem}

Theorem~1.1 of \cite{LMW} is stated for arithmetic lattices in $\SL_2(\CC)$ or $\SL_2(\R)\times\SL_2(\R)$; reducible lattices such as $\Gamma=\SL_2(\Z)\times\SL_2(\Z)$ are included (Theorem~1.1 assumes only that $\Gamma$ is arithmetic; the reducible case $\Gamma=\Gamma_1\times\Gamma_2$ is treated explicitly in the proof of \cite[Proposition~4.8]{LMW}, Appendix~B, which is where arithmeticity enters the proof of Theorem~1.1). The meaning of ``$R$ large enough'' is made explicit in \cite[(14.2)]{LMW} (arXiv version~2): $R\ge\max\{(10C_4)^3\inj(x_0)^{-2},e^{C_4},e^{s_0},C_1\}$ with constants depending on $X$, which has the form stated above. In \cite[(3.4)]{LMW} the injectivity radius is capped and defined using coordinate boxes. At small scales these boxes contain and are contained in metric balls of comparable radii. Thus the two definitions agree up to constants after truncation at a fixed radius.

For the Sobolev norm, \cite[\S5]{LMW} states that $\Sob$ dominates the supremum and Lipschitz norms and that
\begin{equation}\label{eq:c-sob-translate}
 \Sob(g.\Phi)\ll\|g\|^{\star}\,\Sob(\Phi)\qquad(g\in\mathbf G),\qquad (g.\Phi)(x)=\Phi(g^{-1}x),
\end{equation}
for a fixed exponent $\star$. We explain how to get the required derivative bound directly from this inequality and alternative (1).

For each triple $(x_0,R,T)$ for which (1) holds, let $E_{x_0,R,T}$ denote the signed difference of the two averages in (1). Fix a compact set $\Omega\subset X$. On the Fr\'echet space of smooth functions supported in $\Omega$, the linear functionals
\[
 f\longmapsto R^{\eta_0}\|g\|^{-\star}E_{x_0,R,T}(g.f)
 \qquad(g\in\mathbf G)
\]
are individually continuous in the uniform norm, since the two averages are against probability measures. They are pointwise bounded as a family by a constant times $\Sob(f)$, by (1) and \eqref{eq:c-sob-translate}. The uniform boundedness principle on this Fr\'echet space therefore gives equicontinuity. Its topology is defined by the increasing seminorms of uniform derivatives through order $k$. Thus for some $k_0=k_0(\Omega)$,
\begin{equation}\label{eq:c-sob-compact}
 \abs{E_{x_0,R,T}(g.f)}\ll_\Omega
 R^{-\eta_0}\|g\|^\star\max_{\abs\alpha\le k_0}\|\partial^\alpha f\|_\infty
 \qquad(\supp f\subset\Omega),
\end{equation}
where the derivatives are taken in a fixed basis of the Lie algebra. This argument requires only pointwise finiteness of the given Sobolev norm and its translation estimate.

\subsection{The dilation lemma}
Extend the notation of \eqref{eq:c-A} to real $D>0$ and $0<\lambda\le1/L$ by setting
\[
 F_{D,\lambda}(x)=\sum_{D\le d<2D}\ \sum_{\substack{a\bmod d\\(a,d)=1}}\ind\{\dist{x-a/d}\le\lambda/d^2\},
\]
the sum being over integers $d$. For large $N$ and $D\ge N^{1/10}$ the arcs are disjoint (as in \cref{lem:c-G2}(a)), so $0\le F_{D,\lambda}\le1$ and $\int F_{D,\lambda}\le 2\lambda\sum_{D\le d<2D}1/d\le4\lambda$. Let
\[
 M_0=M_0(N)=\exp\bigl((\log\log N)^5\bigr),
\]
so that $M_0=N^{o(1)}$. Throughout this section $o(1)$ in an exponent of $N$ tends to $0$ as $N\to\infty$, uniformly in all other parameters.

\begin{lemma}[Dilation lemma]\label{lem:c-dilation}
There is an absolute $c_1>0$ such that for all large $N$, all real $D,E\in[N^{1/10},N^{1/4}]$, integers $1\le t,u\le M_0$, $\lambda,\lambda'\in(0,1/L]$, $\theta\in\T$ and integers $0<\abs h\le N^{c_1}$,
\[
 I:=\Bigl|\int_\T F_{D,\lambda}(tx)\,F_{E,\lambda'}(u(x+\theta))\,e(hx)\,dx\Bigr|\le N^{-c_1}.
\]
\end{lemma}

The substitution $x\mapsto x-\theta$ exchanges the roles of $(D,t,\lambda)$ and $(E,u,\lambda')$, replaces $\theta$ by $-\theta$ and multiplies the integral by a unimodular constant. So we may assume $D\le E$. Let $s,r,j$ be small positive constants fixed in \cref{sec:c-params}, with $s<r$ and $j=r/8$.

\subsubsection{Separated scales}
For $k\ne0$, the arc integrals give
\[
 \abs{\widehat F_{D,\lambda}(k)}\le\min\Bigl(\frac{2\lambda}{D^2},\frac1{\pi\abs k}\Bigr)\sum_{D\le d<2D}\abs{c_d(k)},\qquad \sum_{D\le d<2D}\ \sum_{v\mid(d,k)}v\le\sum_{\substack{v\mid k\\v\le2D}}v\Bigl(\frac Dv+1\Bigr)\le3D\tau(k);
\]
hence
\begin{equation}\label{eq:c-Fhat}
 \abs{\widehat F_{D,\lambda}(k)}\le 6\tau(k)\min(\lambda/D,D/\abs k)\quad(k\ne0),\qquad \widehat F_{D,\lambda}(0)\le4\lambda.
\end{equation}
Suppose $E/D>N^s$. Put $f(x)=F_{D,\lambda}(tx)$, $g(x)=F_{E,\lambda'}(ux)$; then $\widehat f(n)=\widehat F_{D,\lambda}(n/t)$ if $t\mid n$ and $0$ otherwise, and similarly for $g$. We have
\[
 \int f(x)g(x+\theta)e(hx)\,dx=\sum_{n\in\Z}\widehat f(n)\,\widehat g(-n-h)\,e(-(n+h)\theta),
\]
the series converging absolutely. Split it into $\abs n>DE$, $\abs n\le DE$ with $n\ne-h$, and $n=-h$. Since $\|f\|_2,\|g\|_2\le1$, Cauchy--Schwarz bounds the first two parts by
\[
 \Bigl(\sum_{\abs k>DE/t}\abs{\widehat F_{D,\lambda}(k)}^2\Bigr)^{1/2}+\Bigl(\sum_{0<\abs{m}\le 2DE}\abs{\widehat g(m)}^2\Bigr)^{1/2}\ll\Bigl(\frac{tD}{E}\Bigr)^{1/2}N^{o(1)}+\Bigl(\frac DE\Bigr)^{1/2}N^{o(1)},
\]
by \eqref{eq:c-Fhat}, $\sum_{k>Y}\tau(k)^2/k^2\ll(1+\log Y)^3/Y$, and $\tau(m)=N^{o(1)}$ for $\abs m\le N$. The term $n=-h$ is $O(\tau(h)D^{-1})=O(N^{-1/10+o(1)})$. Hence $I\le N^{-s/2+o(1)}$ in this case.

\subsubsection{Comparable scales: the equidistribution alternative}
Assume now $D\le E\le N^sD$. Identify $Y_0=\SL_2(\R)/\SL_2(\Z)$ with the space of unimodular lattices in $\R^2$ via $g\SL_2(\Z)\mapsto g\Z^2$. For $v\in\R$ the primitive vectors of $a_{\log D^2}n_v\Z^2$ are $(D(m_1+m_2v),m_2/D)$ with $(m_1,m_2)$ primitive. Let $\chi_\lambda$ be the indicator of $\{(z,y)\in\R^2:1\le y<2,\ \abs z\le\lambda/y\}$. Writing $m_2=d$, $m_1=-a$, the condition reads $D\le d<2D$ and $\abs{v-a/d}\le\lambda/d^2$, so
\begin{equation}\label{eq:c-lattice-count}
 \sum_{w\in a_{\log D^2}n_v\Z^2\ \mathrm{primitive}}\chi_\lambda(w)=F_{D,\lambda}(v).
\end{equation}
Let $\beta\ge0$ be a fixed smooth function supported in the unit disc with $\int\beta=1$, $\beta_\sigma(w)=\sigma^{-2}\beta(w/\sigma)$ with $\sigma=N^{-s}$, and
\[
 \psi_\lambda(\Lambda')=\sum_{w\in\Lambda'\ \mathrm{primitive}}(\chi_\lambda*\beta_\sigma)(w)\qquad(\Lambda'\in Y_0).
\]
If $\psi_\lambda(\Lambda')\ne0$, then $\Lambda'$ has a primitive vector $w$ with $1/2\le\abs w\le3$. Every nonzero vector of $\Lambda'$ not parallel to $w$ has length at least $1/\abs w\ge1/3$ (the absolute determinant of the two lattice vectors is a positive integer), and parallel ones are integer multiples of $w$; so the shortest nonzero vector of $\Lambda'$ has length at least $1/3$. A Gauss-reduced basis $(w_1,w_2)$ then satisfies $1/3\le\abs{w_1}\le\abs{w_2}\le2/(\sqrt3\abs{w_1})\le4$, so $\psi_\lambda$ is supported in a fixed compact set $\Omega_0\subset Y_0$, independent of $\lambda$ and $N$. On $\Omega_0$ only boundedly many lattice vectors lie in the disc of radius $3$, so $0\le\psi_\lambda\le C$ and $\|\partial^\alpha\psi_\lambda\|_\infty\ll_\alpha N^{\abs\alpha s}$.

The function $\chi_\lambda*\beta_\sigma-\chi_\lambda$ is bounded by $1$ and vanishes outside the $\sigma$-neighbourhood of the boundary of the region. Vectors $(D(m_1+m_2v),m_2/D)$ near the segments $y=1,2$ have $m_2$ in a set of $O(\sigma D+1)$ integers, and for each such $m_2$ the set of $v\in[0,1)$ for which some $m_1$ gives a vector within $\sigma$ of the region has measure $O(1/D)$. Vectors within $\sigma$ of the curves $z=\pm\lambda/y$ satisfy $\abs{D(m_1+m_2v)\mp\lambda D/m_2}\le2\sigma$, and for each $m_2\in[D/2,3D]$ the measure of such $v\in[0,1)$, summed over $m_1$, is $4\sigma/D$. Hence
\begin{equation}\label{eq:c-smooth-error}
 \int_0^1\bigl|\psi_\lambda(a_{\log D^2}n_v\Z^2)-F_{D,\lambda}(v)\bigr|\,dv\ll N^{-s}+D^{-1},
\end{equation}
uniformly in $\lambda$. Both functions of $v$ have period one, and the bound is invariant under $v\mapsto tv$ and under translations.

Since $n_{tx}=a_{\log t}n_xa_{-\log t}$ and diagonal matrices commute,
\begin{align*}
 \psi_\lambda(a_{\log D^2}n_{tx}\Z^2)&=\psi_\lambda\bigl(a_{\log t}\,a_{\log D^2}n_xa_{-\log t}\Z^2\bigr),\\
 \psi_{\lambda'}(a_{\log E^2}n_{u(x+\theta)}\Z^2)&=\psi_{\lambda'}\bigl(a_{2\log(E/D)+\log u}\,a_{\log D^2}n_{x+\theta}a_{-\log u}\Z^2\bigr).
\end{align*}
On $X=Y_0\times Y_0$ let
\[
 \Phi(y_1,y_2)=\psi_\lambda(a_{\log t}y_1)\,\psi_{\lambda'}(a_{2\log(E/D)+\log u}y_2).
\] By \eqref{eq:c-smooth-error}, $0\le F\le1$ and $0\le\psi\le C$, the integral in \cref{lem:c-dilation} differs by $O(N^{-s})$ (as $s<1/10$) from
\begin{equation}\label{eq:c-smoothed}
 I_\Phi=\int_0^1\Phi\bigl(a_{\log D^2}n_x\,\mathbf y_0\bigr)e(hx)\,dx,\qquad \mathbf y_0=(a_{-\log t}\Z^2,\,n_\theta a_{-\log u}\Z^2),
\end{equation}
where $n_x$ and $a_{\log D^2}$ act diagonally. Moreover $\Phi=g_0^{-1}.(\psi_\lambda\otimes\psi_{\lambda'})$, where $g_0$ is the pair $(a_{\log t},\,a_{2\log(E/D)+\log u})$ and satisfies $\|g_0^{\pm1}\|\le N^{s+o(1)}$. Apply \eqref{eq:c-sob-compact} to $f=\psi_\lambda\otimes\psi_{\lambda'}$ on the fixed compact set $\Omega_0^2$ and $g=g_0^{-1}$. For every triple satisfying alternative (1) we obtain
\begin{equation}\label{eq:c-sob-Phi}
 \abs{E_{x_0,R,T}(\Phi)}\ll R^{-\eta_0}N^{B_0s+o(1)}
 \qquad\text{with } B_0=k_0+\star .
\end{equation}

Let $R=N^r$ and $J=\lceil N^j\rceil$. Divide $[0,1)$ into the intervals $[v_i,v_i+1/J)$, $v_i=i/J$. For $w\in[0,1]$ we have $a_{\log D^2}n_{v_i+w/J}=a_{\log T}\,n_w\,a_{\log J}n_{v_i}$ with $T=D^2/J$, because $n_wa_{\log J}=a_{\log J}n_{w/J}$. Hence
\begin{equation}\label{eq:c-basepoint}
 J\int_{v_i}^{v_i+1/J}\Phi(a_{\log D^2}n_x\mathbf y_0)\,dx=\int_0^1\Phi(a_{\log T}n_wx_i)\,dw,
\end{equation}
where
\[
 x_i=\bigl(a_{\log J}n_{v_i}a_{-\log t}\Z^2,\ a_{\log J}n_{v_i+\theta}a_{-\log u}\Z^2\bigr).
\]
The base point $x_i=g^{(i)}\Gamma$ has representatives $g^{(i)}=(g_1,g_2)$ with $\|g_k^{\pm1}\|\ll\sqrt JN^{o(1)}$. If $\gamma\in\Gamma\setminus\{e\}$ and $h'=g^{(i)}\gamma (g^{(i)})^{-1}$ is within distance $\varrho$ of the identity, then $1\le\|\gamma-I\|\le\|(g^{(i)})^{-1}\|\,\|h'-I\|\,\|g^{(i)}\|\ll J N^{o(1)}\varrho$; hence $\inj(x_i)\gg J^{-1}N^{-o(1)}$ and $R\ge R_*(1+\inj(x_i)^{-2})$ for large $N$, because $2j<r$. Also $T\ge\tfrac12 N^{1/5-j}\ge R^{A_0}$ for large $N$ provided $(A_0+1)r<1/5$. So \cref{thm:c-LMW} applies to every $x_i$.

If alternative (1) holds for every $i$, then replacing $e(hx)$ by $e(hv_i)$ on the $i$-th interval costs $O(\abs h/J)$, and
\[
 I_\Phi=\frac1J\sum_{i<J}e(hv_i)\int_X\Phi\,dm_X
  +O\bigl(N^{B_0s-r\eta_0+o(1)}+\abs hN^{-j}\bigr)
  =O\bigl(N^{B_0s-r\eta_0+o(1)}+\abs hN^{-j}\bigr),
\]
because $\sum_{i<J}e(hi/J)=0$ for $0<\abs h<J$. Hence
\begin{equation}\label{eq:c-equi-case}
 I\ll N^{-s}+N^{B_0s-r\eta_0+o(1)}+\abs hN^{-j}.
\end{equation}

\subsubsection{The exceptional alternative: a rational approximation}
Suppose alternative (2) holds for some $i$: there is $x'$ with $H_\Delta x'$ periodic, $\vol(H_\Delta x')\le R$ and $d_X(x',x_i)\le\varkappa:=R^{A_0}(\log T)^{A_0}T^{-1}$. By the definition of $d_X$ and right invariance, $x'$ has a representative $(g_1',g_2')$ with $g_k'=(I+\mathcal E_k)g_k$, $\|\mathcal E_k\|\ll\varkappa$. Put $M=g_1'^{-1}g_2'$. As $g_1^{-1}g_2=a_{\log t}n_\theta a_{-\log u}$,
\begin{equation}\label{eq:c-M}
 M=a_{\log t}n_\theta a_{-\log u}+O(\xi),\qquad \xi=\|g_1^{-1}\|\varkappa\|g_2\|\ll J^2R^{A_0}D^{-2}N^{o(1)} .
\end{equation}
The first row of $a_{\log t}n_\theta a_{-\log u}$ is $(\sqrt{t/u},\ \theta\sqrt{tu})$, and the product of its two entries is $t\theta$.

The stabiliser of $x'$ in $H_\Delta$ consists of the $(h,h)$ with $g_1'^{-1}hg_1'\in\SL_2(\Z)$ and $g_2'^{-1}hg_2'\in\SL_2(\Z)$; conjugating by $g_1'$ identifies it with $\Gamma_0'=\SL_2(\Z)\cap M\SL_2(\Z)M^{-1}$. Since the orbit is periodic, $\Gamma_0'$ is a lattice in $\SL_2(\R)$ contained in $\SL_2(\Z)$, so it has finite index, equal to the ratio of covolumes; since $\vol(H_\Delta x')$ is the Riemannian volume for the fixed metric, it is a constant multiple of this index, so we deduce that the index is $O(R)$ (this deduction is ours; \cite{LMW} do not state it). Among the cosets $\ell_1^k\Gamma_0'$, $0\le k\le[\SL_2(\Z):\Gamma_0']$, where $\ell_1=\bigl(\begin{smallmatrix}1&0\\1&1\end{smallmatrix}\bigr)$, two coincide, so $\ell_{b_0}=\bigl(\begin{smallmatrix}1&0\\b_0&1\end{smallmatrix}\bigr)\in M\SL_2(\Z)M^{-1}$ for some integer $1\le b_0\ll R$. If $(z_1,z_2)$ is the first row of $M$, a direct computation gives
\[
 M^{-1}\ell_{b_0}M=I+b_0\begin{pmatrix}-z_1z_2&-z_2^2\\ z_1^2&z_1z_2\end{pmatrix}\in\SL_2(\Z),
\]
so $n_0=b_0z_1z_2$ is an integer. By \eqref{eq:c-M}, $z_1z_2=t\theta+O(\xi N^{o(1)})$, so $\abs{\theta-n_0/(b_0t)}\ll\xi N^{o(1)}$. Writing $n_0/(b_0t)=a_*/q$ in lowest terms and $\beta_*=\theta-a_*/q$ (for the appropriate lift of $\theta$), and setting $B_1=A_0+10$ and $K=N^{B_1r}$, we obtain for large $N$
\begin{equation}\label{eq:c-rational}
 1\le q\le K,\qquad D^2\abs{\beta_*}\le K,\qquad E/D\le K,
\end{equation}
using $J^2=N^{r/4+o(1)}$ and $s<r$.

\subsubsection{The rational estimate}
Assume \eqref{eq:c-rational}. We bound $I$ directly, without smoothing.

\emph{Undoing the dilations.} The pull-back $F_{D,\lambda}(tx)$ is the sum, over $d\in[D,2D)$, of indicators of the arcs of radius $\lambda/(td^2)$ about the points $a'/(td)$ with $a'\bmod td$ and $(a',d)=1$. For such $a'$ put $l_1=(a',t)$; then $(l_1,d)=1$, $(a',td)=l_1$, and $a'/(td)=w_1/d_1$ in lowest terms with $d_1=(t/l_1)d$. Conversely, for fixed $l_1\mid t$ with $(l_1,d)=1$ the reduced fractions of denominator $d_1$ arise exactly once. The radius is $\lambda/(td^2)=\lambda_1/d_1^2$ with $\lambda_1=\lambda t/l_1^2$. So, with $t_1=t/l_1$,
\[
 F_{D,\lambda}(tx)=\sum_{l_1\mid t}\ \sum_{\substack{t_1D\le d_1<2t_1D\\ t_1\mid d_1,\ (d_1/t_1,l_1)=1}}\ \sum_{\substack{w_1\bmod d_1\\(w_1,d_1)=1}}\ind\{\dist{x-w_1/d_1}\le\lambda_1/d_1^2\},
\]
and similarly for $F_{E,\lambda'}(u(x+\theta))$ with $l_2\mid u$, $t_2=u/l_2$, $\lambda_2=\lambda'u/l_2^2$ and denominators $b\in[t_2E,2t_2E)$ with $t_2\mid b$, $(b/t_2,l_2)=1$. There are $\tau(t)\tau(u)=N^{o(1)}$ pairs $(l_1,l_2)$; fix one, and write $D_1=t_1D$, $E_1=t_2E$. All radii are at most $D^{-2}$.

\emph{Translating the first grid.} Translate each first centre by $a_*/q$: $w_1/d_1+a_*/q\equiv w/m$ in lowest terms, $0\le w<m$. Then $D_1/q\le m\le2D_1q$ and
\[
 d_1=\frac{qm}{(qw-a_*m,\,qm)} .
\]
Since $(qw-a_*m,m)=(q,m)=:q_0$, the gcd divides $qq_0$ and equals $(qw-a_*m,qq_0)$, which depends only on $w\bmod q_0$. So for fixed $m$ the first centres split into classes $w\equiv c\pmod{q_0}$, and we keep exactly those classes for which $d_1=d_1(m,c)$ satisfies the range and divisibility conditions. Within a kept class every reduced $w\bmod m$ gives exactly one first centre.

\emph{The second grid.} For a second centre $y/b$ meeting the arc about $w_1/d_1$ after the shift, take its integer lift $y$ with $y/b$ closest to $w/m+\beta_*$, and put $v=ym-wb$. Overlap forces $\abs{v/(bm)-\beta_*}\le\lambda_1/d_1^2+\lambda_2/b^2$, hence
\[
 \abs v\le bm\bigl(\abs{\beta_*}+2D^{-2}\bigr)\le V_0:=K^3N^{o(1)} .
\]
With $x=w/m-a_*/q+z$, the pair contributes $e(h(w/m-a_*/q))\,W(b)$, where
\[
 W(b)=W_{m,c,v}(b)=\int_{\abs z\le\lambda_1/d_1^2,\ \abs{z+\beta_*-v/(bm)}\le\lambda_2/b^2}e(hz)\,dz ,
\]
which vanishes if the arcs are disjoint and does not depend on $w$. The endpoints of the moving interval are $u_\pm(b)=v/(bm)-\beta_*\pm\lambda_2/b^2$. Since
$\abs{u_\pm'(b)}\le\abs v/(mb^2)+2\lambda_2/b^3$, each has total variation at most $\abs v/(mE_1)+\lambda_2/E_1^2$ on $[E_1,2E_1]$. The change in $W$ is bounded by the measure of the symmetric difference of the moving intervals, hence by the sum of the absolute changes in their endpoints. Since $m\ge D/K$, $E_1\ge E\ge D$ and $\lambda_2\le u$,
\begin{equation}\label{eq:c-W-var}
 \sup_b\abs{W(b)}+\operatorname{Var}_{[E_1,2E_1]}W\ll K^4D^{-2}N^{o(1)} .
\end{equation}

\emph{The case $v\ne0$.} Given $w,m,v,b$, the lift $y=(v+wb)/m$ is an integer iff $b\equiv-v\overline w\pmod m$. Impose $(y,b)=1$ by M\"obius inversion over $k\mid(y,b)$; such $k$ divide $v$. Writing $b=kb'$, the conditions become $b'\equiv-(v/k)\overline w\pmod m$, and the conditions on the second denominator become
\[
 \ind\{t_2\mid b,\ (b/t_2,l_2)=1\}=\sum_{f\mid l_2}\mu_{\mathrm M}(f)\ind\{t_2f\mid kb'\}=\sum_{f\mid l_2}\mu_{\mathrm M}(f)\ind\{a_0\mid b'\},
\]
where $a_0=t_2f/(k,t_2f)\le M_0$.
For an interval $I'$ and a residue $z\bmod m$ let $C_{I'}(z)=\#\{b'\in I'\cap\Z:\ a_0\mid b',\ b'\equiv z\bmod m\}$. Its finite Fourier coefficients are $\widehat C(i)=m^{-1}\sum_{n\in I'/a_0}e(-ia_0n/m)$. With $g=(a_0,m)$, the phases $ia_0/m$ run over the grid of denominator $m/g$, each $g$ times; the $g$ zero phases contribute at most $g(\abs{I'}/a_0+1)/m\le\abs{I'}/m+1$, and the others at most $\frac gm\sum_{0<k<m/g}\frac1{2\dist{kg/m}}\le1+\log m$. For $I'\subset[E_1/k,2E_1/k]$ this gives
\begin{equation}\label{eq:c-C-fourier}
 \sum_{i\bmod m}\abs{\widehat C(i)}\ll1+E_1/m+\log m\ll K^2N^{o(1)} .
\end{equation}
The indicator of the class $w\equiv c\pmod{q_0}$ is $q_0^{-1}\sum_{j\bmod q_0}e(j(w-c)/q_0)$. Inserting both expansions, the sum over reduced $w\bmod m$ in the class of $e(hw/m)C_{I'}(-(v/k)\overline w)$ becomes a combination, with total coefficient mass $\ll K^2N^{o(1)}$, of Kloosterman sums
\[
 S(h+jm/q_0,\,i';\,m)=\sum_{\substack{w\bmod m\\(w,m)=1}}e\Bigl(\frac{(h+jm/q_0)w+i'\overline w}m\Bigr).
\]
By the Weil--Estermann bound $\abs{S(n_1,n_2;c)}\le\tau(c)(n_1,n_2,c)^{1/2}c^{1/2}$ (Weil \cite{Weil1948} for prime moduli, Estermann \cite{Estermann1961} in general; see \cite[Corollary~11.12]{IwaniecKowalski}), and since $(h+jm/q_0,m)$ divides $hq_0$ and $h\ne0$,
\[
 \abs{S(h+jm/q_0,i';m)}\le\tau(m)\sqrt{m\abs h q_0}\ll N^{o(1)}\sqrt D\,K\abs h^{1/2},
\]
using $m\le2D_1q$ and $q_0\le q\le K$. By Abel summation in $b'$ and \eqref{eq:c-W-var}, which costs the factor $\sup\abs W+\operatorname{Var}W$ while \eqref{eq:c-C-fourier} is uniform over subintervals, the contribution of fixed $(m,c,v,k,f)$ is $\ll K^4D^{-2}\cdot K^2\cdot\sqrt DK\abs h^{1/2}N^{o(1)}$.

\emph{The case $v=0$.} Then $ym=wb$ with $(y,b)=(w,m)=1$ forces $b=m$ and $y=w$; the conditions on $b$ are fixed by $m$, $W$ is constant, and the sum over $w$ is a Ramanujan-type sum bounded by $\max_j\abs{c_m(h+jm/q_0)}\le\abs hq_0$, which is smaller than the bound above.

\emph{Summation.} There are $O(DKN^{o(1)})$ values of $m$, at most $K$ classes $c$, $O(V_0)=O(K^3N^{o(1)})$ values of $v$, and $N^{o(1)}$ values of $k,f,l_1,l_2$. Altogether
\begin{equation}\label{eq:c-rational-bound}
 I\ll DK^5\cdot K^7D^{-3/2}\abs h^{1/2}N^{o(1)}=K^{12}D^{-1/2}\abs h^{1/2}N^{o(1)} .
\end{equation}

\subsubsection{Choice of parameters}\label{sec:c-params}
Choose $r>0$ with $12B_1r<1/80$ and $(A_0+1)r<1/5$, then $j=r/8$, then $0<s<r$ with $B_0s<r\eta_0/2$. Let $c_1=\min(s/4,\ r\eta_0/4,\ j/4,\ 1/200)$. For $0<\abs h\le N^{c_1}$, the separated case gives $I\le N^{-s/2+o(1)}$, \eqref{eq:c-equi-case} gives $I\ll N^{-s}+N^{-r\eta_0/2+o(1)}+N^{-3j/4}$, and \eqref{eq:c-rational-bound} gives $I\le N^{12B_1r-1/20+c_1/2+o(1)}\le N^{-1/40}$, since $D\ge N^{1/10}$. This proves \cref{lem:c-dilation}.

\subsection{The twisted autocorrelation of the arcs}

\begin{proposition}\label{prop:twisted}
There is an absolute $c>0$ such that for large $N$, all $N^{-1/3}\le\eps\le1/L$, and $A$ as in \eqref{eq:c-A},
\[
 \sup_{\theta\in\T}\Bigl|\int_\T A(t)A(t+\theta)e(ht)\,dt\Bigr|\le N^{-c}\qquad(0<\abs h\le N^{c}).
\]
\end{proposition}

\begin{proof}
$A=\sum_{D\in\mathcal D}F_{D,\eps}$, so the integral is a sum of $O(L^2)$ integrals covered by \cref{lem:c-dilation} with $t=u=1$. Take $c=c_1/2$.
\end{proof}

\subsection{Block variance}
\begin{lemma}\label{lem:c-multiplier}
Let $A\colon\T\to[0,\infty)$ be bounded and even with $\mu=\int A>0$, and suppose that for some $c>0$ and all integers $0<\abs h\le N^c$ we have $\abs{\widehat A(h)}\le N^{-c}$ and $\sup_\theta\abs{\int A(t)A(t+\theta)e(ht)\,dt}\le N^{-c}$. Put $k(n)=\widehat A(n)/\mu-\ind\{n=0\}$. Then for $0<\abs h\le N^c$,
\[
 \sup_{\theta}\Bigl|\sum_{n\in\Z}k(n)k(n-h)e(n\theta)\Bigr|\le(\mu^{-2}+2\mu^{-1})N^{-c}.
\]
\end{lemma}

\begin{proof}
Let $\phi=A/\mu-1$, which is real and even with $\widehat\phi=k$. Expanding both factors in Fourier series and using $\widehat\phi(-n)=\widehat\phi(n)$,
\[
 \sum_nk(n)k(n-h)e(n\theta)=e(h\theta)\int_\T\phi(t)\phi(t+\theta)e(ht)\,dt ,
\]
the series converging absolutely by Cauchy--Schwarz. Expanding $\phi(t)\phi(t+\theta)$, the constant term integrates to $0$ against $e(ht)$, the two linear terms have modulus $\abs{\widehat A(\pm h)}/\mu$, and the quadratic term is $\mu^{-2}\int A(t)A(t+\theta)e(ht)\,dt$.
\end{proof}

\begin{lemma}[Block variance]\label{lem:c-blockvar}
Let $A$ be as in \cref{lem:c-multiplier}, let $c'>0$ be such that the bound there is at most $N^{-c'}$ for $0<\abs h\le N^{c'}$, and let $G_{ij}=\widehat A(i-j)/\mu$. Let $0<\kappa\le c'/2$, $n=\lfloor N^\kappa\rfloor$, and partition $[0,N)$ into consecutive blocks $J$ of length $n$ (the last one possibly shorter). For a real vector $y$ with $\abs{y_i}\le1$ supported in $S$, put $a_{i,J}(y)=\sum_{j\in J\setminus\{i\}}G_{ij}y_j$ and $V_i(y)=\sum_J a_{i,J}(y)^2$. Then for every $T\subset S$,
\[
 \sum_{i\in T}V_i(y)\le\sum_{i\in S}\sum_{j\in S\setminus\{i\}}G_{ij}^2+2\abs SN^{-c'/2}.
\]
\end{lemma}

\begin{proof}
Note $G_{ij}=k(i-j)$ for $i\ne j$ and $k(0)=0$. Expanding the squares, the terms with $j=j'$ give $\sum_{j\ne i}G_{ij}^2y_j^2\le\sum_{j\in S\setminus\{i\}}G_{ij}^2$. The terms with $j'=j+h$, $0<\abs h<n$, $j,j+h$ in one block, equal $(b_h*\kappa_h)(i)$, where $b_h(j)=y_jy_{j+h}\ind\{j,j+h\text{ in one block}\}$, $\kappa_h(u')=k(u')k(u'-h)$ and $*$ is convolution on $\Z$ (the vanishing of $k(0)$ removes $j=i$ and $j+h=i$). Since $\|b_h\|_2\le\abs S^{1/2}$ and convolution with $\kappa_h$ has $\ell^2$ operator norm $\sup_\theta\abs{\sum_{u'}\kappa_h(u')e(u'\theta)}\le N^{-c'}$,
\[
 \Bigl|\sum_{i\in T}(b_h*\kappa_h)(i)\Bigr|\le\abs T^{1/2}\|b_h*\kappa_h\|_2\le\abs SN^{-c'}.
\]
Summing over the fewer than $2N^\kappa$ values of $h$ gives the claim.
\end{proof}

For the arcs \eqref{eq:c-A} with $L^{-K}\le\eps\le 1/L$ for a fixed $K$, \cref{lem:c-G2}(a),(c), \cref{prop:twisted} and $\mu^{-1}=N^{o(1)}$ show that \cref{lem:c-blockvar} applies with an absolute $c'>0$; we fix such $c'$ and an absolute $\kappa\in(0,\min(c',1/9)/2]$.

\subsection{Every power of the logarithm}

\begin{theorem}\label{thm:all-logs}
For every fixed $C\ge1$ and $A>0$,
\[
 \log\max\bigl(1,\abs{\Ac_N(C)}\bigr)\ll_{C,A}\frac N{(\log N)^{A}} .
\]
\end{theorem}

\begin{proof}
We show that if the bound holds with exponent $\gamma\ge1$, it holds with exponent $\gamma+1/3$; the case $\gamma=1$ is \cref{thm:general-H}. Fix $\gamma$ and a constant $K_\gamma$ with $\log\max(1,\abs{\Ac_X(C)})\le K_\gamma X(\log X)^{-\gamma}$ for all $X\ge2$. In this proof $o(1)$ denotes quantities tending to $0$ as $X\to\infty$, with $C,\gamma$ and the finitely many exponents involved fixed, and $L_X=\log X$.

For $\beta\ge1$ consider the statement
\begin{quote}
$\mathbf P(\beta)$: for all large $X$, $\Ac_X(C)$ has a partition of cost at most $XL_X^{-\gamma-1/2+o(1)}$ into cells of Hamming diameter at most $XL_X^{-\beta+o(1)}$.
\end{quote}
$\mathbf P(1)$ follows from \cref{lem:c-initial} with $a=\max(10,\gamma+1)$. We show $\mathbf P(\beta)\Rightarrow\mathbf P(\beta+1/4)$. Fix a large $X$, and write $L=L_X$, $m=\lfloor X^{1/32}\rfloor$, $n=\lfloor X^\kappa\rfloor$.

\emph{Step 1: localisation.} Split $[0,X)$ into complete blocks of length $m$ and a remainder, apply the partition of $\mathbf P(\beta)$ at length $m$ to each complete block, and record the remainder verbatim. As $\log m\asymp L$, this costs at most $XL^{-\gamma-1/2+o(1)}+O(m)$. Two words with the same data differ in at most $mL^{-\beta+o(1)}$ places in every interval of $m$ consecutive integers (which meets at most two complete blocks and the common remainder), and in at most $XL^{-\beta+o(1)}$ places in all.

\emph{Step 2: sampling whole blocks.} In each cell of Step 1 fix a representative $x_0$. Let $\alpha=\beta-3/4\ge1/4$ and let $G$ be the matrix of \cref{lem:c-G2} at length $X$ with $\eps=L^{-1-\alpha}$. Partition $[0,X)$ into blocks of length $n$ as in \cref{lem:c-blockvar}. For $x$ in the cell let $y=(x-x_0)/2$, sample each block independently with probability $p=L^{-1/2}$ (indicators $\xi_J$), and set
\[
 a_i(y)=\sum_Ja_{i,J}(y),\qquad\widehat a_i=\frac1p\sum_J\xi_Ja_{i,J}(y).
\]
The centred summands of $\widehat a_i-a_i$ are bounded by $nX^{-1/9}/p$ and the variance is at most $V_i(y)/p$. Let $F_0=\gamma+3$. By \eqref{eq:c-bern-form}, outside an event of probability at most $2L^{-F_0}$,
\begin{equation}\label{eq:c-bern-block}
 \abs{\widehat a_i-a_i}\le C_0\Bigl(\sqrt{V_i(y)F_0\log L/p}+nX^{-1/9}F_0\log L/p\Bigr).
\end{equation}
Choose a realisation with at most $4p\lceil X/n\rceil$ sampled blocks and a set of at most $8XL^{-F_0}$ coordinates where \eqref{eq:c-bern-block} fails. The record of $x$ consists of the indices of the sampled blocks, the restriction of $x$ to each sampled complete block, the restriction of $x$ to the last incomplete block, the exceptional coordinates and the values of $y$ there. The record determines every $\widehat a_i$. Each sampled complete block carries a word of $\Ac_n(C)$, so by the inductive hypothesis the cost of the record is at most
\[
 O(X/n)+4p\Bigl(\frac Xn+1\Bigr)K_\gamma n(\log n)^{-\gamma}+n+O(XL^{-F_0}\log X)\le XL^{-\gamma-1/2+o(1)} .
\]
Here $\log n=\kappa L+o(1)$. The new cells consist of words in a cell of Step 1 with the same record.

\emph{Step 3: comparison.} Let $x,x'$ be in one new cell, $y,y'$ their differences from $x_0$, $z=y-y'$, $T=\supp z$, $t=\abs T$, $S=\supp y\cup\supp y'$. By Step 1, $S$ has at most $mL^{-\beta+o(1)}$ points in every interval of length $m$ and $\abs S\le XL^{-\beta+o(1)}$. The exceptional sets coincide and $z$ vanishes on them; the estimates $\widehat a_i$ coincide. Hence for $i\in T$, by \eqref{eq:c-bern-block} for $y$ and $y'$,
\[
 \abs{((G-I)z)_i}\ll\sqrt{\frac{\log L}p}\Bigl(\sqrt{V_i(y)}+\sqrt{V_i(y')}\Bigr)+o(1).
\]
By \cref{lem:c-blockvar} and \cref{prop:c-sparse} (with $\beta-\alpha=3/4\le1$), $\sum_{i\in T}V_i(y)\le\abs SL^{-\beta+\alpha+o(1)}$, and likewise for $y'$. As in the proof of \cref{thm:two-logs},
\[
 t\le C_QC^2XL^{-1-\alpha}+\sqrt{t\,\abs S\,L^{-\beta+\alpha+1/2+o(1)}}+o(t),
\]
so that $t\le XL^{-1-\alpha+o(1)}+XL^{-2\beta+\alpha+1/2+o(1)}$.
Since $1+\alpha=2\beta-\alpha-1/2=\beta+1/4$, the new cells have diameter at most $XL^{-\beta-1/4+o(1)}$. The total cost is still $XL^{-\gamma-1/2+o(1)}$, since Step 1 used $\mathbf P(\beta)$ only at length $m$. This proves $\mathbf P(\beta+1/4)$.

After finitely many steps $\mathbf P(\beta)$ holds with $\beta>\gamma+1/2$. Each cell then lies in a Hamming ball of radius $XL^{-\beta+o(1)}$, of logarithmic size $XL^{-\gamma-1/2}$ at most, by \eqref{eq:c-binomial}. Hence $\log\abs{\Ac_X(C)}\le XL^{-\gamma-1/2+o(1)}\ll X L^{-\gamma-1/3}$.
\end{proof}

\begin{remark}\label{rem:c-rate}
Running the same argument with exponents that grow slowly with $N$ (all estimates above can be made uniform in exponents up to a small multiple of $\log\log\log N$) gives $\log\abs{\Ac_N(C)}\le N\exp(-c\log\log N\log\log\log N)$ for large $N$. We do not give the details, since \cref{thm:main-count} below is stronger.
\end{remark}

\Needspace{9\baselineskip}
\section{Sieved arcs and the bound \texorpdfstring{$\exp(-a(\log\log N)^2)$}{exp(-a(log log N)\^{}2)}}\label{sec:c-sieved}

\begin{theorem}\label{thm:main-count}
There is an absolute constant $a>0$, and for each $C\ge1$ a constant $K_C$, such that
\[
 \log\max\bigl(1,\abs{\Ac_N(C)}\bigr)\le K_C\,N\exp\bigl(-a(\log\log N)^2\bigr)\qquad(N\ge3).
\]
\end{theorem}

The right side is smaller than $N(\log N)^{-A}$ for every fixed $A$ once $N$ is large, but it is still $N^{1-o(1)}$. The bound alone does not decide whether $\Ac_N(C)$ is nonempty for every $N$. Compared with \cref{thm:all-logs} there are two changes. First, small prime factors are sieved out of the denominators of the arcs; this removes the rational spikes of small nontrivial denominator from the autocorrelation, so that only the arc at zero remains. Second, blocks on which a word has many discrepancies are transmitted separately, which allows a recursion whose children have lengths that are fixed powers of $N$, however many rounds are used. The thresholds in this section are large (for instance we need $(\log Q)^{4e^{1000}}\le U^{500}$ below); they are nevertheless finite and depend only on $C$.

\subsection{A positive sieve}
For large $N$ put
\[
 L=\log N,\quad l=\log L,\quad U=e^{l^2},\quad Q=\lfloor U^{100}\rfloor,\quad \mathcal P=\prod_{p\le Q}p,
\]
let $R_0$ be the least even integer $\ge l^2$, and
\[
 w_d=\sum_{\substack{q\mid(d,\mathcal P)\\\omega(q)\le R_0}}\mu_{\mathrm M}(q),\qquad w_d^*=\ind\{(d,\mathcal P)=1\}.
\]
Every $q$ occurring here satisfies $q\le Q^{R_0}\le M_0$, with $M_0$ as in \cref{lem:c-dilation}. If $\omega((d,\mathcal P))=j$, then $w_d=\sum_{i\le R_0}(-1)^i\binom ji$, which equals $1$ if $j=0$ and $\binom{j-1}{R_0}$ if $j\ge1$ ($R_0$ is even). Hence
\begin{equation}\label{eq:c-sieve-pos}
 w_d\ge w_d^*\ge0,\qquad w_d=w_d^*\ \text{unless}\ \omega((d,\mathcal P))>R_0,\qquad 0\le w_d\le 2^{\omega(d)}\le\tau(d).
\end{equation}

\begin{lemma}\label{lem:c-sieve}
Uniformly for real $D\ge N^{1/8}$,
\[
 \frac1D\sum_{D\le d<2D}(w_d-w_d^*)^2\ll U^{-500},\qquad \frac1D\sum_{D\le d<2D}w_d\asymp\frac1D\sum_{D\le d<2D}w_d^*\asymp\frac1{\log Q}.
\]
\end{lemma}

\begin{proof}
For $j=\omega((d,\mathcal P))>R_0$ we have $(w_d-w_d^*)^2\le4^j\le e^{-1000R_0}F^j$ with $F=4e^{1000}$. Since $F^{\omega(n)}=\sum_{q\mid n\ \text{squarefree}}(F-1)^{\omega(q)}$ and $\#\{D\le d<2D:q\mid d\}\le2D/q$ for $q\le 2D$,
\[
 \frac1D\sum_{D\le d<2D}F^{\omega((d,\mathcal P))}\le2\sum_{q\mid\mathcal P}\frac{(F-1)^{\omega(q)}}q=2\prod_{p\le Q}\Bigl(1+\frac{F-1}p\Bigr),
\]
which is $O_F((\log Q)^{F-1})$, and $e^{-1000R_0}(\log Q)^{F-1}\le U^{-1000}(\log Q)^{F-1}\le U^{-500}$ for large $N$. Next, $\frac1D\sum_dw_d=\sum_q\mu_{\mathrm M}(q)/q+O(Q^{R_0}/D)$, with $q$ restricted as in the definition of $w_d$. Removing the restriction $\omega(q)\le R_0$ changes the sum by at most $e^{-1000R_0}\sum_{q\mid\mathcal P}e^{1000\omega(q)}/q\ll U^{-500}$ by the same argument, and $\sum_{q\mid\mathcal P}\mu_{\mathrm M}(q)/q=\prod_{p\le Q}(1-1/p)\asymp1/\log Q$ by Mertens' theorem. Finally the mean of $w_d-w^*_d\ge0$ is at most the square root of the mean of its square, $O(U^{-250})$.
\end{proof}

For $N^{-1/3}\le\eps\le1/L$ let $A_d$ be as in \eqref{eq:c-A}, and in this section let
\[
 A=\sum_{D\in\mathcal D}\sum_{D\le d<2D}w_dA_d,\qquad A^*=\sum_{D\in\mathcal D}\sum_{D\le d<2D}w_d^*A_d,
\]
$\mu=\int A$, $\mu_*=\int A^*$ and $G_{ij}=\widehat A(i-j)/\mu$.

\begin{lemma}\label{lem:c-G3}
Suppose in addition $\eps\ge U^{-1}$. Then $G$ is real, symmetric and positive semidefinite, and
\begin{enumerate}[label=\textup{(\alph*)}]
\item $\|A-A^*\|_2\ll L\sqrt\eps\,U^{-250}$ and $\mu\asymp\mu_*\asymp\eps L/\log Q$;
\item $\int A^2\ll\mu$, and $\int(A^*)^2\ll\mu_*$;
\item $G_{ii}=1$ and $\max_{0<\abs h<N}\abs{\widehat A(h)}/\mu\le N^{-1/9}$;
\item $y^{\mathsf T}Gy\le C_Q'C^2N\eps$ for every difference $y$ of two words of $\Ac_N(C)$, with $C_Q'$ absolute.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) For fixed $D$ the arcs with denominators in $[D,2D)$ are disjoint, so $\|\sum_{d\sim D}(w_d-w_d^*)A_d\|_2^2\le(2\eps/D)\sum_{d\sim D}(w_d-w_d^*)^2\ll\eps U^{-500}$ by \cref{lem:c-sieve}; sum over the $O(L)$ values of $D$. For a denominator $d$ with $w_d^*=1$ all prime factors exceed $Q$, so $\varphi(d)/d\ge1-\omega(d)/Q\ge1/2$; hence $\sum_{d\sim D}w_d^*\int A_d\asymp(\eps/D)\sum_{d\sim D}w_d^*\asymp\eps/\log Q$ and $\mu_*\asymp\eps L/\log Q$. Finally $0\le\mu-\mu_*\le\|A-A^*\|_2\ll L\sqrt\eps U^{-250}$, which is $o(\mu_*)$ because $\eps\ge U^{-1}$.

(b) By \cref{lem:c-grid}, $\int(A^*)^2\le\mu_*+8(\sum_dw_d^*\eps/d)^2\ll\mu_*+\mu_*^2\ll\mu_*$, and $\int A^2\le2\int(A^*)^2+2\|A-A^*\|_2^2\ll\mu$.

(c) By \eqref{eq:c-sieve-pos}, $\abs{\widehat A(h)}\le\sum_d\tau(d)\abs{c_d(h)}2\eps/d^2\le\eps N^{-1/8+o(1)}$ as in \cref{lem:c-G2}(c); divide by $\mu\gg\eps L/l^2$. Positivity and $G_{ii}=1$ are as before, since $A\ge0$.

(d) As in \cref{lem:c-G2}(d), $\int A_d\abs{P_y}^2\le2C_*C^2\eps^2N/d$, so by \cref{lem:c-sieve}
\[
 \int A\abs{P_y}^2\ll C^2\eps^2N\sum_{D\in\mathcal D}\frac1D\sum_{D\le d<2D}w_d\ll\frac{C^2\eps^2NL}{\log Q}.
\]
Divide by $\mu$.
\end{proof}

\subsection{The twisted autocorrelation of the sieved arcs}

\begin{proposition}\label{prop:dilated}
There is an absolute $c>0$ with the following property. Let $(b_q)_{q\le M_0}$ be any complex numbers with $\abs{b_q}\le1$, $w_d=\sum_{q\mid d,\ q\le M_0}b_q$, and $A=\sum_{D\in\mathcal D}\sum_{D\le d<2D}w_dA_d$ with $N^{-1/3}\le\eps\le1/L$. Then for large $N$,
\[
 \sup_{\theta\in\T}\Bigl|\int_\T A(x)A(x+\theta)e(hx)\,dx\Bigr|\le N^{-c}\qquad(0<\abs h\le N^{c}).
\]
In particular this holds for the sieve weights above.
\end{proposition}

\begin{proof}
Write $A=\sum_{D\in\mathcal D}\sum_{q\le M_0}b_qB_{D,q}$, where $B_{D,q}$ is the sum defining $F_{D,\eps}$ restricted to $q\mid d$. We claim the exact identity
\begin{equation}\label{eq:c-dilation-identity}
 B_{D,q}(x)=\sum_{k,v\ge1}\mu_{\mathrm M}(k)\,F_{D/(k t_kv),\ \eps/(k^2t_kv^2)}(t_kx),\qquad t_k=\frac q{(q,k)},
\end{equation}
in which only finitely many terms are nonzero. Indeed, remove the condition $(a,d)=1$ by $\sum_{k\mid(a,d)}\mu_{\mathrm M}(k)$. For fixed $k$ write $d=kd_2$, $a=ka_1$; the condition $q\mid d$ becomes $t_k\mid d_2$, say $d_2=t_ke_0$, and $a_1$ runs over all residues modulo $t_ke_0$, with radius $\eps/d^2$. The full grid of denominator $t_ke_0$ is the preimage under $x\mapsto t_kx$ of the full grid of denominator $e_0$, and an arc of radius $\varrho<1/(2t_ke_0)$ about a point of the former corresponds to an arc of radius $t_k\varrho$ about its image. So the $k$-term equals $\sum_{e_0}\sum_{a_2\bmod e_0}\ind\{\dist{t_kx-a_2/e_0}\le\eps/(k^2t_ke_0^2)\}$. Grouping $a_2$ by $v=(a_2,e_0)$ and writing $e_0=vd'$ gives the reduced grid of denominator $d'$, radius $\eps/(k^2t_kv^2d'^2)$, with $d'\in[D/(kt_kv),2D/(kt_kv))$. This is \eqref{eq:c-dilation-identity}.

Let $B^{[Y]}_{D,q}$ be the part of \eqref{eq:c-dilation-identity} with $kv\le Y$. Since $\|F_{D',\lambda}\|_1\le4\lambda$ and $\|F_{D',\lambda}\|_\infty\le1$ (for every $D'>0$ and $\lambda\le1/L$, by the spacing of reduced fractions), and dilations preserve Haar measure,
\[
 \|B_{D,q}-B_{D,q}^{[Y]}\|_1\le4\eps\sum_{n>Y}\frac{\tau(n)}{n^2}\ll\frac{\eps(1+\log Y)}Y,\qquad\|B_{D,q}^{[Y]}\|_\infty\le Y(1+\log Y),\qquad 0\le B_{D,q}\le1 .
\]
In $\int B_{D,q}(x)B_{E,q'}(x+\theta)e(hx)dx$ first replace $B_{D,q}$ by $B^{[Y]}_{D,q}$ against the bounded second factor, then $B_{E,q'}$ by $B^{[Y^3]}_{E,q'}$ against the truncated first factor; with $Y=N^\sigma$ this costs $N^{-\sigma+o(1)}$, uniformly in $\theta$ and $h$. The remaining double sum has at most $N^{4\sigma+o(1)}$ terms. Each is an integral of the form in \cref{lem:c-dilation}, with dilations $t_k,t_{k'}\le M_0$, radii parameters at most $\eps\le1/L$, and scales at least $N^{1/8}/(M_0Y^3)\ge N^{1/10}$ and at most $N^{1/4}$, provided $\sigma<1/200$. Taking $\sigma=c_1/10$ and $\abs h\le N^{c_1}$, each pair $(D,q),(E,q')$ contributes at most $N^{4\sigma-c_1+o(1)}+N^{-\sigma+o(1)}\le N^{-\sigma/2}$. There are $O((LM_0)^2)=N^{o(1)}$ pairs, so the proposition holds with $c=\min(c_1,\sigma/3)$.
\end{proof}

By \cref{lem:c-G3}(c), \cref{prop:dilated} and $\mu^{-1}=N^{o(1)}$ for $\eps\ge U^{-1}$, \cref{lem:c-multiplier} and \cref{lem:c-blockvar} apply to the sieved arcs with an absolute $c'>0$; we may and do take the same absolute $\kappa$ and $c'$ as in \cref{sec:c-twisted}, decreasing them if necessary.

\subsection{Only the arc at zero}

\begin{lemma}\label{lem:c-autocorr-sieved}
For $U^{-1}\le\eps\le1/L$ and $\dist\theta>N^{-1/16}$,
\[
 \int_\T A(t)A(t+\theta)\,dt\le\mu^2+O\bigl(\eps^2L\log U+\eps L^3U^{-4}\bigr).
\]
\end{lemma}

\begin{proof}
By Cauchy--Schwarz and \cref{lem:c-G3}(a),(b), replacing $A$ by $A^*$ changes the integral by $O(\|A-A^*\|_2\mu^{1/2})=O(\eps L^{3/2}U^{-250})$, and $\mu_*\le\mu$. So it suffices to treat $A^*$, whose denominators are free of prime factors $\le Q$. We follow the proof of \cref{prop:c-autocorr} with this $U$ (now $U=e^{l^2}$ rather than a power of $L$; the arguments there used only $U\ge L$ and $U=N^{o(1)}$). Separated pairs ($E/D>U^{10}$) contribute at most $\mu_*^2+O(\eps L^7U^{-10})$ by \cref{lem:c-sep}. For a comparable pair $D\le E\le U^{10}D$, the first term of the bound for $R_{d,b'}$ contributes $O(\eps^2)$, and the second is at most $\sum_{G'}(4\eps D/E)\,\mathfrak N_*/H$, where now $\mathfrak N_*$ counts triples $(g,a,f)\in\Pi$ with all three coordinates free of prime factors $\le Q$ and $\dist{gaf\theta}\le\delta$, $\delta=8\eps E/(DG')$. We claim
\[
 \mathfrak N_*\ll H(\delta+U^{-5})\qquad\text{for every bin.}
\]
This gives the lemma: the bins contribute $O(\eps^2/G'+\eps U^{-5})$ each, hence $O(\eps^2+\eps LU^{-5})$ per comparable pair, and there are $O(L\log U)$ comparable pairs.

To prove the claim let $r/q$, $\lambda$, $w$, $x$, $X$, $P$ be as in the proof of \cref{lem:c-triple}. If $\delta>1/2$ the claim is trivial, and if $q>U^{100}$ it follows, since $\mathfrak N_*\le\mathfrak N$, from the case $q>U^{100}$ of the proof of \cref{lem:c-triple}(i), which gives $\mathfrak N\ll H(\delta+U^{-5})$ and uses only $U\ge L$, $H\ge8U^{135}$ and $U^{100}/H\le N^{-1/16}$. Let $q\le U^{100}$, so $q\le Q$. Then $q\ne1$: otherwise $\dist\theta\le U^{100}/H\le N^{-1/16}$. Every prime factor of $q$ is at most $Q$, so the rough coordinates $w$ and $x$ are coprime to $q$, and $\dist{wxr/q}\ge1/q$. Recall $1/16\le wx/H\le16$ and that $wx\lambda/H$ has slope $\asymp\abs\lambda/X$ in $x$.
\begin{itemize}
\item If $\delta\ge1/(8q)$, the complete-block argument of \cref{lem:c-triple} (now with $(w,q)=1$) gives $O(X(\delta+1/q+(1+\abs\lambda)q/X))=O(X(\delta+U^{-5}))$ values of $x$.
\item If $\delta<1/(8q)$ and $\abs\lambda<1/(32q)$, then $\dist{wx\theta}\ge\dist{wxr/q}-\abs{wx\lambda/H}\ge1/q-16\abs\lambda>1/(2q)>\delta$, so no $x$ is counted.
\item If $\delta<1/(8q)$ and $1/(32q)\le\abs\lambda\le1$, a counted $x$ has $\dist{wxr/q}\le\delta+16\abs\lambda$, which confines $wxr\bmod q$, hence $x\bmod q$, to $O(q\abs\lambda)$ classes. In each class the drift meets $O(1)$ intervals $[k-\delta,k+\delta]$, each for an $x$-interval of length $O(\delta X/\abs\lambda)$, so the class contains $O(1+\delta X/(q\abs\lambda))$ counted $x$. In total $O(q\abs\lambda+\delta X)=O(X(\delta+U^{-5}))$.
\item If $\abs\lambda>1$, all $q$ classes may occur, each meeting $O(\abs\lambda)$ intervals, which gives $O(q\abs\lambda+\delta X)=O(X(\delta+U^{-5}))$ again.
\end{itemize}
Here $q\abs\lambda\le U^{100}$ and $X\gg N^{1/24}$. Summing over the $O(P)$ values of $w$ proves the claim.
\end{proof}

\begin{lemma}\label{lem:c-sparse-sieved}
Let $U^{-1/2}\le\delta_0\le L^{-7/8}$ and $\eps=\delta_0L^{-1/4}$. If $S\subset[0,N)$ has at most $8m\delta_0L^{1/8}$ points in every interval of $m$ consecutive integers, then
\[
 \sum_{\substack{i,j\in S\\i\ne j}}G_{ij}^2\ll\abs SL^{-5/8}l^2 ,
\]
and the same bound holds for $\sum_{i\in T}V_i(y)$, for every real $y$ with $\abs{y_i}\le1$ supported in $S$ and every $T\subset S$, with $V_i$ as in \cref{lem:c-blockvar}.
\end{lemma}

\begin{proof}
Use \eqref{eq:c-pairs-identity}. Off the arc $\dist\theta\le N^{-1/16}$, \cref{lem:c-autocorr-sieved} bounds the bracket by $O((\eps^2L\log U+\eps L^3U^{-4})/\mu^2)=O(l^6/L)$, as $\mu\asymp\eps L/l^2$ and $\eps\ge U^{-1}$. On that arc, $R(\theta)\le\int A^2\ll\mu$ by Cauchy--Schwarz, so the bracket is $O(1/\mu)$, and majorising the arc by $\frac{\pi^2}{4m}K_m(\theta)$ gives $\int_{\dist\theta\le N^{-1/16}}\abs{P_S}^2\ll\abs S\delta_0L^{1/8}$. Since $\mu\asymp\delta_0L^{3/4}/l^2$, the total is $O(\abs S(l^6/L+L^{-5/8}l^2))$. The second statement follows from \cref{lem:c-blockvar}.
\end{proof}

\subsection{One refinement step}

Let $f(X)=X^{-1}\log\max(1,\abs{\Ac_X(C)})$, so $0\le f\le\log2$. Recall $m=\lfloor N^{1/32}\rfloor$ and let $n=\lfloor N^\kappa\rfloor$.

\begin{lemma}\label{lem:c-initial-sieved}
For $N\ge N_0(C)$, $\Ac_N(C)$ has a partition of cost at most $NU^{-4}$ into cells of Hamming diameter at most $NL^{-7/8}$.
\end{lemma}

\begin{proof}
Apply Step 1 of the proof of \cref{prop:c-split} to the node $(\Ac_N(C),[0,N))$ with $z=B=B_N\asymp_CL$, $k=N/B$, but with $M=B/(K_1l^2)$ in \cref{lem:c-smallT}, $K_1$ a large absolute constant. Then $\abs T\le2\exp(-c_TK_1l^2)\le U^{-6}$, and $\int_{\T\setminus T}\abs{P_y}^2\le C_WK_1^2kl^4$. The high eigenspace has dimension at most $2NU^{-6}$; covering at radius $\sqrt k$ costs $O(NU^{-6}\log L)\le NU^{-4}$, and two words in one class differ in at most $4(k+2C_WK_1^2kl^4)\ll_CNl^4/L\le NL^{-7/8}$ places.
\end{proof}

\begin{lemma}\label{lem:c-refine}
Let $N\ge N_0(C)$, $U^{-1/3}\le\delta_0\le L^{-7/8}$, and let $\mathcal C\subset\Ac_N(C)$ have Hamming diameter at most $N\delta_0$. Then $\mathcal C$ has a partition of cost at most
\[
 N\bigl(L^{-1/8}f(m)+5L^{-1/8}f(n)+U^{-4}\bigr)
\]
into cells of Hamming diameter at most $N\delta_0L^{-1/5}$.
\end{lemma}

\begin{proof}
\emph{Marking expensive blocks.} Fix $x_1\in\mathcal C$. For $x\in\mathcal C$ mark the complete blocks of length $m$ on which $x$ differs from $x_1$ in more than $m\delta_0L^{1/8}$ places; there are at most $N/(mL^{1/8})$ of them. Subdivide $\mathcal C$ according to the set of marked blocks, the restriction of $x$ to the marked blocks (each a word of $\Ac_m(C)$) and to the final remainder. The cost is at most $N/m+(N/(mL^{1/8}))\,mf(m)+m\le N(L^{-1/8}f(m)+U^{-5})$. In each subcell choose a representative $x_0$. For $x,x'$ in one subcell, $y=(x-x_0)/2$ and $y'=(x'-x_0)/2$ vanish on the marked blocks and the remainder, and on every unmarked complete block each of them has at most $2m\delta_0L^{1/8}$ nonzero entries. Hence $S=\supp y\cup\supp y'$ has at most $8m\delta_0L^{1/8}$ points in every interval of length $m$, and $\abs S\le2N\delta_0$.

\emph{Sampling.} Let $\eps=\delta_0L^{-1/4}$, let $G$ be the sieved matrix, $p=L^{-1/8}$, and sample the blocks of length $n$ independently with probability $p$ as in the proof of \cref{thm:all-logs}. By \eqref{eq:c-bern-form} with $F=7l^2$, outside an event of probability at most $2U^{-7}$,
\[
 \abs{\widehat a_i-a_i}\le C_B\Bigl(\sqrt{7l^2V_i(y)/p}+7l^2nN^{-1/9}/p\Bigr).
\]
Choose a realisation with at most $4p\lceil N/n\rceil$ sampled blocks and at most $8NU^{-7}$ exceptional coordinates, and record the sampled indices, the restriction of $x$ to the sampled complete blocks and to the last incomplete block, and the exceptional coordinates with the values of $y$. The cost is at most $N(5L^{-1/8}f(n)+U^{-5})$.

\emph{Comparison.} For $x,x'$ with the same record, let $z=y-y'$, $T=\supp z$, $t=\abs T$. Exactly as before, using \cref{lem:c-G3}(d), \cref{lem:c-sparse-sieved} and $nN^{-1/9}l^2/p=o(1)$ (as $\kappa<1/9$), we obtain for an absolute constant $C_5$
\[
 t\le C_Q'C^2N\delta_0L^{-1/4}+C_5\sqrt{\frac{l^2}p}\sqrt{t\cdot N\delta_0L^{-5/8}l^2}+\frac t4\le C_Q'C^2N\delta_0L^{-1/4}+C_5\sqrt{t\,N\delta_0L^{-1/2}l^4}+\frac t4 ,
\]
whence $t\le N\delta_0L^{-1/5}$ for $N\ge N_0(C)$. The two subdivisions together cost at most the stated amount, as $2U^{-5}\le U^{-4}$.
\end{proof}

\subsection{Proof of \texorpdfstring{\cref{thm:main-count}}{the main counting theorem}}
Let $N\ge N_0(C)$. Start from \cref{lem:c-initial-sieved} and apply \cref{lem:c-refine} to every cell, with $\delta_0=L^{-7/8}L^{-s/5}$ in round $s=0,1,\dots$, as long as $\delta_0\ge U^{-1/3}$; this takes at most $\frac53l+1\le2l$ rounds. The final cells have diameter at most $NU^{-1/3}$, so each has at most $\exp(O(Nl^2U^{-1/3}))$ elements by \eqref{eq:c-binomial}. Hence
\begin{equation}\label{eq:c-recursion}
 f(N)\le C_2\Bigl[lL^{-1/8}\bigl(f(m)+f(n)\bigr)+U^{-1/4}\Bigr]
\end{equation}
with an absolute $C_2$, for $N\ge N_0(C)$.

Choose an absolute $a\in(0,1/8)$ with $2a\max(\log32,\abs{\log\kappa})<1/16$. For $X\in\{m,n\}$ we have $\log\log X=l-\xi+o(1/l)$ with $\xi\in\{\log32,\ \abs{\log\kappa}\}$, so
\[
 \exp\bigl(-a(\log\log X)^2\bigr)\le\exp\bigl(-al^2+2a\xi l+o(1)\bigr)\le2U^{-a}L^{1/16}.
\]
Let $N_1\ge N_0(C)$ be such that for $N\ge N_1$: $8C_2lL^{-1/16}\le1/2$, $C_2U^{-1/4}\le\frac12U^{-a}$, and $m,n\ge3$. Put
\[
 K_C=\max\Bigl(1,\ \max_{3\le X<N_1}f(X)\,e^{a(\log\log X)^2}\Bigr).
\]
We prove $f(N)\le K_Ce^{-a(\log\log N)^2}$ for all $N\ge3$ by strong induction. For $N<N_1$ this is the choice of $K_C$. For $N\ge N_1$, the induction hypothesis for $m,n<N$ and \eqref{eq:c-recursion} give
\[
 f(N)\le C_2lL^{-1/8}\cdot4K_CU^{-a}L^{1/16}+C_2U^{-1/4}\le\tfrac12K_CU^{-a}+\tfrac12U^{-a}\le K_CU^{-a}=K_Ce^{-a(\log\log N)^2}.
\]
This proves \cref{thm:main-count}. \qed

\begin{remark}\label{rem:c-larger-envelopes}
The same scheme should give a bound of the same shape, with $a$ depending on $s$, for the larger envelopes $H(d)=C\sqrt d(\log 2d)^s$ with fixed $0\le s<1/2$. One takes $V=L^{1-2s}$ in place of $L$ in the sampling thresholds, $\eps=\delta_0L^{-2s}V^{-1/4}$ (which is at most $L^{-1-(1-2s)/8}$, so all arc estimates remain valid), and $U^{-1/2}\le\delta_0\le V^{-7/8}$; each round then gains $V^{-1/5}$. We have only checked the parameter bookkeeping of this extension, not written it out, and we do not claim it as a theorem. The computation breaks down at $s=1/2$.
\end{remark}

\part*{Part II. The vector relaxation and local sign laws}
\providecommand{\norm}[1]{\lVert #1\rVert}

\section{The vector endpoint}\label{sec:vector}

Throughout this part $\dist{t}$ is the distance from $t\in\R$ to the nearest
integer, $e(t)=\exp(2\pi i t)$, and $\T=\R/\Z$ carries Haar probability.
For $m\ge1$ put $D_m(t)=\sum_{j=0}^{m-1}e(jt)$, so that
\begin{equation}\label{v:eq:dirichlet}
  \abs{D_m(t)}\le \frac{1}{2\dist{t}}\qquad(t\notin\Z),
\end{equation}
since $\abs{D_m(t)}=\abs{\sin(\pi mt)}/\abs{\sin(\pi t)}$ and
$\abs{\sin\pi t}\ge2\dist{t}$.

What remains of the endpoint problem if the signs can point in different
directions? A probability measure on the circle gives unit vectors by taking
the real and imaginary parts of $e(nt)$ in $L^2$. By \eqref{v:eq:dirichlet},
it suffices to bound a single integral for each step $d$. The same measure
must work for every step.

\begin{theorem}\label{thm:vector-measure}
For every $\eta>0$ there are a probability measure $\sigma$ on $\T$ and constants
$C_0,c>0$ with the following properties.
\begin{enumerate}[label=\textup{(\roman*)}]
\item $\supp\sigma$ is a compact set of badly approximable numbers: there is
  $A$ such that every point of $\supp\sigma$, or its negative modulo one, has
  all continued-fraction digits in $\{1,\dots,A\}$.
\item $\sigma$ is symmetric \textup{(}$\sigma(-E)=\sigma(E)$\textup{)},
  $\sigma(I)\le C_0\abs I^{\delta}$ for every arc $I$, where $\delta>1-\eta$,
  and $\supp\sigma$ has Hausdorff dimension $\delta$. In particular $\sigma$ is
  nonatomic.
\item For every integer $d\ge1$,
  \begin{equation}\label{v:eq:main-moment}
    \int_{\T}\frac{d\sigma(t)}{\dist{dt}^2}\le C_0\,d .
  \end{equation}
\item $\abs{\widehat\sigma(n)}\le C_0\exp\bigl(-c(\log(2+\abs n))^{1/3}\bigr)$
  for all $n\in\Z$.
\end{enumerate}
\end{theorem}

The unreviewed working draft of Davis dated 12 December 2026
\cite{DavisVectorDraft} contains an argument for the vector endpoint and its
inverse-square estimate. It uses full shells of continued fractions over a
large alphabet, bilinear minor-arc estimates, a lattice count using the Weil
bound, scalar renewal with congruence mixing, and deletion of overloaded
cylinders. The converse in \cref{prop:vector-optimal}\,(a) and optimality
also appear there. The entropy argument of \cite{DavisCollection} gives the
necessary spectral condition \eqref{v:eq:spectral-test}.
We develop this approach in detail, keeping the quantitative Fourier decay
in part~(iv) for the local sign construction. In particular we give the
full-shell estimate in \cref{prop:minor-arcs}, the all-modulus contraction in
\cref{v:lem:contraction} and the simultaneous deletions in \cref{sec:v:construction}.

\begin{corollary}\label{cor:vector-sums}
Let $\sigma$ be as in \cref{thm:vector-measure} and put
$v_n(t)=(\cos2\pi nt,\sin2\pi nt)\in L^2(\sigma;\R^2)$ for $n\ge0$. These are unit
vectors, and for all $a\ge0$ and $m,d\ge1$,
\[
  \Bigl\|\sum_{j=0}^{m-1}v_{a+jd}\Bigr\|\le\tfrac12\sqrt{C_0\,d}.
\]
Equivalently, the real stationary kernel $G(h)=\widehat\sigma(h)$ is positive
semidefinite on every finite set of integers, has $G(0)=1$, and satisfies
$\sum_{i,j\in P}G(i-j)\le C_0d/4$ for every finite progression $P$ of step $d$.
\end{corollary}

\begin{proof}
Identify $\R^2$ with $\CC$. Then $\norm{\sum_{j<m}v_{a+jd}}^2
=\int\abs{D_m(dt)}^2\,d\sigma(t)\le\frac14\int\dist{dt}^{-2}d\sigma$ by
\eqref{v:eq:dirichlet}; $\sigma$ has no atoms, so $dt\notin\Z$ for
$\sigma$-almost every $t$. Apply \eqref{v:eq:main-moment}. The inner products
are $\langle v_i,v_j\rangle=\int\cos(2\pi(i-j)t)\,d\sigma=\widehat\sigma(i-j)$,
the last equality by symmetry.
\end{proof}

\begin{proposition}\label{prop:vector-optimal}
Let $(u_n)_{n\ge0}$ be unit vectors in a real Hilbert space and
$H\colon\N\to[0,\infty)$ a function with
$\norm{\sum_{j<m}u_{a+jd}}\le H(d)$ for all $a\ge0$ and $m,d\ge1$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item There is a probability measure $\lambda$ on $\T$ such that for every $d\ge1$
  \begin{equation}\label{v:eq:spectral-test}
    \lambda\{t: dt\in\Z\}=0\qquad\text{and}\qquad
    \int_{\T}\frac{d\lambda(t)}{\dist{dt}^2}\le 2\pi^2H(d)^2 .
  \end{equation}
\item $\sum_{d\le Q}H(d)^2\ge Q^2/(2\pi^2)$ for every $Q\ge1$. In particular
  $\limsup_{d\to\infty}H(d)/\sqrt d\ge1/\pi$, so a bound $H(d)=o(\sqrt d)$ is
  impossible.
\end{enumerate}
\end{proposition}

\begin{proof}
Work in the complexification and put $F_M(t)=\sum_{n<M}u_ne(nt)$. Since
$\int_{\T}\norm{F_M(t)}^2dt=M$ by Parseval, the measure
$\lambda_M=M^{-1}\norm{F_M(t)}^2dt$ is a probability. Let $\lambda$ be a weak-$*$ limit of a subsequence.

Fix $m,d\ge1$. Then
$F_M(t)\overline{D_m(dt)}=\sum_k e(kt)\,w_k$ with
$w_k=\sum_{j<m,\ 0\le k+jd<M}u_{k+jd}$. Each $w_k$ is a sum over a
progression of step $d$ starting at a nonnegative index, so
$\norm{w_k}\le H(d)$, and $w_k\neq0$ for at most $M+md$ values of $k$. Parseval
gives $\int\abs{D_m(dt)}^2d\lambda_M\le(1+md/M)H(d)^2$, and in the limit
$\int\abs{D_m(dt)}^2d\lambda\le H(d)^2$. On $\{dt\in\Z\}$ the integrand is
$m^2$, so this set is $\lambda$-null. For $dt\notin\Z$,
$\abs{D_m(dt)}^2=\abs{1-e(mdt)}^2/\abs{1-e(dt)}^2$, whose Ces\`aro mean over
$m\le M'$ tends to $2/\abs{1-e(dt)}^2$ as $M'\to\infty$. Fatou's lemma and
$\abs{1-e(x)}\le2\pi\dist x$ give \eqref{v:eq:spectral-test}.

For (b), Dirichlet's theorem gives for every $t$ some $1\le d\le Q$ with
$\dist{dt}<1/Q$, hence $\sum_{d\le Q}\dist{dt}^{-2}\ge Q^2$ wherever the terms
are finite. Integrating against $\lambda$ and using (a),
$2\pi^2\sum_{d\le Q}H(d)^2\ge Q^2$. If $H(d)^2\le\kappa d$ for $d\ge d_0$, the
left side is at most $O_{d_0}(1)+\pi^2\kappa Q(Q+1)$, which forces
$\kappa\ge1/\pi^2$.
\end{proof}

Thus \cref{cor:vector-sums} is optimal up to the constant even among all
Hilbert-space relaxations. It also limits lower-bound methods for signs: an
argument that uses only stationarity, positive semidefiniteness, unit diagonal
and the progression second moments $\sum_{i,j\in P}G(i-j)\ll d$ cannot rule out
endpoint signings, because the kernel of \cref{cor:vector-sums} satisfies all
of these.

The measure itself is not the spectrum of a sign process.

\begin{corollary}\label{cor:bsw}
No finite-valued wide-sense stationary process $(X_n)_{n\in\Z}$ has spectral
measure $c\,\sigma$ with $c>0$, for $\sigma$ as in \cref{thm:vector-measure}.
\end{corollary}

\begin{proof}
Every point of $\supp\sigma$ lies at distance at least $1/(A+2)$ from $0$ by
\cref{v:lem:cylinders}\,(a) below, so $\supp\sigma\neq\T$. By
\cite[Theorem~3]{BSW}, a finite-valued wide-sense stationary process whose
spectral measure has support different from $\T$ is periodic. The spectral
measure of a periodic process is supported on finitely many roots of unity,
whereas $\sigma$ has no atoms.
\end{proof}

We prove \cref{thm:vector-measure} in \crefrange{sec:v:cf}{sec:v:construction}.
\Cref{sec:v:cf} collects facts about continued fractions with bounded digits.
\Cref{sec:v:minor,sec:v:major} estimate the exponential sum over a full shell of
continued-fraction denominators on the minor and major arcs.
\Cref{sec:v:construction} deletes overloaded cylinders and proves the theorem.

\section{Continued fractions with bounded digits}\label{sec:v:cf}

Fix an integer $A\ge2$. For $a\in\{1,\dots,A\}$ let
$g_a=\begin{pmatrix}0&1\\1&a\end{pmatrix}$, acting on $[0,1]$ by
$g_a\cdot t=1/(a+t)$. Let $\mathcal P=\{g_ag_b\}$ be the set of \emph{digit pairs}
and $\Gamma$ the monoid generated by $\mathcal P$, that is, all products of an even
number of the $g_a$, including the identity. A product of two words is read as
a concatenation, and $g$ is a \emph{prefix} of $g'$ if $g'=gh$ with $h\in\Gamma$.
Note $g_ag_b=L_aT_b$ with
$L_a=\begin{pmatrix}1&0\\a&1\end{pmatrix}$, $T_b=\begin{pmatrix}1&b\\0&1\end{pmatrix}$.

For $g=\begin{pmatrix}g_{11}&g_{12}\\g_{21}&g_{22}\end{pmatrix}\in\Gamma$ write
$\abs g=g_{22}$, $g\cdot t=(g_{11}t+g_{12})/(g_{21}t+g_{22})$ and
$J_g(t)=g_{21}t+g_{22}$. Then $\det g=1$ and $\abs{(g\cdot t)'}=J_g(t)^{-2}$.
Let $K$ be the set of irrationals $[0;a_1,a_2,\dots]$ with all $a_i\le A$, let
$\delta=\delta_A=\dim_HK$, and for $g\in\Gamma$ put $I_g=g\cdot[0,1]$ and
$K_g=g\cdot K$. If $g=g_{a_1}\cdots g_{a_{2n}}$ then $K_g$ is the set of points
of $K$ whose expansion begins with $a_1,\dots,a_{2n}$, and $K_g=K\cap I_g$.

By \cite{Hensley1992}, $1-\delta_A=6/(\pi^2A)+O(\log A/A^2)$; see also
\cite[Remark~1.11]{BourgainKontorovich}. In particular $\delta_A\to1$, and we
fix $A$ so large that
\begin{equation}\label{v:eq:delta}
  \delta>1-10^{-7}.
\end{equation}
This requires an alphabet of size of order $10^7$; nothing depends on its
precise value. All implied constants in this part may depend on $A$ and on the
cutoffs $\psi,\chi$ fixed below, and on nothing else unless indicated.

\begin{lemma}\label{v:lem:matrices}
Let $g,h\in\Gamma$ and $t\in[0,1]$.
\begin{enumerate}[label=\textup{(\alph*)}]
\item The entries of $g$ are nonnegative and $\abs g$ is a largest entry.
  If $g\ne1$, then $g_{11}\le g_{21}$, $g_{12}\le g_{22}$ and every entry
  is at least $\abs g/(A+1)^2$.
\item $\abs g\abs h\le\abs{gh}\le2\abs g\abs h$; if $h\in\mathcal P$ then
  $2\abs g\le\abs{gh}\le2(1+A^2)\abs g$.
\item $J_{gh}(t)=J_g(h\cdot t)J_h(t)$ and $\abs g\le J_g(t)\le2\abs g$.
\item If $g$ is a product of $n$ digit pairs then
  $\abs{(g\cdot t)'}\le4^{-n}$, and $\abs{J_g'(t)/J_g(t)}\le1$.
\item Let $z=(u,Z)^t$ be a primitive integer vector with $0\le u\le Z$,
  $Z\ge1$. Then $gz$ is primitive, $0\le(gz)_1\le(gz)_2$ and
  $Z\abs g\le(gz)_2=ZJ_g(u/Z)\le2Z\abs g$. The maps $g\mapsto gz$ and
  $g\mapsto(g_{21},g_{22})$ are injective on $\Gamma$.
\end{enumerate}
\end{lemma}

\begin{proof}
For $g=1$ parts (a)--(d) follow directly from the definitions. For $g=g_{a_1}\cdots g_{a_k}$ with $k\ge2$ one has
$g=\begin{pmatrix}p_{k-1}&p_k\\q_{k-1}&q_k\end{pmatrix}$, where $p_j/q_j$ are the
convergents of $[0;a_1,\dots,a_k]$. Since $q_{j-1}\le q_j\le(A+1)q_{j-1}$,
$p_j\le q_j$ and $p_j/q_j\ge1/(a_1+1)$ for $j\ge1$, (a) follows. Part (b) follows
from $(gh)_{22}=g_{21}h_{12}+g_{22}h_{22}$ and (a), with
$\abs{g_ag_b}=1+ab\in[2,1+A^2]$. Part (c) is the chain rule for the
second coordinate of $g\begin{pmatrix}t\\1\end{pmatrix}$, together with (a).
For (d), a digit pair $g_ag_b=\begin{pmatrix}1&b\\a&1+ab\end{pmatrix}$ has
$J\ge2$ on $[0,1]$, so its derivative is at most $1/4$; also
$J_g'/J_g=g_{21}/(g_{21}t+g_{22})\le1$.
In (e), primitivity follows from $\det g=1$. The inequalities hold directly for $g=1$ and follow from (a) and (c) otherwise.
For injectivity: $g_{21}/g_{22}=q_{2n-1}/q_{2n}=[0;a_{2n},\dots,a_1]$, and a
rational number has at most one continued-fraction expansion of each length
parity, so $g\mapsto(g_{21},g_{22})$ is injective. Similarly fix an expansion
$u/Z=[0;b_1,\dots,b_l]$ (empty if $u=0$, and $[0;1]$ if $u=Z=1$). The ratio
$(gz)_1/(gz)_2=g\cdot(u/Z)=[0;a_1,\dots,a_{2n},b_1,\dots,b_l]$ has length of the
parity of $l$, so it determines $a_1,\dots,a_{2n}$; as $gz$ is primitive with
positive second coordinate, it determines $g$.
\end{proof}

\begin{lemma}\label{v:lem:cylinders}
\begin{enumerate}[label=\textup{(\alph*)}]
\item $K\subset[1/(A+1),\,1-1/(A+2)]$, and for $g\in\Gamma$ and $t\in K_g$ the
  distance from $t$ to the endpoints of $I_g$ is at least
  $1/(4(A+2)\abs g^2)$. The interval $I_g$ has length between
  $1/(2\abs g^2)$ and $1/\abs g^2$.
\item If neither of $g,h\in\Gamma$ is a prefix of the other then $K_g\cap
  K_h=\emptyset$ and $I_g,I_h$ have disjoint interiors.
\item For every $t\in K$ and integer $d\ge1$, $\dist{dt}\ge1/((A+2)d)$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) A point $[0;a_1,\dots]$ lies between $1/(a_1+1)$ and
$1/(a_1+1/(A+1))$. If $t=g\cdot s$ with $s\in K$ then $s,1-s\ge1/(A+2)$ and
$\abs{(g\cdot\,)'}\ge(2\abs g)^{-2}$ on $[0,1]$ by
\cref{v:lem:matrices}\,(c); the length of $I_g$ is
$1/(g_{22}(g_{21}+g_{22}))$. (b) is the usual nesting of cylinder intervals.
(c) Let $p$ be the integer nearest to $dt$. If $\abs{t-p/d}\ge1/(2d^2)$ we are
done. Otherwise, by Legendre's theorem \cite[Theorem~19]{Khinchin}, $p/d$ in
lowest terms is a convergent $p_k/q_k$ of $t$, and $d=lq_k$ for some $l\ge1$.
By the standard identity
$\abs{q_kt-p_k}=1/(q_kt_{k+1}+q_{k-1})$ with $t_{k+1}=[a_{k+1};a_{k+2},\dots]
<A+1$, we get $\abs{q_kt-p_k}\ge1/((A+2)q_k)$ and hence
$\dist{dt}=l\abs{q_kt-p_k}\ge l^2/((A+2)d)$.
\end{proof}

\subsection*{The conformal measure}
The digit-pair maps $g_ag_b$, $a,b\le A$, are uniform contractions of $[0,1]$
(their derivatives are at most $1/4$ in modulus), so they form a finite conformal
iterated function system with limit set $K$ (up to the countable set of rationals,
which is $\mathcal H^\delta$-null), and $0<\mathcal H^\delta(K)<\infty$ by \cite[Lemma~3.14]{MauldinUrbanski1996}
(conformality of the resulting measure is \cite[Theorem~6]{Hofbauer1992}, as explained
in \cite[\S6.7]{JordanSahlsten}), and the normalized restriction
\[
  \nu=\mathcal H^\delta(K)^{-1}\,\mathcal H^\delta|_K
\]
is a $\delta$-conformal probability for the Gauss map: $\int\mathcal L_1f\,d\nu
=\int f\,d\nu$ for bounded Borel $f$, where $\mathcal L_1f(t)=\sum_{a\le
A}(a+t)^{-2\delta}f(g_a\cdot t)$. Applying this to $f=\ind_{g_a\cdot E}$ and
iterating with the chain rule gives
\begin{equation}\label{v:eq:conformal}
  \nu(g\cdot E)=\int_EJ_g^{-2\delta}\,d\nu\qquad(g\in\Gamma,\ E\subset K\ \text{Borel}).
\end{equation}

For $T\ge1$ let $\Gamma^*_T$ be the set of \emph{first crossings} of $T$: the
$g\in\Gamma$ with $\abs g\ge T$ all of whose proper prefixes in $\Gamma$ have
norm less than $T$.

\begin{lemma}\label{v:lem:measure}
\begin{enumerate}[label=\textup{(\alph*)}]
\item $(2\abs g)^{-2\delta}\le\nu(K_g)\le\abs g^{-2\delta}$ for $g\in\Gamma$.
\item $\Gamma^*_T$ is prefix-free, $T\le\abs g\le2(1+A^2)T$ on it,
  $\{K_g:g\in\Gamma^*_T\}$ partitions $K$, and
  $\#\Gamma^*_T\le(4(1+A^2)T)^{2\delta}$.
\item $\#\{g\in\Gamma:H\le\abs g<2H\}\le(4H)^{2\delta}$, and hence
  $\#\{g\in\Gamma:\abs g\le H\}\ll H^{2\delta}$, for $H\ge1$.
\item $\nu(I)\ll\abs I^{\delta}$ for every interval $I$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) is \eqref{v:eq:conformal} with $E=K$ and \cref{v:lem:matrices}\,(c).
(b) Every point of $K$ has even prefixes of unbounded norm, the first of norm
$\ge T$ is unique, and one more digit pair multiplies the norm by at most
$2(1+A^2)$. The count follows from (a) and disjointness. (c) If $g$ is a proper
prefix of $g'$ then $\abs{g'}\ge2\abs g$ by \cref{v:lem:matrices}\,(b), so the
words in the range are prefix-free; use (a). (d) Let $\abs I=\ell\le1$ and
$T=\ell^{-1/2}$. The intervals $I_g$, $g\in\Gamma^*_T$, have disjoint interiors
and length at least $\ell/(8(1+A^2)^2)$, so $O(1)$ of them meet $I$, each of
$\nu$-mass at most $T^{-2\delta}=\ell^\delta$.
\end{proof}

\subsection*{The transfer operator}
Let $\mathcal L_0f(t)=\sum_{h\in\mathcal P}J_h(t)^{-2\delta}f(h\cdot t)$ act on
$C^1([0,1])$. We need a strictly positive function $\phi_0$ on the whole
interval satisfying $\mathcal L_0\phi_0=\phi_0$. Here is a direct construction.
By \eqref{v:eq:conformal} and the partition of $K$ into $K_h$ for $h\in\mathcal P$,
we have $\int\mathcal L_0 f\,d\nu=\int f\,d\nu$. In particular
$F_n=\mathcal L_0^n1$ has integral one. It is the sum of $J_w^{-2\delta}$
over words of $n$ digit pairs. By \cref{v:lem:matrices}\,(c), each summand
varies by a factor at most $2^{2\delta}$ on $[0,1]$, so
$2^{-2\delta}\le F_n\le2^{2\delta}$. Since $J_w$ is affine and
$\abs{J'_w/J_w}\le1$, the absolute values of the first two derivatives of each
summand are bounded by a constant times that summand. Thus $(F_n)$ is bounded
in $C^2$. By Arzel\`a--Ascoli a subsequence of
$N^{-1}\sum_{n<N}F_n$ converges in $C^1$ to a strictly positive $\phi_0$.
Applying $\mathcal L_0-I$ to these averages gives $(F_N-1)/N\to0$ in $C^1$,
as required.

\subsection*{The renewal input}
We use one external counting theorem, in the following form.

\begin{theorem}[Magee--Oh--Winter]\label{v:thm:mow}
There are $\eps_0>0$ and a set $I_*\subset[0,1]$ with $h\cdot[0,1]\subset I_*$
for every product $h$ of two digit pairs, such that the following holds. For
$t\in I_*$ and $g\in\Gamma$ put
\[
  \tau_g(t)=2\log J_g(t)+\log\bigl(1+(g\cdot t)^2\bigr)-\log(1+t^2).
\]
For every nonnegative $p\in C^1([0,1])$ and $t\in I_*$ there is $C(t,p)\ge0$,
linear in $p$, with $\sup_{t\in I_*}C(t,1)<\infty$, such that uniformly in
$t\in I_*$ and $s\ge0$
\begin{equation}\label{v:eq:renewal}
  \sum_{g\in\Gamma:\ \tau_g(t)\le s}p(g\cdot t)
  =C(t,p)\,e^{\delta s}+O\bigl(e^{(\delta-\eps_0)s}\norm{p}_{C^1}\bigr).
\end{equation}
\end{theorem}

\begin{remark}\label{v:rem:mow}
In the notation of \cite{MageeOhWinter}, $\Gamma$ is the semigroup of
\S2.1 (case II, continued fractions), $I_*$ is the corresponding domain,
$\tau_g$ is the Cayley distortion of \cite[Definition~7]{MageeOhWinter}, and the
left side of \eqref{v:eq:renewal} is the counting function of
\cite[\S3.2]{MageeOhWinter} at modulus $q=1$. The asymptotic is
\cite[Lemma~16]{MageeOhWinter} at $q=1$ followed by the positivity argument in
the proof of \cite[Proposition~17]{MageeOhWinter}, which requires nonnegative
weights. We note that \cite[Lemma~16]{MageeOhWinter} is stated there without
proof, as a straightforward adaptation of \cite[Proposition~10.2]{BGS}
(Proposition~3 in arXiv:0912.5021). We use it only at modulus one; all congruence information below comes
from \cref{v:lem:contraction} instead.
\end{remark}

\section{Minor arcs for a full shell}\label{sec:v:minor}

Fix once and for all $\psi\in C_c^\infty((0,\infty))$ with $0\le\psi\le1$,
$\psi=1$ on $[1,2]$ and $\supp\psi\subset[1/2,4]$. This single cutoff is used in
this section and in \cref{sec:v:major,sec:v:construction}. Let $N\ge2$ be real
and let $z=(u,Z)^t$ be primitive with $0\le u\le Z$ and
$1\le Z\le N^{1/10000}$. Put
\begin{equation}\label{v:eq:shell}
  m_g=e_2^tgz,\qquad
  \mathcal S(\theta)=\sum_{g\in\Gamma}\psi(m_g/N)\,e(\theta m_g),\qquad
  W=(N/Z)^{2\delta}.
\end{equation}
By \cref{v:lem:matrices}\,(e) only $g$ with $N/(4Z)\le\abs g\le4N/Z$
contribute, so by \cref{v:lem:measure}\,(c) there are $O(W)$ terms. For
$B\ge1$ let $\mathfrak M_B\subset\T$ be the union of the arcs
$\abs{\theta-a/q}\le B/N$ over reduced fractions with $q\le B$.

\begin{proposition}\label{prop:minor-arcs}
Uniformly for $2\le B\le N^{0.03}$ and $z$ as above,
\[
  \int_{\T\setminus\mathfrak M_B}\abs{\mathcal S(\theta)}^2\,d\theta
  \ll W^2N^{-1}B^{-1/4}.
\]
\end{proposition}

The point is that $\mathcal S$ runs over the \emph{full} shell. A bound for a
large selected subfamily of words would not suffice for the deletions in
\cref{sec:v:construction}, where a fixed probability measure must be trimmed.

\subsection{Exact factorizations}
Let $1<X\le c_1N/Z$, for a small constant $c_1$ depending on $A$.
Every $g$ with $\psi(m_g/N)\ne0$ has $\abs g\ge N/(4Z)\ge X$, so it has a unique
prefix $g_1\in\Gamma^*_X$, and $g=g_1g_2$ with
$N/(16(1+A^2)XZ)\le\abs g/(2\abs{g_1})\le\abs{g_2}\le\abs g/\abs{g_1}\le4N/(XZ)$
by \cref{v:lem:matrices}\,(b). Conversely $(g_1,g_2)\mapsto
g_1g_2$ is injective on $\Gamma^*_X\times\Gamma$, since $g_1$ is recovered as
the first crossing of $X$ inside $g_1g_2$. Hence, with
$\Gamma_2=\{h\in\Gamma:N/(16(1+A^2)XZ)\le\abs h\le4N/(XZ)\}$,
\begin{equation}\label{v:eq:two-factor}
  \mathcal S(\theta)=\sum_{g_1\in\Gamma^*_X}\sum_{g_2\in\Gamma_2}
  \psi\bigl(\langle x,y\rangle/N\bigr)\,e\bigl(\theta\langle x,y\rangle\bigr),
  \qquad x=g_1^te_2,\ y=g_2z,
\end{equation}
where products not in the support simply have weight zero. Here
$x=(g_{1,21},g_{1,22})^t$ has entries in $[X/(A+1)^2,\,2(1+A^2)X]$, and
$N/(16(1+A^2)X)\le y_2\le8N/X$, $0\le y_1\le y_2$. Both maps are injective by \cref{v:lem:matrices}\,(e).
Similarly, if $Y>1$ and $XY\le c_1N/Z$ we may cut a second first crossing of $Y$ from
$g_1^{-1}g$ and obtain three factors $g=g_1g_2g_3$ with $g_1\in\Gamma^*_X$,
$g_2\in\Gamma^*_Y$ and $\abs{g_3}\ll N/(XYZ)$, again exactly once each.

The amplitude in \eqref{v:eq:two-factor} is $\psi(\langle x/X,\,yX/N\rangle)$.
The vectors $x/X$ and $yX/N$ lie in fixed boxes. Multiply
$\Psi(\xi,\zeta)=\psi(\langle\xi,\zeta\rangle)$ by smooth cutoffs equal to one on
these boxes and expand in a Fourier series on a larger periodic box. Since the
result is smooth, its Fourier coefficients have absolutely convergent sum,
bounded in terms of $A$ and $\psi$. Each term is a product
$\lambda_x\nu_y$ of unimodular weights depending on $x$, $y$, $X$, $N$ but not
on $\theta$. Hence every estimate below for sums of $\abs{\mathcal S}$ follows
from the same estimate, uniform in the weights, for
\begin{equation}\label{v:eq:bilinear}
  \mathcal B(\theta)=\sum_{x,y}\lambda_x\nu_y\,e(\theta\langle x,y\rangle),
  \qquad\abs{\lambda_x},\abs{\nu_y}\le1 .
\end{equation}
In the three-factor case we fix $g_3$, put $\eta=g_3z$ and $y=g_2\eta$, apply
the same expansion, and sum over $g_3$ by the triangle inequality.

\begin{lemma}\label{v:lem:cs}
Let the $x$ range over a set of at most $U$ integer vectors with
$\abs x_\infty\le C'X$, and let $y$ range over a finite family of vectors in
$\Z^2$. There is $c_2>0$ depending only on $C'$ such that for every finite set
$\Theta\subset\T$,
\[
  \sum_{\theta\in\Theta}\abs{\mathcal B(\theta)}
  \ll U^{1/2}X\,\Bigl(\#\bigl\{(\theta,\theta',y,y'):
  \dist{\theta y-\theta'y'}_{\T^2}<c_2/X\bigr\}\Bigr)^{1/2},
\]
where $\dist\cdot_{\T^2}$ is the sup-distance to $\Z^2$. The same holds if
$y$ is restricted to any subset, and in particular to each of a bounded number
of patches of diameter $\eps N/X$, for any fixed $\eps>0$.
\end{lemma}

\begin{proof}
Choose unimodular $c_\theta$ with $c_\theta\mathcal B(\theta)=\abs{\mathcal
B(\theta)}$. By Cauchy--Schwarz in $x$,
\[
  \Bigl(\sum_\theta\abs{\mathcal B(\theta)}\Bigr)^2\le U\sum_{x}
  \Bigl|\sum_{\theta,y}c_\theta\nu_ye(\langle x,\theta y\rangle)\Bigr|^2 .
\]
Let $\varphi$ be a Schwartz function on $\R^2$ with $\varphi(0)\ne0$ and
$\widehat\varphi$ supported in $\abs\xi_\infty\le c_2/2$. Then
$\abs\varphi^2$ has Fourier transform supported in $\abs\xi_\infty\le c_2$, and
after rescaling the argument and the height we obtain $\Phi\ge0$ with
$\Phi\ge1$ on $[-C',C']^2$ and $\widehat\Phi$ supported in
$\abs\xi_\infty\le c_2$. Majorize the sum over $x$ by
$\sum_{x\in\Z^2}\Phi(x/X)$ and expand the square. By Poisson summation,
$\sum_{x\in\Z^2}\Phi(x/X)e(\langle x,v\rangle)=X^2\sum_{k\in\Z^2}
\widehat\Phi(X(k-v))$, which vanishes unless $\dist v_{\T^2}<c_2/X$ and is
$O(X^2)$ in any case. Taking $v=\theta y-\theta'y'$ proves the bound. The
restriction to subsets is the same argument with $\nu_y$ replaced by
$\nu_y\ind_{\text{patch}}(y)$, and $\abs{\mathcal B}$ is at most the sum over
patches.
\end{proof}

\subsection{A lattice count}
The following elementary estimate, proved with Kloosterman sums, replaces
\cite[Lemma~6.1]{BourgainKontorovich} at the scale needed here.

\begin{lemma}\label{v:lem:lattice}
Let $R$ be large, $Y=R^{12}$, and $q,K\ge1$ integers with $qK\le4R$. Let
$\eta=(\eta_1,\eta_2)^t$ be primitive with $0\le\eta_1\le\eta_2$, let $\nu$ be a
primitive vector modulo $q$, $w\in\R^2$, and $C'\ge1$. The number of
$\gamma\in\SL_2(\Z)$ with all entries in $[Y/C',C'Y]$ and
\[
  \gamma\eta\equiv\nu\pmod q,\qquad\abs{\gamma\eta-w}_\infty\le C'Y\eta_2/K
\]
is $O_{C'}\bigl(Y^2/(qK)^2\bigr)$. For $K=1$ the bound also holds with just the congruence
condition. Take $w=0$ and enlarge $C'$ to $2C'$ in the estimate.
\end{lemma}

\begin{proof}
Write $\gamma=\begin{pmatrix}a&b\\c&d\end{pmatrix}$. The residues
$\bar\gamma\in\SL_2(\Z/q)$ with $\bar\gamma\eta\equiv\nu$ form, if nonempty, a coset
of the stabilizer of $\eta\bmod q$, which has $q$ elements (it is conjugate to
the stabilizer $\{T_x\}$ of $e_1$). Fix one residue class
$(a_0,b_0,c_0,d_0)$ and $a\equiv a_0$ in $[Y/C',C'Y]$; there are $O(Y/q)$
such $a$.

Put $r=\eta_1/\eta_2\in[0,1]$. The first coordinate of $\gamma\eta$ is
$\eta_2(ar+b)$, so $b$ lies in an interval of length $O(Y/K)$. Since $ad-bc=1$,
\[
  \frac{cr+d}{ar+b}=\frac ca+\frac1{a(ar+b)} .
\]
Numerator and denominator on the left are of size $\asymp Y$ and, among
solutions, each varies by $O(Y/K)$; so the left side varies by $O(1/K)$, and
$c$ lies in an interval of length $O(Y/K)$. Given $a,b,c$, $d=(1+bc)/a$ is
determined, and the conditions $a\mid 1+bc$, $d\equiv d_0\pmod q$ are
together equivalent to
\[
  bc\equiv A_0\pmod{aq},\qquad A_0:=ad_0-1 .
\]
Write $b=b_0+qm$, $c=c_0+qn$, with $m,n$ in intervals of length
$\ell\ll Y/(qK)\ll a/(qK)$; splitting into $O(1)$ pieces we may assume
$\ell\le a$. The congruence depends only on $(m,n)\bmod a$. For fixed $m$ it
forces $b$ to be a unit modulo $a$ (as $bc\equiv-1\bmod a$), and then, since
$b_0c_0\equiv A_0\pmod q$, it determines $n\bmod a$ uniquely. So the solution
set $\mathcal X\subset(\Z/a)^2$ has at most $a$ elements.

\emph{Complete sums.} For $s,t\in\Z/a$ we claim
\begin{equation}\label{v:eq:kloosterman}
  \Bigl|\sum_{(m,n)\in\mathcal X}e\Bigl(\frac{sm+tn}a\Bigr)\Bigr|
  \ll_\eps(aq)^\eps\sqrt a\,q\,\sqrt{\gcd(s,t,a)} .
\end{equation}
In terms of $b,c\bmod aq$ the sum is, up to a unimodular factor, a sum over
$b\equiv b_0$, $c\equiv c_0\pmod q$ with $bc\equiv A_0\pmod{aq}$ of
$e((sb+tc)/(aq))$. Detect the two congruences modulo $q$ with additive
characters: this produces an average over $i,j\bmod q$ of complete sums with
frequencies $S=s+ia$, $T=t+ja$ modulo $M_0=aq$ over all $b,c$ with
$bc\equiv A_0$. Split by $h=\gcd(b,M_0)$. Since $\gcd(A_0,a)=1$ we have
$h\mid q$ and $\gcd(h,a)=1$. Put $M=M_0/h$ and $b=hx$ with $x\in(\Z/M)^\times$;
then $c\equiv(A_0/h)\bar x\pmod M$, and summing over the $h$ lifts of $c$ to
$\Z/M_0$ gives $0$ unless $h\mid T$, and otherwise $h$ times the Kloosterman
sum $S(S,(T/h)(A_0/h);M)$. Reducing modulo $a$ (where $h$ and $A_0/h$ are units)
shows that $\gcd(S,(T/h)(A_0/h),M)\le(q/h)\gcd(s,t,a)$. The Weil--Estermann
bound $\abs{S(m',n';M)}\le\tau(M)\gcd(m',n',M)^{1/2}M^{1/2}$
\cite{Weil1948,Estermann1961} (see \cite[Corollary~11.12]{IwaniecKowalski}) bounds
the contribution of $h$ by
$h\tau(M)\sqrt{aq/h}\sqrt{(q/h)\gcd(s,t,a)}=\tau(M)\sqrt a\,q\sqrt{\gcd(s,t,a)}$.
Summing over the $\tau(q)$ divisors $h$ proves \eqref{v:eq:kloosterman}.

\emph{Completion.} Expanding the indicator of $\mathcal X$ in additive
characters modulo $a$, the number of $(m,n)$ in the two intervals equals
\[
  \frac{\abs{\mathcal X}}{a^2}(\ell+O(1))^2
  +O\Bigl(\frac1{a^2}\sum_{(s,t)\ne0}
  \Bigl|\sum_{\mathcal X}e\Bigl(\frac{sm+tn}a\Bigr)\Bigr|\frac{a}{1+\abs s}
  \frac{a}{1+\abs t}\Bigr),
\]
with representatives $\abs s,\abs t\le a/2$, by the geometric-series bound for
incomplete sums. Bound $\sqrt{\gcd(s,t,a)}\le\sum_{h\mid\gcd(s,t,a)}\sqrt h$.
For fixed $h\mid a$, the sum of $(1+\abs s)^{-1}(1+\abs t)^{-1}$ over nonzero
pairs of multiples of $h$ is $O((\log a)^2/h)$. With \eqref{v:eq:kloosterman}
the error is $O_\eps((aq)^{2\eps}\sqrt a\,q)$, and the main term is
$O(a/(qK)^2)$. Since $a\asymp R^{12}$ and $q^3K^2\le(qK)^2q\le64R^3$, the error
is smaller than the main term. Multiplying by $O(Y/q)$ choices of $a$ and $q$
residue classes gives $O(Y^2/(qK)^2)$.
\end{proof}

\subsection{Dissection}
By Dirichlet's theorem every $\theta$ has the form $\theta=a/q+\beta$ with
$1\le q\le\sqrt N$, $(a,q)=1$ and $\abs\beta\le1/(q\sqrt N)$. For dyadic
$Q\ge1$ and $K\ge1$ let $\Omega(Q,K)$ be the set of $\theta$ having such a
representation with $Q\le q<2Q$ and $\abs\beta\le1/N$ if $K=1$, or
$K/(2N)<\abs\beta\le K/N$ if $K\ge2$. Put $R=QK$; then $R\le2\sqrt N$. In each
region let
\[
  P=\sup_{\theta\in\Omega(Q,K)}\abs{\mathcal S(\theta)},\qquad
  L=\sup_\beta\sum_{a/q}\abs{\mathcal S(a/q+\beta)},
\]
where the sum is over reduced $a/q\in\T$ with $Q\le q<2Q$ and $\beta$ is in the
range of the region. Since $\abs{\mathcal S}^2\le P\abs{\mathcal S}$,
\begin{equation}\label{v:eq:region}
  \int_{\Omega(Q,K)}\abs{\mathcal S}^2\ll\frac KN\min\bigl(Q^2P^2,\ PL\bigr).
\end{equation}
If $R\le B/2$ then $\Omega(Q,K)\subset\mathfrak M_B$. Hence
$\T\setminus\mathfrak M_B$ is covered by the regions with $R>B/2$. For bounded $R$
the trivial bound $P\ll W$ in \eqref{v:eq:region} gives $O(W^2/N)$, so we may
assume $R\ge R_0$ for a large constant $R_0$.

\subsection{Small complexity: $R_0\le R\le N^{1/20}$}
Use three factors at $X=R^3$ and $Y=R^{12}$; then $XY=R^{15}\le N^{3/4}\le
c_1N/Z$. Fix $g_3$ and $\eta=g_3z$; by \cref{v:lem:matrices}\,(e), $\eta$ is
primitive with $0\le\eta_1\le\eta_2\asymp N/(XY)$. The vectors $x=g_1^te_2$
number $U\ll X^{2\delta}$, and the middle factors $\gamma=g_2\in\Gamma^*_Y$ number
$V\ll Y^{2\delta}$, have all entries $\asymp Y$ by \cref{v:lem:matrices}\,(a),
and give distinct $y=\gamma\eta$.

\emph{Bound for $P$.} Take $\Theta=\{\theta\}$, $\theta=a/q+\beta\in\Omega(Q,K)$
in \cref{v:lem:cs}. For a collision put $v=(\gamma-\gamma')\eta$, so
$\abs v_\infty\ll N/X$ and $\abs{\beta v}_\infty\ll K/X$. Then
$\dist{(a/q)v}_{\T^2}\ll(c_2+K)/X<1/(2Q)\le1/q$ for $R\ge R_0$, because
$X=R^3$ and $K,Q\le R$. Hence $q\mid v$, so
$\gamma\eta\equiv\gamma'\eta\pmod q$, and then
$\abs{\beta}\abs v_\infty<c_2/X$, which for $K\ge2$ gives
$\abs v_\infty\ll N/(XK)\asymp Y\eta_2/K$; for $K=1$ this holds by size. By
\cref{v:lem:lattice} each $\gamma$ has $O(Y^2/R^2)$ partners $\gamma'$. Thus
$\abs{\mathcal B(\theta)}\ll X^{1+\delta}Y^{1+\delta}/R$, and summing over the
$O((N/(XYZ))^{2\delta})$ choices of $g_3$,
\[
  P\ll W(XY)^{1-\delta}/R .
\]

\emph{Bound for $L$.} Take $\Theta$ the set of $a/q+\beta$, $Q\le q<2Q$. A
collision gives $\dist{(a/q)\gamma\eta-(a'/q')\gamma'\eta}_{\T^2}\ll(c_2+K)/X$.
The vector on the left has denominators dividing $qq'<4Q^2$, and
$(c_2+K)/X<1/(4Q^2)$ for $R\ge R_0$ since $X=(QK)^3$. So
$(a/q)\gamma\eta\equiv(a'/q')\gamma'\eta\pmod{\Z^2}$. Both $\gamma\eta$ and
$\gamma'\eta$ are primitive, so the two points have exact orders $q$ and $q'$
in $\T^2$, whence $q=q'$ and $\gamma'\eta\equiv\bar a'a\gamma\eta\pmod q$. For
fixed $\gamma,q,a,a'$, \cref{v:lem:lattice} with $K=1$ gives $O(Y^2/Q^2)$
choices of $\gamma'$, and there are $O(Q^3)$ triples $(q,a,a')$. Hence
\[
  L\ll W(XY)^{1-\delta}Q^{1/2}.
\]

By \eqref{v:eq:region}, with $XY=R^{15}$,
\[
  \int_{\Omega(Q,K)}\abs{\mathcal S}^2\ll\frac{W^2}NR^{30(1-\delta)}
  \min\bigl(K^{-1},Q^{-1/2}\bigr)\le\frac{W^2}NR^{-1/3+30(1-\delta)},
\]
because $\max(K,Q^{1/2})\ge R^{1/3}$.

\subsection{Large complexity: $R>N^{1/20}$}
\emph{Bound for $P$.} Use two factors at $X=\sqrt N$, so $U\ll N^{\delta}$,
the $y=g_2z$ have $\abs y_\infty\ll\sqrt N$ and number $V\ll(\sqrt
N/Z)^{2\delta}$, and $UV\ll W$. Split the $y$ into patches of diameter
$\eps\sqrt N$. For a collision $v=y-y'$ in one patch and $\theta=a/q+\beta$,
$\dist{(a/q)v}\le c_2/\sqrt N+\eps\sqrt N\abs\beta\le(c_2+\eps)/q<1/q$ for small
$c_2,\eps$, so $q\mid v$; then $\abs\beta\abs v_\infty<c_2/\sqrt N$, and so
$\abs v_\infty\ll\sqrt N/K$ (for $K=1$ use $\abs v_\infty\le\eps\sqrt N$).
The number of such $v\in q\Z^2$ is $\ll(\sqrt N/(qK)+1)^2\ll N/R^2$, since
$R\le2\sqrt N$. By injectivity of $g_2\mapsto g_2z$ and \cref{v:lem:cs},
\begin{equation}\label{v:eq:large-P}
  P\ll(UV)^{1/2}N/R\ll W^{1/2}N/R=WN^{1-\delta}Z^\delta/R .
\end{equation}

\emph{Bound for $L$.} Use two factors at $X=N^{3/4}$; the $y=g_2z$ are
primitive with $(y)_2\asymp Y:=N^{1/4}$ (the empty $g_2$ cannot occur since
$Z\le N^{1/10000}$) and $\abs y_\infty\ll Y$. Here $U\ll X^{2\delta}$ and
$V\ll(Y/Z)^{2\delta}$. Split into patches of diameter $\eps Y$. Consider a
collision $\dist{\theta y-\theta'y'}<c_2/X$ with $\theta=a/q+\beta$,
$\theta'=a'/q'+\beta$, $y,y'$ in one patch, and put $\Delta=\det(y,y')$, so
$\abs\Delta\le2\abs y\abs{y-y'}\ll\eps Y^2$. Taking determinants of
$\theta y-\theta'y'-k$ ($k\in\Z^2$) against $y'$ and against $y$ gives
\[
  \dist{a\Delta/q},\ \dist{a'\Delta/q'}\ll c_2Y/X+\eps Y^2\abs\beta
  \le(c_2+\eps)/Q,
\]
using $Y/X=N^{-1/2}\le1/Q$ and $Y^2\abs\beta\le1/Q$. For small constants this
is $<1/(2Q)$, so $\lcm(q,q')\mid\Delta$.

If $\Delta\neq0$, then $\lcm(q,q')\le\min(4Q^2,C\eps Y^2)\le\sqrt{4C\eps}\,QY$.
On the other hand
$\dist{(a/q)y-(a'/q')y'}\le c_2/X+\eps Y\abs\beta\le(c_2+\eps)/(QY)$, which
is less than $1/\lcm(q,q')$ for small $c_2,\eps$; hence the two points agree in
$\T^2$, and as before $q=q'$ and $a'$ is determined by $(a,q,y,y')$. For each
pair $(y,y')$ there are at most $\tau(\abs\Delta)\ll_\xi N^\xi$ possible $q$
(any fixed $\xi>0$), then $O(Q)$ values of $a$. If $\Delta=0$ then $y=y'$,
both being primitive with positive second coordinate. With
$\lambda=a/q-a'/q'$ there is $k\in\Z^2$ with $\abs{\lambda y-k}_\infty<c_2/X$;
then $\abs{\det(y,k)}\ll c_2Y/X<1$, so $k$ is an integer multiple $jy$ and
$\abs{\lambda-j}\ll c_2/(XY)=c_2/N$. Since $\lambda$ has denominator at most
$qq'\le4N$, it is an integer for small $c_2$, and $\theta=\theta'$. Altogether
there are $\ll_\xi N^\xi QV^2+VQ^2$ collisions, and \cref{v:lem:cs} gives
\begin{equation}\label{v:eq:large-L}
  L\ll_\xi X^{1+\delta}N^\xi\bigl((Y/Z)^{2\delta}Q^{1/2}+(Y/Z)^\delta Q\bigr)
  =WX^{1-\delta}N^\xi\bigl(Q^{1/2}+Q(Z/Y)^\delta\bigr).
\end{equation}

If $K\ge N^{1/40}$, \eqref{v:eq:region} and \eqref{v:eq:large-P} give
$\int_{\Omega}\abs{\mathcal S}^2\ll(W^2/N)N^{2(1-\delta)}Z^{2\delta}/K$.
Otherwise $Q=R/K>N^{1/40}$, and \eqref{v:eq:region}, \eqref{v:eq:large-P} and
\eqref{v:eq:large-L} give the bound
$(W^2/N)N^{\frac74(1-\delta)+\xi}Z^\delta(Q^{-1/2}+(Z/Y)^\delta)$. Using
\eqref{v:eq:delta}, $Z\le N^{1/10000}$ and $\xi=10^{-4}$, both are
$O((W^2/N)N^{-0.011})$.

\subsection{Proof of \cref{prop:minor-arcs}}
There are $O((\log N)^2)$ regions. Those with $R>N^{1/20}$ contribute
$O((W^2/N)N^{-0.01})$, and $N^{-0.01}\le B^{-1/4}$ because $B\le N^{0.03}$.
For $B/2<R\le N^{1/20}$ there are $O(\log R)$ regions with a given dyadic $R$,
and they contribute
\[
  \ll\frac{W^2}N\sum_{R>B/2}R^{-1/3+30(1-\delta)}\log R\ll\frac{W^2}NB^{-1/4},
\]
since $30(1-\delta)<1/12$ by \eqref{v:eq:delta}.
\qed

\section{Major arcs}\label{sec:v:major}

Keep the notation \eqref{v:eq:shell}, put $R=N/Z$ (so $W=R^{2\delta}$ and
$R\ge N^{0.9999}$), $t_0=u/Z$, and note $m_g=ZJ_g(t_0)$. Fix a smooth
$\chi\colon\R\to[0,1]$ supported in $[-2,2]$ and equal to one on $[-1,1]$, and set
\[
  \mathcal J_B(\theta)=\sum_{q\le B}\ \sideset{}{^*}\sum_{a\bmod q}\ \sum_{k\in\Z}
  \chi\Bigl(\frac NB(\theta-a/q-k)\Bigr),
\]
the star denoting reduced residues ($a=0$ for $q=1$). For $B^3<N/4$ the arcs
are disjoint, so $0\le\mathcal J_B\le1$ and $\mathcal J_B=1$ on $\mathfrak M_B$.

\begin{proposition}\label{prop:major-arcs}
For $N$ large, uniformly in $2\le B\le\exp((\log N)^{1/3})$, in $z$ as in
\cref{sec:v:minor} and in $n\in\Z$,
\[
  \Bigl|\int_0^1\mathcal J_B(\theta)\,\mathcal S(\theta)\,e(-n\theta)\,d\theta\Bigr|
  \ll W/N .
\]
\end{proposition}

Bounding each arc separately would lose a factor depending on $n$ and $B$; the
proof exhibits the cancellation in the sum over $q$.

\subsection{Real intervals}

\begin{lemma}\label{v:lem:intervals}
Uniformly for $t\in[0,1]$, $2\le B\le R^{\eps_0/2}$ and intervals
$I_0\subset[1/4,8]$ of length at most $2/B$,
\[
  \#\{g\in\Gamma:J_g(t)/R\in I_0\}\ll W/B .
\]
\end{lemma}

\begin{proof}
First let $t\in I_*$. Take a smooth partition of unity $\sum_kp_k=1$ on
$[0,1]$ with $O(B)$ functions $p_k\ge0$, each supported on an interval of length
$O(1/B)$ and with $\norm{p_k}_{C^1}\ll B$. If $p_k(g\cdot t)\ne0$ and
$J_g(t)\in RI_0$, then $\tau_g(t)$ lies in an interval $[s_k,s_k+O(1/B)]$
with $s_k=2\log R+O(1)$. Bounding the count by
$\sum_k\sum_gp_k(g\cdot t)\ind[\tau_g(t)\in[s_k,s_k+O(1/B)]]$ and applying
\eqref{v:eq:renewal} at both endpoints, the main terms contribute
$\sum_kC(t,p_k)e^{\delta s_k}(e^{O(\delta/B)}-1)\ll C(t,1)W/B$, and the errors
$O(B\cdot B\cdot WR^{-2\eps_0})$, which is $O(W/B)$ by the range of $B$.
For general $t\in[0,1]$, write $g=g'h$ with $h$ the product of the last two
digit pairs of $g$ (words with fewer pairs have $J_g\le C$ and do not
contribute for large $R$). Then $J_g(t)=J_{g'}(h\cdot t)J_h(t)$ with
$h\cdot t\in I_*$ and $J_h(t)\asymp1$; apply the previous case to each of the
$O(1)$ words $h$.
\end{proof}

\subsection{An all-modulus contraction}
For $q\ge2$ let $V_q=\{v\in(\Z/q)^2:\gcd(v_1,v_2,q)=1\}$, with
$\abs{V_q}=J_2(q)=q^2\prod_{p\mid q}(1-p^{-2})$, give $\ell^2(V_q)$ the norm
$\norm f^2=\abs{V_q}^{-1}\sum_v\abs{f(v)}^2$, and let $\mathcal H_q$ be the
subspace of mean-zero functions. For $\gamma\in\SL_2(\Z)$ put
$U_\gamma f(v)=f(\gamma v)$; this is unitary, $U_\gamma U_{\gamma'}=U_{\gamma'\gamma}$,
and $\mathcal H_q$ is invariant. $\SL_2(\Z)$ acts transitively on $V_q$, since
$\SL_2(\Z)\to\SL_2(\Z/q)$ is onto and $\SL_2(\Z/q)$ is transitive on primitive
vectors.

\begin{lemma}\label{v:lem:contraction}
For each $p_*>0$ there is $\lambda<1$, independent of $q$, such that for all
$q\ge2$, all probability vectors $(p_g)_{g\in\mathcal P}$ with $p_g\ge p_*$, all
unimodular $(\xi_g)$ and all $v\in\mathcal H_q$,
\begin{equation}\label{v:eq:contraction}
  \Bigl\|\sum_{g\in\mathcal P}p_g\xi_gU_gv\Bigr\|\le\lambda\norm v .
\end{equation}
\end{lemma}

\begin{proof}
\emph{Generation.} The set $\mathcal D=\{gh^{-1}:g,h\in\mathcal P\}$ is symmetric.
It contains $L_2L_1^{-1}=L_1$ (from $g_2g_1,g_1g_1$) and
$L_1T_2T_1^{-1}L_1^{-1}=L_1T_1L_1^{-1}$; these generate
$L_1\langle L_1,T_1\rangle L_1^{-1}=\SL_2(\Z)$.

\emph{Spectral gap.} By Selberg's theorem $\lambda_1(\Gamma(q)\backslash\mathbb
H)\ge3/16$ for every $q$ \cite[Theorem~2.12]{Lubotzky}, $\SL_2(\Z)$ has property
$(\tau)$ with respect to the family of principal congruence subgroups
\cite[Definition~2.14]{Lubotzky}: there is $\kappa>0$ such that for every $q$,
every unit vector $w\in\ell^2_0(\SL_2(\Z/q))$ satisfies
$\max_{s\in\mathcal D}\norm{sw-w}\ge\kappa$. Every unitary representation
$\rho$ of $\SL_2(\Z)$ that factors through $\SL_2(\Z/q)$ is a direct sum of
irreducible representations of this finite group, each nontrivial one occurring
in $\ell^2_0(\SL_2(\Z/q))$; averaging $\norm{\rho(s)w-w}^2$ over $s\in\mathcal D$
componentwise shows that every unit $w$ orthogonal to the $\rho$-invariant
vectors has $\max_{s\in\mathcal D}\norm{\rho(s)w-w}\ge\kappa/\sqrt{\abs{\mathcal D}}$.
We apply this to the conjugation representation
$\rho(\gamma)M=U_{\gamma^{-1}}MU_{\gamma^{-1}}^*$ on Hilbert--Schmidt operators on
$\ell^2(V_q)$; its invariant vectors are the operators in the commutant of
$\{U_\gamma\}$.

\emph{No one-dimensional pieces.} Suppose $0\ne f\in\mathcal H_q$ and
$U_\gamma f=\omega(\gamma)f$ for all $\gamma$, with $\omega$ a character. Then
$\abs f$ is invariant, hence constant and nonzero by transitivity. As $T_1e_1=e_1$,
$\omega(T_1)=1$. The normal closure of $T_1$ is $\SL_2(\Z)$ (it contains
$ST_1^{-1}S^{-1}=L_1$, $S=\begin{pmatrix}0&-1\\1&0\end{pmatrix}$), so $\omega=1$
and $f$ is invariant, hence constant, hence $0$. Thus every nonzero invariant
subspace of $\mathcal H_q$ has dimension at least two.

\emph{Conclusion.} Let $v\in\mathcal H_q$ be a unit vector and $P_v$ the
orthogonal projection onto $\CC v$, so $\norm{P_v}_{HS}=1$. Its orthogonal
projection $\bar P$ onto the commutant is the average of
$U_\gamma P_vU_\gamma^*$ over $\SL_2(\Z/q)$: a positive operator of trace one,
supported on $\mathcal H_q$, whose eigenspaces for positive eigenvalues are
invariant subspaces of $\mathcal H_q$. Each positive eigenvalue $\mu_i$ has
multiplicity $m_i\ge2$ and $\sum m_i\mu_i=1$, so
$\norm{\bar P}_{HS}^2=\sum m_i\mu_i^2\le\max\mu_i\le1/2$. Hence
$\norm{P_v-\bar P}_{HS}^2\ge1/2$, and some $s=gh^{-1}\in\mathcal D$ moves $P_v$ by
at least $\kappa':=\kappa/\sqrt{2\abs{\mathcal D}}$. Now
$\norm{P_{U_gv}-P_{U_hv}}_{HS}=\norm{P_{U_{gh^{-1}}v}-P_v}_{HS}$, the projections
are unchanged by phases, and $\norm{P_x-P_y}_{HS}\le2\norm{x-y}$ for unit
vectors. So $\norm{\xi_gU_gv-\xi_hU_hv}\ge\kappa'/2$ for this pair. The identity
$\norm{\sum p_gw_g}^2=1-\frac12\sum_{g,h}p_gp_h\norm{w_g-w_h}^2$ for unit vectors
$w_g$ gives \eqref{v:eq:contraction} with $\lambda^2=1-p_*^2\kappa'^2/4$.
\end{proof}

For real $\ell$ and $F\in C^1([0,1];\mathcal H_q)$ define
\[
  \mathcal L_\ell F(t)=\sum_{g\in\mathcal P}J_g(t)^{-2\delta+i\ell}\,U_gF(g\cdot t).
\]
By \cref{v:lem:matrices}\,(c) and $U_gU_h=U_{hg}$, the $n$-th iterate is the sum
of $J_w(t)^{-2\delta+i\ell}U_wF(w\cdot t)$ over all products $w$ of $n$ digit
pairs.

\begin{lemma}\label{v:lem:decay}
There is $c>0$, independent of $q$, such that for every $f\in\mathcal H_q$,
regarded as a constant function,
\begin{equation}\label{v:eq:decay}
  \sup_{t\in[0,1]}\norm{\mathcal L_\ell^nf(t)}\ll
  \exp\Bigl(-\frac{cn}{\log(2+\abs\ell)}\Bigr)\norm f .
\end{equation}
Moreover $\sup_t\norm{\mathcal L_\ell^nF(t)}\ll\sup_t\norm{F(t)}$ for all $n$
and all $F$.
\end{lemma}

\begin{proof}
Let $\mathcal P_\ell F=\phi_0^{-1}\mathcal L_\ell(\phi_0F)$. Then $\mathcal
P_\ell^nF(t)=\sum_wp_w(t)J_w(t)^{i\ell}U_wF(w\cdot t)$ with
$p_w(t)=J_w(t)^{-2\delta}\phi_0(w\cdot t)/\phi_0(t)$ and $\sum_wp_w(t)=1$. By
\cref{v:lem:matrices}\,(d) and $\phi_0\in C^1$, $\abs{(\log p_w)'}\le C_3$
uniformly. Differentiating termwise,
\begin{equation}\label{v:eq:LY}
  \norm{\mathcal P_\ell^nF}_\infty\le\norm F_\infty,\qquad
  \norm{(\mathcal P_\ell^nF)'}_\infty\le(C_3+\abs\ell)\norm F_\infty+4^{-n}\norm{F'}_\infty .
\end{equation}
Use the norm $\norm F_\ell=\max(\norm F_\infty,\norm{F'}_\infty/(D_0(1+\abs\ell)))$
with $D_0=4\max(C_3,1)$, and suppose $\norm F_\ell\le1$. Write a word of $m+1$
pairs as $ag$, where $g\in\mathcal P$ acts first, so that
$p_{ag}(t)=p_g(t)p_a(g\cdot t)$ and $U_{ag}=U_gU_a$. Replacing $F(ag\cdot t)$ by
$F(ag_0\cdot t)$ for a fixed $g_0\in\mathcal P$ costs at most
$D_0(1+\abs\ell)4^{-m}$. For fixed $a$, put $\Pi_a=\sum_{g\in\mathcal P}p_g(t)p_a(g\cdot t)$.
The logarithmic derivative bound for $p_a$ and $\sum_g p_g(t)=1$ give
\[
 \frac{p_g(t)p_a(g\cdot t)}{\Pi_a}
 \ge e^{-C_3}\min_{h\in\mathcal P,\,s\in[0,1]}p_h(s)=:p_*>0 .
\]
Since $U_aF(ag_0\cdot t)\in\mathcal H_q$,
\Cref{v:lem:contraction} bounds the sum over $g$ by
$\lambda\Pi_a$, and $\sum_a\Pi_a=1$. Choosing $m\ll\log(2+\abs\ell)$ with
$D_0(1+\abs\ell)4^{-m}\le(1-\lambda)/2$ gives
$\norm{\mathcal P_\ell^{m+1}F}_\infty\le(1+\lambda)/2$, and \eqref{v:eq:LY}
gives $\norm{(\mathcal P_\ell^{m+1}F)'}_\infty\le D_0(1+\abs\ell)/2$. So
$\norm{\mathcal P_\ell^{m+1}F}_\ell\le(1+\lambda)/2$. Iterating, and using
\eqref{v:eq:LY} for the remaining fewer than $m+1$ steps (which at most double
$\norm\cdot_\ell$), we get
$\norm{\mathcal P_\ell^nF}_\infty\ll((1+\lambda)/2)^{n/(m+1)}\norm F_\ell$.
Apply this to $F=f/\phi_0$, for which $\norm F_\ell\ll\norm f$, and multiply by
$\phi_0$. The last assertion is the first inequality in \eqref{v:eq:LY}.
\end{proof}

\subsection{Expansion at a rational point}
For $q\ge2$ and $(a,q)=1$ let $f_{a/q}(v)=e(av_2/q)$ on $V_q$. Inclusion and
exclusion over common divisors of $v$ give
$\sum_{v\in V_q}e(av_2/q)=\mu(q)$, so the mean of $f_{a/q}$ is
$\lambda_q:=\mu(q)/J_2(q)$, where $\mu$ is the M\"obius function; put
$\lambda_1=1$.

\begin{lemma}\label{v:lem:rational}
For $q\le B$, $(a,q)=1$ and $\abs\beta\le2B/N$, with $B$ as in
\cref{prop:major-arcs},
\[
  \mathcal S(a/q+\beta)=\lambda_q\mathcal S(\beta)+O(WB^{-3}).
\]
\end{lemma}

\begin{proof}
For $q=1$ this is an identity. Let $q\ge2$ and $f_0=f_{a/q}-\lambda_q\in
\mathcal H_q$, $\norm{f_0}\le2$. Since $e(am_g/q)=f_{a/q}(gz)=(U_gf_{a/q})(z)$,
\[
  \mathcal S(a/q+\beta)-\lambda_q\mathcal S(\beta)
  =\sum_g\psi(m_g/N)e(\beta m_g)\,(U_gf_0)(z).
\]
With $s_g=\log(J_g(t_0)/R)$ we have
\[
  \psi(m_g/N)e(\beta m_g)=WJ_g(t_0)^{-2\delta}\Phi(s_g),
\]
where
$\Phi(s)=e^{2\delta s}\psi(e^s)e(\beta Ne^s)$ is supported in $[-\log2,\log4]$.
Since $\abs{\beta N}\le2B$, integration by parts gives
$\abs{\widehat\Phi(\ell)}\ll_j(1+B)^j(1+\abs\ell)^{-j}$ for
$\widehat\Phi(\ell)=\int\Phi(s)e^{-i\ell s}ds$. Only words of $n$ pairs with
$n_1\le n\le n_2$ contribute, where $n_1\gg\log N$ and $n_2-n_1\ll\log N$
(\cref{v:lem:matrices}\,(b),(c)). Restricting to these lengths and inverting the
Fourier transform,
\[
  \mathcal S(a/q+\beta)-\lambda_q\mathcal S(\beta)
  =\frac W{2\pi}\int_{\R}\widehat\Phi(\ell)R^{-i\ell}
  \sum_{n=n_1}^{n_2}\bigl(\mathcal L_\ell^nf_0\bigr)(t_0)(z)\,d\ell .
\]
Evaluation at $z$ costs at most $\abs{V_q}^{1/2}\le q\le B$. Put
$\ell_0=B^8(\log N)^2$, so $\log(2+\ell_0)\ll(\log N)^{1/3}$. For
$\abs\ell\le\ell_0$, \eqref{v:eq:decay} and $\abs{\widehat\Phi}\ll1$ bound the
contribution by $WB^9(\log N)^3\exp(-c'(\log N)^{2/3})\ll WB^{-3}$, since
$B^{12}\le\exp(12(\log N)^{1/3})$. For $\abs\ell>\ell_0$ use the last assertion of
\cref{v:lem:decay} and the bound for $\widehat\Phi$ with $j=2$: the contribution
is $\ll WB\log N\cdot B^2\ell_0^{-1}\ll WB^{-5}$.
\end{proof}

\subsection{Summing the major arcs}
Let $c_q(n)=\sum^*_{a\bmod q}e(-an/q)$ be the Ramanujan sum.

\begin{lemma}\label{v:lem:ramanujan}
$\sup_{B\ge1,\ n\in\Z}\bigl|\sum_{q\le B}\lambda_qc_q(n)\bigr|<\infty$.
\end{lemma}

\begin{proof}
The function $a_n(q)=\lambda_qc_q(n)$ is multiplicative in $q$, vanishes unless
$q$ is squarefree, and $a_n(p)=-1/(p+1)$ if $p\mid n$, $a_n(p)=1/(p^2-1)$ if
$p\nmid n$. Let $u_n(d)=\ind_{d\mid n}\mu(d)/d$ (every $d$ divides $0$). Then
$\abs{\sum_{d\le X}u_n(d)}\le2$: indeed
$\sum_{d\le X,\,d\mid n}\mu(d)\lfloor X/d\rfloor$ counts the $m\le X$ coprime to
$n$, and replacing $\lfloor X/d\rfloor$ by $X/d$ changes the sum by at most $X$.
Write $a_n=u_n*v_n$. The local factor of $v_n$ at $p\mid n$ is
$(1-t/(p+1))/(1-t/p)$, whose nonconstant coefficients have absolute sum
$1/(p^2-1)$; at $p\nmid n$ it is $1+t/(p^2-1)$. Hence
$\sum_e\abs{v_n(e)}\le\prod_p(1+(p^2-1)^{-1})<\infty$, and
$\sum_{q\le B}a_n(q)=\sum_ev_n(e)\sum_{d\le B/e}u_n(d)$ is bounded.
\end{proof}

\begin{proof}[Proof of \cref{prop:major-arcs}]
Unfolding the periodization,
\[
  \int_0^1\mathcal J_B\mathcal S\,e(-n\theta)\,d\theta
  =\sum_{q\le B}\sideset{}{^*}\sum_a e(-an/q)\int_{\R}\chi(N\beta/B)\,
  \mathcal S(a/q+\beta)e(-n\beta)\,d\beta .
\]
By \cref{v:lem:rational} the errors contribute
$O(B^2\cdot B/N\cdot WB^{-3})=O(W/N)$, and the main term is
$\sum_{q\le B}\lambda_qc_q(n)$ times
$I_n=\int_{\R}\chi(N\beta/B)\mathcal S(\beta)e(-n\beta)\,d\beta
=\frac BN\sum_g\psi(m_g/N)\widehat\chi\bigl(B(n-m_g)/N\bigr)$. Group the $g$
according to the interval $[kN/B,(k+1)N/B)$ containing $m_g$. By
\cref{v:lem:intervals} each group has $O(W/B)$ elements (note $B\le
R^{\eps_0/2}$ for large $N$), and $\abs{\widehat\chi(\xi)}\ll(1+\abs\xi)^{-2}$,
so $\abs{I_n}\ll(B/N)(W/B)\sum_k(1+\abs{Bn/N-k})^{-2}\ll W/N$. Conclude with
\cref{v:lem:ramanujan}.
\end{proof}

\section{Construction of the measure}\label{sec:v:construction}

\subsection{Overloaded denominators}
For $z$ and $N$ as in \cref{sec:v:minor} let
$R_z(n)=\#\{g\in\Gamma:m_g=n\}$. Since $\psi=1$ on $[1,2]$, the Fourier
coefficient of $\mathcal S$ at $n\in[N,2N)$ is $R_z(n)$. Let
$C_{\rm maj}$ be the constant of \cref{prop:major-arcs} and $C_1=2C_{\rm maj}+2$.

\begin{lemma}\label{v:lem:overload}
Let $N$ be large, $1\le H\le N^{1/1000}$, and $B$ with $2\le B\le N^{0.03}$.
Assume that $\abs{\int\mathcal J_B\mathcal Se(-n\theta)d\theta}\le
C_{\rm maj}H^{0.98}W/N$ for all $n$. Then
\[
  \sum_{\substack{N\le n<2N\\ R_z(n)>C_1H^{0.98}W/N}}R_z(n)\ll WB^{-1/4}H^{-0.98}.
\]
\end{lemma}

\begin{proof}
Let $E_n$ be the Fourier coefficient of $(1-\mathcal J_B)\mathcal S$ at $n$. Since
$0\le1-\mathcal J_B\le\ind_{\T\setminus\mathfrak M_B}$, Parseval and
\cref{prop:minor-arcs} give $\sum_n\abs{E_n}^2\ll W^2N^{-1}B^{-1/4}$. If
$R_z(n)>C_1H^{0.98}W/N$ then $\abs{E_n}\ge R_z(n)-C_{\rm maj}H^{0.98}W/N\ge
R_z(n)/2$, so $R_z(n)\le4\abs{E_n}^2/R_z(n)\le4\abs{E_n}^2N/(C_1H^{0.98}W)$. Sum
over $n$.
\end{proof}

The hypothesis holds in two cases. If $B=\exp((\log N)^{1/3})$ it holds by
\cref{prop:major-arcs}. For any $B$ it holds with $H^{0.98}$ replaced by
$4B^3$, because $\abs{\int\mathcal J_B\mathcal Se(-n\theta)}\le
\norm{\mathcal S}_\infty\int\mathcal J_B\ll W\cdot B^3/N$; so it holds for
$B=H^{1/4}$ after enlarging $C_{\rm maj}$.

\subsection{Simultaneous deletion}
Let $c_3>0$ be small (depending on $A$) and $D_0$ a large dyadic number. For
dyadic $D\ge D_0$ and dyadic $H$ with $1\le H\le D^{1/10000}$ let
$\mathcal R(D,H)$ be the set of pairs $(r,z)$ with $r\ge1$, $z=(u,Z)^t$
primitive, $0\le u\le Z$, and
\[
  \frac{\sqrt H}{4(1+A^2)c_3}\le rZ\le\frac{2\sqrt H}{c_3}.
\]
For fixed $r$ there are $O(H/r^2)$ such $z$, so $\#\mathcal R(D,H)\ll H$. For
$(r,z)\in\mathcal R(D,H)$ put $N=D/r$; for $D\ge D_0$ we have $N\ge D^{0.999}$,
$Z\le N^{1/10000}$ and $H\le N^{1/1000}$. Let
$H_0(D)=\exp((\log D)^{1/3})$, and take $B=\exp((\log N)^{1/3})$ if $H\le H_0(D)$
and $B=H^{1/4}$ otherwise; in both cases $2\le B\le N^{0.03}$ for large $D$.

\emph{Deletion rule.} For every such $(D,H,r,z)$ and every $n\in[N,2N)$ with
$R_z(n)>C_1H^{0.98}W/N$, delete $K_g$ for \emph{all} $g\in\Gamma$ with $m_g=n$.
Let $K'\subset K$ be what remains.

\begin{lemma}\label{v:lem:deletion}
$\nu(K\setminus K')\ll\sum_{D\ge D_0}\exp(-0.04(\log D)^{1/3})$, the sum over
dyadic $D$. In particular $\nu(K')\ge1/2$ if $D_0$ is large, and $K'$ is
compact.
\end{lemma}

\begin{proof}
A deleted $g$ has $\abs g\ge m_g/(2Z)\ge N/(2Z)$, so
$\nu(K_g)\le4W^{-1}$ by \cref{v:lem:measure}\,(a). By \cref{v:lem:overload} the
mass deleted for one $(D,H,r,z)$ is $O(B^{-1/4}H^{-0.98})$, and for one
$(D,H)$ it is $O(H^{0.02}B^{-1/4})$. For $H\le H_0(D)$ this is
$\ll H_0^{0.02}\exp(-\frac14(0.999\log D)^{1/3})$, and summing over dyadic
$H\le H_0$ gives $\ll\exp(-0.2(\log D)^{1/3})$. For $H>H_0(D)$ it is
$H^{0.02-1/16}$, summing to $\ll H_0^{-0.04}$. Each $K_g$ is relatively open
in $K$ by \cref{v:lem:cylinders}, so $K'$ is closed.
\end{proof}

Let $\sigma_0=\nu(K')^{-1}\nu|_{K'}$, so $\sigma_0\le2\nu$.

\begin{lemma}\label{v:lem:small-dt}
Let $D\ge D_0$ be dyadic, $D\le d<2D$, and $H$ dyadic with
$1\le H\le D^{1/10000}$. Then
\[
  \sigma_0\{t:\dist{dt}\le H/D\}\ll\frac{H^{1.98}\log(2H)}{D}.
\]
\end{lemma}

\begin{proof}
Let $t\in K'$ with $\dist{dt}\le H/D$, and let $p$ be the nearest integer to
$dt$, so $\abs{t-p/d}\le H/D^2$. Let $g\in\Gamma^*_T$ be the prefix of $t$ with
$T=c_3D/\sqrt H$; then $T\le\abs g\le2(1+A^2)T$. By
\cref{v:lem:cylinders}\,(a) the distance from $t$ to the ends of $I_g$ is at
least $1/(4(A+2)\abs g^2)>H/D^2$ if $c_3$ is small, so $p/d$ is interior to
$I_g$. Let $w=g^{-1}(p,d)^t\in\Z^2$. Its slope $g^{-1}\cdot(p/d)$ lies in
$(0,1)$ and $d=w_2J_g(w_1/w_2)$, so $w_1,w_2>0$. Write $w=rz$ with
$z=(u,Z)^t$ primitive, $0<u<Z$. Then $d=rm_g(z)$ and, by
\cref{v:lem:matrices}\,(e), $rZ\in[d/(2\abs g),d/\abs g]$, so
$(r,z)\in\mathcal R(D,H)$, $r\mid d$, and $m_g(z)=d/r\in[N,2N)$ with $N=D/r$.
Since $t\in K'$ survived the deletion, $R_z(d/r)\le C_1H^{0.98}W/N$. Thus $t$
lies in the union, over $(r,z)\in\mathcal R(D,H)$ with $r\mid d$, of at most
$C_1H^{0.98}W/N$ cylinders $K_g$, each of $\nu$-mass at most $4/W$ and $\sigma_0$-mass at most $8/W$. Their total
$\sigma_0$-mass is
$\ll\sum_{r\ll\sqrt H}(H/r^2)H^{0.98}r/D\ll H^{1.98}\log(2H)/D$.
\end{proof}

\subsection{Proof of \cref{thm:vector-measure}}
Let $d\ge D_0$, with $D\le d<2D$ dyadic. On $K$ we have $\dist{dt}\ge1/((A+2)d)$
by \cref{v:lem:cylinders}\,(c). On $\{\dist{dt}\le1/D\}$ the integrand
$\dist{dt}^{-2}$ is $O(D^2)$, and the set has $\sigma_0$-mass $O(1/D)$ by
\cref{v:lem:small-dt} with $H=1$. On the shells
$H/(2D)<\dist{dt}\le H/D$ with dyadic $2\le H\le D^{1/10000}$ the integrand is at
most $4D^2/H^2$, so these contribute
$\ll D\sum_{j\ge1}j2^{-0.02j}\ll D$. For dyadic $D^{1/10000}<H\le2D$ the set
$\{\dist{dt}\le H/D\}$ is a union of $d$ intervals of length $2H/(dD)$, so by
\cref{v:lem:measure}\,(d) its $\sigma_0$-mass is $\ll D(H/D^2)^\delta$; these
shells contribute $\ll\sum_HD^{3-2\delta}H^{\delta-2}\ll
D^{3-2\delta-(2-\delta)/10000}\le D$ by \eqref{v:eq:delta}. For $d<D_0$ use
$\dist{dt}^{-2}\le(A+2)^2d^2\le(A+2)^2D_0d$. Hence
$\int\dist{dt}^{-2}d\sigma_0\le C_0d$ for all $d\ge1$.

Let $\sigma$ be the average of $\sigma_0$ and its image under $t\mapsto-t$. Then
\eqref{v:eq:main-moment} holds, $\sigma$ is symmetric, and its support is contained in the
compact set $K'\cup(-K')$, which consists of badly approximable numbers. Since
$\sigma\le\nu+\nu(-\,\cdot)$, \cref{v:lem:measure}\,(d) gives $\sigma(I)\ll\abs
I^\delta$, so by the mass distribution principle every set of positive
$\sigma$-measure has Hausdorff dimension at least $\delta$, while
$\dim_H(K\cup(-K))=\delta$. Choosing $A$ larger makes $\delta$ as close to one
as we wish. Part (iv) is \cref{v:prop:fourier} below.
\qed

\subsection{Fourier decay}

\begin{proposition}\label{v:prop:fourier}
There are $c,C>0$ with
$\abs{\widehat\sigma(n)}\le C\exp(-c(\log(2+\abs n))^{1/3})$ for all $n\in\Z$.
\end{proposition}

\begin{proof}
Since $\delta>1/2$, \cite[Corollary~1.4]{JordanSahlsten} applied to
$\nu=\mathcal H^\delta(K)^{-1}\mathcal H^\delta|_K$ gives $\beta_0>0$ with
$\abs{\widehat\nu(n)}\ll\abs n^{-\beta_0}$. Let $0<\beta<\min(\delta,\beta_0)$.

\emph{Arcs.} For an arc $I$ and $\abs n\ge4$ we claim
$\abs{\int_Ie(nt)\,d\nu}\ll\abs n^{-\beta}\log(2+\abs n)$. For
$M=\lfloor\abs n/2\rfloor$ let $F_M=K_{M+1}$ be the Fej\'er kernel of degree $M$
in the notation of \cref{sec:counting-setup}. Then $F_M\ge0$, $\int F_M=1$
and $F_M(y)\ll\min(M,M^{-1}\dist y^{-2})$. Since $I\triangle(I+y)$ is
covered by two arcs of length $\dist y$, \cref{v:lem:measure}\,(d) gives
$\int\abs{\ind_I-\ind_I*F_M}\,d\nu\ll\int F_M(y)\dist y^\delta dy\ll M^{-\delta}$,
using $\delta<1$. The function $\ind_I*F_M$ has Fourier coefficients
$\widehat{\ind_I}(k)(1-\abs k/(M+1))$ for $\abs k\le M$, of absolute sum
$O(\log(2+M))$, and $\abs{n+k}\ge\abs n/2$ for these $k$. So
$\abs{\int(\ind_I*F_M)e(nt)\,d\nu}\ll\log(2+\abs n)\abs n^{-\beta_0}$.

\emph{Deletions.} Fix $n$ with $\abs n$ large and let $Y=\abs n^{\beta/8}$.
Every cylinder deleted at a dyadic scale $D\le Y$ has $\abs g\le m_g\le2D\le2Y$,
and by \cref{v:lem:matrices}\,(e) and \cref{v:lem:measure}\,(c) there are
$O(Y^2)$ such words. Since $K_g=K\cap I_g$, the set of points of $K$ surviving
these early deletions is $K\cap\bigcup_iJ_i$ for $O(Y^2)$ disjoint arcs $J_i$,
so by the arc estimate its contribution to $\int_{K'}e(nt)d\nu$ is
$\ll Y^2\abs n^{-\beta}\log(2+\abs n)\le\abs n^{-\beta/2}$. The cylinders
deleted at scales $D>Y$ have total mass
$\ll\sum_{D>Y}\exp(-0.04(\log D)^{1/3})\ll\exp(-0.03(\log Y)^{1/3})$ by
\cref{v:lem:deletion}. Hence
$\abs{\int_{K'}e(nt)\,d\nu}\ll\exp(-c(\log\abs n)^{1/3})$. Normalizing and
symmetrizing preserves this.
\end{proof}

\begin{remark}\label{v:rem:translates}
The obstruction of \cref{cor:bsw} uses only the spectral gap of $\sigma$. A
measure with full support and the same moment bound is obtained by averaging
rational translates: let $\lambda$ be the normalization of
$\sum_{q\ge1}\sum^*_{a\bmod q}q^{-6}\,\sigma(\cdot-a/q)$. Since
$\dist{qx}\le q\dist x$ gives
$\dist{d(t+a/q)}^{-2}\le q^2\dist{qdt}^{-2}$,
\[
  \int\frac{d\lambda(t)}{\dist{dt}^2}\ll\sum_q\varphi(q)q^{-6}q^2\cdot C_0qd\ll d .
\]
The measure $\lambda$ is symmetric, nonatomic and singular, has full support,
and $\abs{\widehat\lambda(n)}\le\abs{\widehat\sigma(n)}$.
In a note of 27 December 2026, Davis \cite{DavisArcMass} gives a quantitative
form of the obstruction: if a word of length $N$ has all progression sums of
step $d$ at most $C\sqrt d$, then its normalized spectral measure $\nu$ satisfies
$\prod_{j=1}^k\nu(I_j)\ge(2Ck)^{-900k}$ for every partition of $\T$ into $k$
equal arcs, once $N\gg C^4k^4\log^2(2Ck)$, and the same holds for spectral
measures of stationary endpoint laws. In \cref{sec:arc-tests} we show that
$\lambda$ passes the product test, and quantify the least mass of an arc.
\end{remark}


\section{Locally consistent sign laws}\label{sec:local}

Fix $k\ge2$. Suppose we ask for signs only on sets of at most $k$ sites.
Each set should have a probability law, and two such laws should induce
the same law on the intersection. We also ask for one stationary kernel
$G$ that gives all the pair correlations. We can meet these requirements
at the cost of a factor $\log k$ in the progression second moments.
Near square-wave rotations this loss is necessary.

\begin{theorem}\label{thm:local-laws}
There is an absolute constant $C$ with the following property. For every
integer $k\ge2$ there is a real even function $G$ on $\Z$ with $G(0)=1$ such that
\begin{enumerate}[label=\textup{(\roman*)}]
\item $(G(i-j))_{i,j\in S}$ is positive semidefinite for every finite
  $S\subset\Z$;
\item for every finite arithmetic progression $P\subset\Z$ of step $d\ge1$,
  \[
    \sum_{i,j\in P}G(i-j)\le C\,d\log(2k);
  \]
\item for every $S\subset\Z$ with $\abs S\le k$ there is a probability law
  $\Pr_S$ on $\{-1,1\}^S$ with $\E_Sx_i=0$ and $\E_Sx_ix_j=G(i-j)$ for
  $i,j\in S$. The family is consistent ($\Pr_S$ restricted to $S'\subset S$ is
  $\Pr_{S'}$), stationary ($\Pr_{S+c}$ is the translate of $\Pr_S$), invariant
  under $x\mapsto-x$, and gives positive mass to every pattern.
\end{enumerate}
\end{theorem}

On progressions with at most $k$ sites, (ii) and (iii) say that the root mean
square of the signed progression sum is $O(\sqrt{d\log(2k)})$. For longer
progressions (ii) is a statement about the matrix $G$ only; no global law on
$\{-1,1\}^{\Z}$ with these marginals is constructed, and no pointwise bound on
outcomes follows. Indeed every pattern, including the all-plus pattern, has
positive probability.

For the lower bound let $f(u)=\operatorname{sgn}\cos(2\pi u)$ and, for a
probability law of a random $T\in\T$ and $U$ uniform on $\T$ independent of $T$,
\[
  H_T(h)=\E\bigl[f(U)f(U+hT)\bigr]\qquad(h\in\Z).
\]
We call $H_T$ a \emph{square-wave rotation covariance}.

\begin{theorem}\label{thm:lower-bound-local}
For every $C'>0$ there are $k_0$ and $c>0$ such that the following holds for
$k\ge k_0$. Let $T$ have any law on $\T$ and let $G_*$ be a real even function
with $\abs{G_*(h)-H_T(h)}\le C'/k$ for $\abs h<k$. Then
\[
  \max_{\substack{1\le m,d\le\lfloor\sqrt k\rfloor\\ d\ \text{a power of }2}}
  \frac1d\sum_{i,j=0}^{m-1}G_*\bigl((i-j)d\bigr)\ge c\log k .
\]
\end{theorem}

The kernels of \cref{thm:local-laws} are within $13/(100k)$ of a square-wave
rotation covariance (\cref{v:rem:sharp}), so for them the factor $\log(2k)$ in
(ii) is attained, already on progressions inside an interval of length $k$.
For general consistent families the necessity of the logarithm is open.
Any lower bound tending to infinity with $k$, valid even without the
full-support condition, would rule out an endpoint signing. Indeed, averaging
the translates of such a signing and taking a weak limit gives a stationary
law. Multiplying all signs by one independent fair sign makes the marginals unbiased without
changing any second moment. Conversely, a bound uniform in $k$ would give,
by compactness, a stationary sign law satisfying all the second-moment
inequalities. These inequalities alone give no pointwise discrepancy bound.

The closest estimates we know in \cite{Ivaj1} concern matrices with unit
diagonal and rounding uniformly over a cube of biases. Here the matrix is
a Gram matrix of unit vectors and the local laws have zero bias.

We also record two simpler constructions with small correlations
(\cref{v:prop:quadratic,v:prop:gaussian}), and a reason why thresholding a
rotation process directly fails (\cref{v:rem:threshold}). Throughout, $\sigma$
is the measure of \cref{thm:vector-measure}, and $T$ denotes a random point of
$\T$ with law $\sigma$, independent of $U$ uniform on $\T$.

\section{Kernels with small correlations}\label{sec:v:smallcorr}

\subsection{Useful divisors}
For an integer $q\ge1$ let $w(q)=\sum_pv_p(q)(\log p)^{-1/8}$, where $v_p$ is
the $p$-adic valuation. For an integer $M\ge2$ and a constant $C_4$ put
$\mathcal Q=\{q\in[M,2M]:w(q)\le C_4\}$.

\begin{lemma}\label{v:lem:divisors}
If $C_4$ is a large absolute constant then $\abs{\mathcal Q}\ge M/2$. Moreover,
for $x=\abs n/M\ge1$ (the count vanishes for $0<x<1$),
\[
  \#\{q\in\mathcal Q:q\mid n\}\le\exp\bigl(O((\log 2x)^{1/4})\bigr).
\]
\end{lemma}

\begin{proof}
Counting multiples of prime powers,
$\sum_{q\le2M}w(q)\le2M\sum_p(\log p)^{-1/8}(p-1)^{-1}\ll M$, the series
converging by partial summation and $\pi(t)\ll t/\log t$. By Markov's
inequality at most $M/2$ integers $q\le2M$ have $w(q)>C_4$ once $C_4$ is large.

For the second claim we may assume some $q_0\in\mathcal Q$ divides $n$; put
$m_0=\abs n/q_0\le x$. For another $q\in\mathcal Q$ dividing $n$ write
$q/q_0=r/s$ in lowest terms. Then $r\mid m_0$, $s\mid q_0$, $r\le x$, and
$s\mid\abs n/q$, so $s\le x$. Every prime factor of $r$ or $s$ is at most $x$,
and $\sum_{p\le x}v_p(q)\le C_4(\log2x)^{1/8}$ for $q\in\mathcal Q$, and
likewise for $q_0$. So $r$ is a product of at most $C_4(\log2x)^{1/8}$ primes
dividing $m_0$, and $m_0$ has $O(\log 2x)$ prime factors; this leaves
$\exp(O((\log2x)^{1/8}\log\log4x))$ choices of $r$. And $s$ divides the part of
$q_0$ supported on primes $\le x$, which has at most $2^{C_4(\log2x)^{1/8}}$
divisors. The pair $(r,s)$ determines $q$.
\end{proof}

\subsection{Averages of lifts}
For $q\ge1$ let $\eta_q$ be the law of $(T+J)/q\in\T$, with $J$ uniform on
$\{0,\dots,q-1\}$ and independent of $T$. Then $\widehat{\eta_q}(n)=0$ unless
$q\mid n$, in which case $\widehat{\eta_q}(n)=\widehat\sigma(n/q)$.

\begin{lemma}\label{v:lem:lifts}
For $d\ge1$ and $g=\gcd(d,q)$,
\[
  \int_{\T}\frac{d\eta_q(x)}{\abs{1-e(dx)}^2}
  =\frac qg\int_{\T}\frac{d\sigma(t)}{\abs{1-e(dt/g)}^2}\ll\frac{qd}{g^2}.
\]
\end{lemma}

\begin{proof}
Write $d=gd'$, $q=gq'$. As $J$ runs over $\{0,\dots,q-1\}$, $e(d(T+J)/q)$ runs
$g$ times through the $q'$ roots $w$ of $w^{q'}=e(d'T)$. For $\abs z=1$ with $z\ne1$, the
average of $\abs{1-w}^{-2}$ over the $b$ roots of $w^b=z$ is $b/\abs{1-z}^2$:
indeed $\abs{1-z}^2/\abs{1-w}^2=\abs{1+w+\dots+w^{b-1}}^2=\sum_{j,j'<b}w^{j-j'}$
averages to $b$. Here $z=e(d'T)\neq1$ almost surely since $\sigma$ has no atoms.
The bound follows from $\abs{1-e(y)}\ge4\dist y$ and \eqref{v:eq:main-moment}
at step $d'$.
\end{proof}

\begin{proposition}\label{v:prop:kernel}
There are absolute constants $C_5,C_6$ such that for every integer $M\ge2$
there is a real even positive semidefinite kernel $K$ on $\Z$ with
\[
  K(0)=1,\qquad\sup_{h\ne0}\abs{K(h)}\le C_5/M,\qquad
  \sum_{i,j\in P}K(i-j)\le C_6Md
\]
for every finite progression $P$ of step $d$.
\end{proposition}

\begin{proof}
Let $\eta$ be the average of $\eta_q$ over $q\in\mathcal Q$, and
$K(h)=\widehat\eta(h)$. Then $\eta$ is symmetric (as $\sigma$ is), so $K$ is real,
even and positive semidefinite, and $K(0)=1$. By \cref{v:lem:lifts},
$\int\abs{1-e(dx)}^{-2}d\eta\ll\abs{\mathcal Q}^{-1}\sum_{q\le2M}qd\ll Md$,
and $\sum_{i,j\in P}K(i-j)=\int\abs{D_m(dx)}^2d\eta$ is at most four times this integral, since $\abs{1-e(mdx)}\le 2$. For
$n\ne0$, either no $q\in\mathcal Q$ divides $n$ and $\widehat\eta(n)=0$, or
$\abs n/q\ge x/2$ for each such $q$, with $x=\abs n/M\ge1$. Then
\cref{v:prop:fourier} and \cref{v:lem:divisors} give
$\abs{\widehat\eta(n)}\ll\abs{\mathcal Q}^{-1}
\exp\bigl(O((\log2x)^{1/4})-c(\log(2+x/2))^{1/3}\bigr)\ll1/M$.
\end{proof}

\subsection{Two roundings}

\begin{proposition}\label{v:prop:quadratic}
Let $k\ge2$ and let $K$ be a real even positive semidefinite kernel with
$K(0)=1$ and $\abs{K(h)}\le k^{-2}$ for $h\ne0$. For $\abs S\le k$ the formula
\[
  \Pr_S(x)=2^{-\abs S}\Bigl(1+\sum_{\{i,j\}\subset S}K(i-j)x_ix_j\Bigr),
  \qquad x\in\{-1,1\}^S,
\]
the sum over unordered pairs of distinct sites, defines consistent, stationary,
unbiased, flip-invariant laws with $\E_Sx_ix_j=K(i-j)$. By
\cref{v:prop:kernel} with $M=\lceil C_5k^2\rceil$ such $K$ exist with
$\sum_{i,j\in P}K(i-j)\ll k^2d$.
\end{proposition}

\begin{proof}
Positivity: $\binom k2k^{-2}<1/2$. Summing over $x_s$ for $s\in S$ kills the
pair terms containing $x_s$ and gives $\Pr_{S\setminus\{s\}}$. The moments follow
from the cases $\abs S=1,2$ of this consistency.
\end{proof}

\begin{proposition}\label{v:prop:gaussian}
For every $k\ge2$ there is a real even positive semidefinite $K$ with $K(0)=1$,
$\abs{K(h)}\le1/(4k)$ for $h\ne0$, and $\sum_{i,j\in P}K(i-j)\ll kd$ for every
progression $P$ of step $d$, whose correlations are realized by consistent,
stationary, unbiased sign laws on all sets of at most $k$ sites. Conversely,
every kernel with $K(0)=1$ and $\abs{K(h)}\le1/(4k)$ for $h\ne0$ has
$\sum_{i,j=0}^{k-1}K(i-j)\ge3k/4$.
\end{proposition}

\begin{proof}
Take $K$ from \cref{v:prop:kernel} with $M=\lceil4C_5k\rceil$. For $\abs S\le k$
the matrix $R_{ij}=\sin(\pi K(i-j)/2)$ has unit diagonal and off-diagonal row
sums at most $\pi(k-1)/(8k)<1$, so it is positive definite. Let $\Pr_S$ be the
law of the signs of a centered Gaussian vector with covariance $R$. Two standard
Gaussians with correlation $r$ have $\E[\operatorname{sgn}\cdot\operatorname{sgn}]
=(2/\pi)\arcsin r$, which recovers $K(i-j)$. Gaussian marginals are determined
by covariance submatrices, which gives consistency and stationarity. The
converse is $k-k(k-1)/(4k)\ge3k/4$.
\end{proof}

Thus small correlations cost a factor $k$; \cref{thm:local-laws} avoids this by
using a kernel with large correlations.

\section{Proof of \texorpdfstring{\cref*{thm:local-laws}}{Theorem \getrefnumber{thm:local-laws}}}\label{sec:v:local-proof}

\subsection{A rotation process}
For $0<p<1/2$ let $f_p=f*\bigl(\tfrac2p\ind_{[-p/4,p/4]}\bigr)$. Then
$\abs{f_p}\le1$, $f_p=f$ outside the $p/4$-neighbourhoods of $\pm1/4$ (total
measure $p$), $f_p(u+1/2)=-f_p(u)$, and, since $\abs{\widehat f(h)}=2/(\pi\abs h)$
for odd $h$ and $0$ for even $h$,
\begin{equation}\label{v:eq:fp}
  \abs{\widehat{f_p}(h)}\ll\min\bigl(\abs h^{-1},p^{-1}h^{-2}\bigr)\qquad(h\ne0),
  \qquad\widehat{f_p}(0)=0 .
\end{equation}
Put $X_i=f_p(U+iT)$ for $i\in\Z$. Since $(U+T,T)$ has the law of $(U,T)$, the
process is stationary; $\E X_i=0$, $\Pr(\abs{X_i}<1)\le p$, and
$R(h)=\E X_0X_h$ satisfies $1-p\le R(0)\le1$.

\begin{lemma}\label{v:lem:rotation}
For every finite progression $P$ of step $d$,
$\E\bigl|\sum_{i\in P}X_i\bigr|^2\ll d\log(2/p)$. Moreover
$\abs{R(h)}\le\vartheta$ for $h\ne0$, where
$\vartheta=\sup_{n\ne0}\abs{\widehat\sigma(n)}<1$.
\end{lemma}

\begin{proof}
By Parseval in $U$ and \eqref{v:eq:dirichlet}, for $P=\{a+jd:j<m\}$,
\[
  \E\Bigl|\sum_{i\in P}X_i\Bigr|^2=\sum_{h\ne0}\abs{\widehat{f_p}(h)}^2
  \E\abs{D_m(hdT)}^2
  \le\sum_{h\ne0}\abs{\widehat{f_p}(h)}^2\frac{C_0\abs hd}4 ,
\]
by \eqref{v:eq:main-moment} at step $\abs hd$, while \eqref{v:eq:fp} gives
\[\sum_h\abs h\abs{\widehat{f_p}(h)}^2\ll\log(2/p).\] Next,
$R(h)=\sum_{n\ne0}\abs{\widehat{f_p}(n)}^2\widehat\sigma(nh)$, so
$\abs{R(h)}\le\vartheta R(0)\le\vartheta$. Finally $\vartheta<1$: by
\cref{v:prop:fourier} the supremum is attained, and
$\abs{\widehat\sigma(n)}=1$ would force $\sigma$ onto a finite coset
of $\frac1n\Z/\Z$, which is impossible as $\sigma$ has no atoms.
\end{proof}

\begin{remark}\label{v:rem:threshold}
With $p=0$, $X_i=f(U+iT)$ is an exact stationary sign process, and the same
computation gives $\E\abs{\sum_{j<m}X_{a+jd}}^2\ll d\log(2+m^2/d)$. The growth in
$m$ cannot be removed for any rotation by a law of $T$ on irrationals. If
$\sup_m\E\abs{\sum_{j<m}X_j}^2<\infty$, Parseval, Ces\`aro averaging in $m$ and
Fatou give $\sum_{h\ne0}\abs{\widehat f(h)}^2\abs{1-e(hT)}^{-2}<\infty$ for almost
every $T$. For such $T$ the coefficients $\widehat f(h)/(1-e(hT))$ define a real
$g\in L^2(\T)$ with $g(u)-g(u+T)=f(u)$; as $f=\pm1$, $E=\exp(i\pi g)$ satisfies
$E(u+T)=-E(u)$, so $-1$ is an eigenvalue of the irrational rotation by $T$, which
is false.
\end{remark}

\subsection{Flips}
Fix $k\ge2$, let $p=1/(100k)$, let $K$ be the kernel of \cref{v:prop:kernel}
with $M=\lceil A_1k\rceil$ for an absolute $A_1$ chosen below, and put
\begin{equation}\label{v:eq:Gdef}
  G(h)=(1-2p)^2R(h)+rK(h),\qquad r=1-(1-2p)^2R(0)\in(0,5p] .
\end{equation}
Then $G$ is real, even, positive semidefinite on all finite sets and $G(0)=1$.
By \cref{v:lem:rotation} and \cref{v:prop:kernel}, for every progression $P$ of
step $d$,
$\sum_{i,j\in P}G(i-j)\ll d\log(200k)+pMd\ll d\log(2k)$. This proves (i) and
(ii) of \cref{thm:local-laws}. It remains to realize $G$ on sets of at most $k$
sites.

Conditionally on $X=(X_i)$, let $S_i\in\{-1,1\}$ be independent with
$\Pr(S_i=1\mid X)=(1+X_i)/2$. The process $(S_i)$ is stationary, unbiased,
invariant in law under $S\mapsto-S$ (use $U\mapsto U+1/2$), and
$\E S_iS_j=R(i-j)$ for $i\ne j$.

For $h\ne0$ let $s_h=1$ if $K(h)\ge0$ and $s_h=-1$ otherwise, and
\[
  \pi_h=\Pr(S_0S_h=s_h)=\frac{1+s_hR(h)}2\ge\frac{1-\vartheta}2,\qquad
  u_h=\frac{r\abs{K(h)}}{4\pi_h}\le\frac{C_2p}M,
\]
with $C_2=10C_5/(1-\vartheta)$. Choose $A_1\ge\max(2,8C_2)$.

Fix $E\subset\Z$ with $\abs E\le k$ and condition on $S|_E$. We define a random
set $B\subset E$ of sites to flip. First, an \emph{auxiliary law}, supported on
subsets of size at most two: for distinct $i,j\in E$ let
\[
  b_{ij}=p^2+2u_{i-j}\ind\{S_iS_j=s_{i-j}\},
\]
give each pair $\{i,j\}$ mass $b_{ij}$, each singleton $\{i\}$ mass
$p-\sum_{j\in E\setminus\{i\}}b_{ij}$, and $\emptyset$ the remaining mass
$1-\abs Ep+\sum_{\{i,j\}\subset E}b_{ij}$. Since
$\sum_{j\ne i}b_{ij}\le kp^2+2C_2kp/M\le p/100+p/4$ and $kp=1/100$, all masses are
nonnegative. Under this law $\Pr(i\in B)=p$ and $\Pr(i,j\in B)=b_{ij}$, and these
numbers determine a law on subsets of size at most two. Consequently, for
$F\subset E$, the law of $B\cap F$ is the auxiliary law built from $S|_F$: the
masses of pairs in $F$ are unchanged, and a singleton $\{i\}\subset F$ receives
$p-\sum_{j\in E\setminus\{i\}}b_{ij}+\sum_{j\in E\setminus F}b_{ij}
=p-\sum_{j\in F\setminus\{i\}}b_{ij}$.

Now let $B$ follow the auxiliary law with probability $1/2$, and with
probability $1/2$ contain each site independently with probability $p$. This
mixture is still consistent under restriction, gives every subset of $E$
positive conditional probability, and has
\begin{equation}\label{v:eq:pairs}
  \Pr(i\in B\mid S|_E)=p,\qquad
  \Pr(i,j\in B\mid S|_E)=p^2+u_{i-j}\ind\{S_iS_j=s_{i-j}\}\quad(i\ne j).
\end{equation}

\subsection{Verification}
Let $Y_i=S_i(1-2\ind\{i\in B\})$ for $i\in E$, and let $\Pr_E$ be the law of
$(Y_i)_{i\in E}$, obtained by integrating over $S$. Then
$\E[Y_i\mid S|_E]=(1-2p)S_i$, so the $Y_i$ are unbiased, and by
\eqref{v:eq:pairs}, with $h=i-j\ne0$,
\[
  \E[Y_iY_j\mid S|_E]=(1-2p)^2S_iS_j+4u_hS_iS_j\ind\{S_iS_j=s_h\}.
\]
Taking expectations gives $(1-2p)^2R(h)+4u_hs_h\pi_h=(1-2p)^2R(h)+rK(h)=G(h)$.

The conditional law of $B\cap F$ depends only on $S|_F$ and agrees with the
construction for $F$, so the laws $\Pr_E$ are consistent. The construction
depends on the sites only through their differences and $S$ is stationary, so
the family is stationary. The flip rule uses $S$ only through pair products, so
$S\mapsto-S$ maps $Y$ to $-Y$ and the laws are flip-invariant. Given $S|_E$,
$B\mapsto Y$ is a bijection onto $\{-1,1\}^E$, and every $B$ has positive
conditional probability, so every pattern has positive probability. This proves
\cref{thm:local-laws}. \qed

\begin{remark}\label{v:rem:sharp}
For the kernel \eqref{v:eq:Gdef}, $\abs{G(h)-H_\sigma(h)}\le13p=13/(100k)$ for
all $h$, where $H_\sigma$ is the square-wave rotation covariance for the law
$\sigma$. Indeed $f_p\ne f$ on a set of measure $p$, so $\abs{R(h)-H_\sigma(h)}\le4p$;
also $\abs{(1-2p)^2-1}\le4p$ and $r\abs{K(h)}\le5p$. So
\cref{thm:lower-bound-local} applies, and the bound in \cref{thm:local-laws}\,(ii)
is attained up to the constant.
\end{remark}

\section{Proof of \texorpdfstring{\cref*{thm:lower-bound-local}}{Theorem \getrefnumber{thm:lower-bound-local}}}\label{sec:v:lower}

Let $L=\lfloor\sqrt k\rfloor\ge2$.

\begin{lemma}\label{v:lem:fejer-avg}
For all $t\in\R$, $\frac1L\sum_{m=1}^L\abs{D_m(t)}^2\gg\min(L^2,\dist t^{-2})$.
\end{lemma}

\begin{proof}
We repeat the proof of \cref{lem:c-fejer}, which we use below to average over
progression lengths after applying Parseval.
If $\dist t\le1/L$, then for $m\le L/2$,
$\abs{D_m(t)}=\abs{\sin\pi mt}/\abs{\sin\pi t}\ge2m/\pi$ (using
$\sin y\ge2y/\pi$ on $[0,\pi/2]$, and continuity at $t\in\Z$), and the average
is $\gg L^2$. Otherwise $\abs{\sum_{m\le L}e(mt)}\le1/(2\dist t)\le L/2$, so the
average of $\sin^2(\pi mt)=(1-\cos2\pi mt)/2$ over $m\le L$ is at least $1/4$,
and $\abs{D_m(t)}^2\ge\sin^2(\pi mt)/(\pi\dist t)^2$.
\end{proof}

\begin{proof}[Proof of \cref{thm:lower-bound-local}]
All the differences $(i-j)d$ in the maximum have absolute value less than
$L^2\le k$, so replacing $G_*$ by $H_T$ changes each normalized sum by at most
$m^2C'/(kd)\le C'$. It therefore suffices to show that the maximum $\mathbf B$
of the same expression for $H_T$ is $\gg\log k$.

By Parseval in $U$,
$\sum_{i,j<m}H_T((i-j)d)=\E\sum_{n\text{ odd}}\frac4{\pi^2n^2}\abs{D_m(ndT)}^2$.
Averaging over $m\le L$ and using \cref{v:lem:fejer-avg}, for every power of two
$d\le L$,
\[
  \mathbf Bd\gg\E\sum_{\substack{1\le n\le L/d\\ n\ \text{odd}}}
  \frac{\min(L^2,\dist{ndT}^{-2})}{n^2}.
\]
Divide by $d^2$ and sum over $d=2^a\le L$. Since $\sum_a2^{-a}\le2$ and every
$h\le L$ is uniquely $2^an$ with $n$ odd,
\begin{equation}\label{v:eq:lb-sum}
  \mathbf B\gg\E\sum_{h=1}^{L}\frac{\min(L^2,\dist{hT}^{-2})}{h^2}.
\end{equation}
Fix $T$ and a power of two $Q\le L$. Two of the $Q+1$ points
$0,T,\dots,QT$ lie in one of $Q$ arcs of length $1/Q$, so some $1\le h\le Q$
has $\dist{hT}\le1/Q$, and $Q^{-2}\sum_{h\le Q}\min(L^2,\dist{hT}^{-2})\ge1$.
Summing over the $\gg\log L$ powers of two $Q\le L$, and noting that the total
weight at $h$ is $\sum_{Q\ge h}Q^{-2}\le\frac43h^{-2}$, the right side of
\eqref{v:eq:lb-sum} is $\gg\log L\gg\log k$, uniformly in $T$. Since
$\mathbf B\ge c\log k$ and the replacement costs at most $C'$, the theorem holds
for $k\ge k_0(C')$.
\end{proof}

\section{Arc masses of the constructed measures}\label{sec:arc-tests}

A stationary endpoint signing with constant $C$ has a coordinate spectral
measure $\xi$ satisfying the arc-product inequality of \cite{DavisArcMass}
\[
  \prod_{j=1}^k\xi(I_j)\ge (2Ck)^{-900k}
\]
for every partition of $\T$ into $k\ge2$ consecutive arcs of length $1/k$.
Does this test distinguish the measures constructed above from the spectra
of sign sequences? We study the least mass of an arc of a given length,
\[
 m_\xi(u)=\inf_{\abs I=u}\xi(I),\qquad 0<u\le1,
\]
where the infimum is over half-open arcs. We begin with the rational mixture
of \cref{v:rem:translates}, then determine which dyadic lower bounds are
compatible with the inverse-square moment condition. Finally we return to
the local laws of \cref{thm:local-laws}.

\subsection{The rational mixture}
Write $Z=\sum_{q\ge1}\varphi(q)q^{-6}$, with $\varphi(1)=1$. The measure in \cref{v:rem:translates} is
\[
 \lambda(I)=Z^{-1}\int\sum_{q\ge1}q^{-6}
       \sum_{a\bmod q}^{*}\ind_I(t+a/q)\,d\sigma(t).
\]
For any integer $k\ge2$, each translated grid $t+\{j/k:0\le j<k\}$ meets every arc of length $1/k$. Reducing the fraction of a point that hits gives a term of weight at least $k^{-6}$. Since $Z\le\sum_{q\ge1}q^{-5}<2$, we have
\begin{equation}\label{eq:arc-test}
 m_\lambda(1/k)\ge \frac{1}{2k^6},\qquad
 \prod_{j=1}^k\lambda(I_j)\ge (2k^6)^{-k}\ge (2Ck)^{-900k}\quad(C\ge1).
\end{equation}
Thus the product condition alone cannot exclude this full-support example. The same estimate holds for any probability convolution of $\lambda$, by averaging the arc inequality over translations.

For this particular mixture one can determine the order of the least arc mass. Constants in the next proposition may depend on the alphabet and the measure constructed in \cref{thm:vector-measure}.

\begin{proposition}\label{prop:least-mass}
Uniformly for $0<u\le1$,
\[
 m_\lambda(u)\asymp \lambda([-u/2,u/2))\asymp u^3.
\]
\end{proposition}

\begin{proof}
Let $b=1/(A+2)$, so that $\dist{nt}\ge b/n$ on $\supp\sigma$ for all $n\ge1$, by \cref{v:lem:cylinders}\,(c), since $\supp\sigma\subset K\cup(-K)$ and $\dist{-nt}=\dist{nt}$. A hit of the centered arc by $t+a/q$ forces $b/q\le qu/2$, hence $q\ge(2b/u)^{1/2}$. For $R\le q<2R$ the distinct reduced fractions are separated by at least $1/(4R^2)$ on the circle. For fixed $t$ at most $1+4R^2u$ can hit. Consequently the centered arc has mass at most
\[
 Z^{-1}\sum_{\substack{R\ \mathrm{dyadic},\ R\ge1\\ 2R\ge(2b/u)^{1/2}}}
 R^{-6}(1+4R^2u)\ll_b u^3.
\]

For the lower bound fix the center $x$ of an arbitrary arc of length $u$. Put $Q=\lceil D/\sqrt u\rceil$ for a large constant $D$. Dirichlet approximation gives for each $t$ a reduced $a/q$, $1\le q\le Q$, with
$\dist{x-t-a/q}\le 1/(qQ)$. If $q\ge4/(Qu)$, this is a hit in the interior. We bound the mass of the set where a smaller denominator is possible.

For dyadic $R<4/(Qu)$ and $R\le q<2R$, such points $t$ lie within $1/(RQ)$ of a center $x-a/q$. By \cref{v:lem:measure}\,(b) and the cylinder lengths, $\supp\sigma\subset K\cup(-K)$ can be covered by $O(R^{2\delta})$ intervals of length $O(R^{-2})$. Since $R\le Q$ for $D\ge 2$, enlarging each interval by $1/(RQ)$ on both sides has the same length order and captures only $O(1)$ centers by the separation bound. The interval mass estimate $\sigma(I)\ll\abs I^\delta$, from \cref{v:lem:measure}\,(d) and $\sigma\le\nu+\nu(-\,\cdot)$, bounds the cost at this scale by
\[
 O\bigl(R^{2\delta}(RQ)^{-\delta}\bigr)=O((R/Q)^\delta).
\]
Summing the dyadic series gives $O((Q^2u)^{-\delta})\ll D^{-2\delta}$. Choose $D$ so this is at most $1/2$. For at least half the mass a term of weight at least $Q^{-6}$ hits, giving $\lambda(I)\ge Q^{-6}/(2Z)\gg u^3$.
\end{proof}

\subsection{Which uniform lower bounds are possible?}

\begin{proposition}\label{prop:dyadic-profile}
Let $b_j\ge0$ for $j\ge1$. There exists a probability $\xi$ with
\[
 \int_{\T}\dist{dt}^{-2}\,d\xi(t)\ll d\quad(d\ge1),\qquad
 m_\xi(2^{-j})\ge c b_j\quad(j\ge1)
\]
for some $c>0$ depending on the sequence if and only if $\sum_{j\ge1}4^j b_j<\infty$.
In the existence assertion one may require $\xi$ to be symmetric, nonatomic, singular and of full support, with $\widehat\xi(n)\to0$ as $\abs n\to\infty$.
\end{proposition}

\begin{proof}
For necessity take $I_j=[-2^{-j-1},2^{-j-1})$. Summation of a geometric progression gives
\[
 \sum_{j\ge1}4^j\ind_{I_j}(t)\ll\dist t^{-2}\qquad(t\ne 0).
\]
The moment hypothesis excludes an atom at zero. Integrate this inequality and use the hypothesis at $d=1$.

Conversely write $B_* = 1+\sum_{j\ge1}4^jb_j$. Take the lifts $\eta_q$ in \cref{v:lem:lifts} and normalize the finite measure
\[
 \sum_{j\ge1}\bigl(2^j b_j/B_*+2^{-2j}\bigr)\eta_{2^j}.
\]
Its inverse-square moment at step $d$ is $O(d\sum_j(4^jb_j/B_*+2^{-j}))=O(d)$ by that lemma and $\abs{1-e(y)}\le2\pi\dist y$. Each $\eta_{2^j}$ gives every arc of length $2^{-j}$ exactly $2^{-j}$, conditionally on the angle $T$. The normalizing mass is between $1/3$ and $4/3$. This gives the lower bounds after normalization. Since every weight is positive, every arc of length $2^{-j}$ has positive mass for every $j$, so $\xi$ has full support. Each lift is symmetric and nonatomic. Its support is a finite union of scaled translates of the null set $\supp\sigma$, so the countable mixture is singular. For Fourier decay, $\widehat{\eta_q}(n)$ is $\widehat\sigma(n/q)$ or $0$ by the formula before \cref{v:lem:lifts}. Given $\epsilon>0$, choose $J_0$ so that the normalized weights with $j>J_0$ sum to less than $\epsilon$; the finitely many terms with $j\le J_0$ tend to $0$ as $\abs n\to\infty$ because $\widehat\sigma(m)\to0$ as $\abs m\to\infty$ by \cref{v:prop:fourier}.
\end{proof}

For example $b_j=4^{-j}/(j+1)^2$ gives $m_\xi(u)\gg u^2/\log^2(2/u)$ by monotonicity. A bound $m_\xi(u)\gg u^2$ at all small scales is impossible even at step one. These are statements about measures and the vector relaxation. They do not give a sign realization.

\subsection{The spectral measure of the local laws}

The kernel actually used in \cref{v:eq:Gdef} also has a uniform lower bound on arc mass. Here $\sigma$ is the measure of \cref{thm:vector-measure}, with its alphabet fixed.

\begin{proposition}\label{prop:local-arcs}
For each integer $k\ge2$ let $\xi_k$ be the probability whose Fourier coefficients are the kernel $G$ of \eqref{v:eq:Gdef}. Then $m_{\xi_k}(u)\gg u^4$ uniformly in $k$ and $0<u\le1$. For each fixed $k$,
$\xi_k([-u/2,u/2))\ll_k u^4$ as $u\downarrow0$.
\end{proposition}

\begin{proof}
Let $p=1/(100k)$. The spectral measure of $R$ is
$\rho_p=\sum_{n\ne0}\abs{\widehat{f_p}(n)}^2(n\cdot)_*\sigma$, where $(n\cdot)_*$ means pushforward under multiplication by $n$ on the circle. This follows by the Parseval computation in \cref{v:lem:rotation}. Therefore
$\xi_k=(1-2p)^2\rho_p+r\eta$, where $\eta$ is the finite average of lifts in \cref{v:prop:kernel}. For every odd $n\ge1$,
\[
 \abs{\widehat{f_p}(n)}
 =\frac{4\abs{\sin(\pi np/2)}}{\pi^2 p n^2}
 \ge \frac{4}{\pi^2 n^2}.
\]
Indeed $n$ is at distance at least one from every multiple of $200k$, so $\dist{np/2}\ge p/2$.

Take $0<b\le1/2$ with $\dist{nt}\ge b/n$ for all $t\in\supp\sigma$ and $n\ge1$. For fixed $t$ put $Q=\lceil 8/(bu)\rceil$. A reduced Dirichlet approximation $a/q$ to $2t$ with $q\le Q$ and $\dist{2t-a/q}\le1/(qQ)$ satisfies $q\ge bQ/2$. The points $t+2jt$ for $0\le j<q$ lie within $1/Q$ of the corresponding points of the rotated grid $t+ja/q$. Any prescribed arc center is within $1/(2q)+1/Q<u/2$ of one of the odd multiples. This gives a hit with $1\le n\le2Q$. Its squared Fourier weight is $\gg_b u^4$. Integrating over $t$ proves the first assertion.

For fixed $k$ the finitely many lifts in $\eta$ are supported away from zero. If $\dist{nt}\le u/2$ for $n\ge1$, then $n\ge2b/u$, and distinct positive hits differ by at least $b/u$. Summing $\abs{\widehat{f_p}(n)}^2\ll p^{-2}n^{-4}$ on this separated set and including negative indices gives $O_b(p^{-2}u^4)$. Each lift $\eta_q$ with $q\in\mathcal Q\subset[M,2M]$ is carried by points at distance at least $b/q\ge b/(2M)$ from $0$ (as $b\le1/2$), so $\eta([-u/2,u/2))=0$ for $u<b/M$. Hence $\xi_k([-u/2,u/2))\ll_b k^2u^4$ for $u<b/M$, which proves the upper bound.
\end{proof}

Consequently, one constant $C$ suffices for the arc-product inequality
for all the measures $\xi_k$, independently of the number of arcs. Indeed,
on a partition into $s$ equal arcs the product is at least $(c s^{-4})^s$
with $c>0$ absolute. The progression second moments still carry the factor
$\log(2k)$, and the laws specify at most $k$ signs at a time. Passing the
arc test therefore leaves the existence of an infinite signing open.

\part*{Part III. Rigidity}

\section{Rigidity of inverse-square spectral measures}\label{sec:rigidity}

Every endpoint sign sequence produces a probability $\mu$ on $\T$ with
\begin{equation}\label{r:eq-moment}
  \int_{\T}\dist{d\theta}^{-2}\,d\mu(\theta)\le K_0\,d\qquad(d=1,2,\dots)
\end{equation}
(\cref{r:lem-spectral} below). In this section we show that such a measure
is carried by countably many sets on which no two points differ by a
rational number whose denominator has all its prime factors in a fixed
finite set $S$ (\cref{thm:rigidity-finite}). The proof pushes $\mu$ along
the geodesic flow on the modular surface and applies Lindenstrauss's
measure classification \cite[Theorem~1.1]{Lindenstrauss2006}. As a
consequence, the aligned blocks of an endpoint sequence at any length $q$
supported on $S$ have at least $c\sqrt q$ essentially different types
(\cref{cor:aligned-blocks}). In \cref{r:sec-cond} we formulate the
extension to all primes and to rational affine relations. This extension
would give orthogonality uniformly over endpoint words and multiplicative
functions $f$ with $\abs{f(n)}\le1$ for all $n$. We identify the additional
hypothesis needed for this argument.

\subsection*{Relation to earlier work}
The method of pushing a measure on $\T$ along the geodesic flow, controlling
escape of mass and invoking Lindenstrauss's theorem goes back to
Einsiedler, Fishman and Shapira \cite{EFS}, who used it for $\times n$-invariant
measures; here invariance is replaced by the moment bound
\eqref{r:eq-moment}. In the public collection of C.~Davis
\cite{DavisRational}, an unreviewed note (BLOCKS, 12 December 2026) proves, for a fixed finite
set of primes, a lower bound $c\sqrt M$ for the dimension of the span of the
aligned blocks of length $M$, by the same route (cusp estimate, positive
entropy, recurrence at the finite places, \cite[Theorem~1.1]{Lindenstrauss2006}).
\Cref{thm:rigidity-finite} and \cref{cor:aligned-blocks}, whose block
statement is a Hamming-ball covering version, therefore overlap that note in
statement and method; our contribution is a complete written proof. A second
unreviewed note there (RATIONAL, 12 December 2026) states as a partial theorem
the same dimension bound for \emph{every} $M$, arguing via the proof of
\cite[Theorem~7.1]{Lindenstrauss2006} and \cite[Theorem~7.6]{Lindenstrauss2006}
on a non-$S$-algebraic product. We have been unable to justify the extension
of Theorem~7.1 used there for the determinant-one relation.
\Cref{hyp:hecke} below concerns the larger projective relation. The same collection
\cite{DavisCollection} proves uniform orthogonality of endpoint words to
every fixed automatic sequence, the model for \cref{conj:uniform-orth}.
The passage from disjointness of prime dilations to orthogonality with
multiplicative functions is the K\'atai--Bourgain--Sarnak--Ziegler mechanism
\cite{Katai1986,BSZ}; el Abdalaoui, Lema\'nczyk and de la Rue \cite{ALR}
use spectral disjointness of powers in exactly this way. The distinction between
the coordinate spectral measure in \cite{DavisCollection} and the full dynamical
spectrum in \cite{AbdalaouiNerurkar} is relevant here. We do not infer M\"obius
orthogonality from singularity of the coordinate spectral measure.

\subsection{Setting and statements}\label{r:sec-statements}

Throughout, $\T=\R/\Z$, $e(t)=\exp(2\pi i t)$ and $\dist{t}$ is the distance
from $t$ to $\Z$. Real representatives of points of $\T$ are taken in
$[0,1)$. For a nonempty finite set $S$ of primes put
\[
  P=\prod_{p\in S}p,\qquad D_S=\Z[1/P]/\Z\subset\T .
\]
A \emph{$D_S$-transversal} is a Borel set $E\subset\T$ meeting every coset
$\theta+D_S$ in at most one point. Every Borel subset of a transversal is a transversal.

\begin{theorem}\label{thm:rigidity-finite}
Let $S$ be a nonempty finite set of primes and let $\mu$ be a Borel
probability on $\T$ satisfying \eqref{r:eq-moment} for some $K_0$. Then
there are countably many compact $D_S$-transversals whose union has full
$\mu$-measure. In particular some compact $D_S$-transversal has positive
$\mu$-measure.
\end{theorem}

For a sign sequence $x=(x_n)_{n\ge0}$ write
\[
  D_x(d)=\sup_{a\ge0,\ m\ge1}\Bigl|\sum_{j=0}^{m-1}x_{a+jd}\Bigr| .
\]

\begin{corollary}\label{cor:aligned-blocks}
Let $x\in\{-1,1\}^{\N_0}$ satisfy $D_x(d)\le C\sqrt d$ for all $d\ge1$, and
let $S$ be a nonempty finite set of primes. There are $c,\rho>0$, depending
on $x$, $C$ and $S$, with the following property. For every integer $q\ge1$
all of whose prime factors lie in $S$ and every $b\ge0$, the blocks
\[
  w_j=(x_{b+qj},x_{b+qj+1},\dots,x_{b+qj+q-1})\in\{-1,1\}^q\qquad(j\ge0)
\]
cannot be covered by fewer than $c\sqrt q$ Hamming balls of radius $\rho q$.
\end{corollary}

The constants are explicit in terms of one number $a=\mu(F)>0$ attached to
$x$: one may take $c=a/(4(1+4\pi)^2C^2)$ and $\rho=a/32$. The corollary
excludes, for instance, endpoint sequences built at arbitrarily large
$S$-smooth scales from a bounded number of block types, even allowing a
small fixed proportion of errors in each block.

\begin{lemma}\label{r:lem-spectral}
Let $x_0,x_1,\dots$ be complex numbers with $\abs{x_n}\le1$ such that every
sum of $x$ over a finite progression of step $d$ has absolute value at most
$C\sqrt d$. Let $P_N(\theta)=\sum_{n<N}x_ne(n\theta)$ and let $\mu$ be a
weak limit, along some sequence $N\to\infty$, of the measures
$\abs{P_N(\theta)}^2d\theta/N$. Then $\mu$ satisfies \eqref{r:eq-moment}
with $K_0=2\pi^2C^2$. The same holds for weak limits of
$\abs{\widehat{y^{(N)}}(\theta)}^2d\theta/N$ when $y^{(N)}$ is any word of
length $N$ with the same progression bounds.
\end{lemma}

\begin{proof}
Fix $d,m\ge1$ and put $\Delta_m(s)=\sum_{j<m}e(js)$. The coefficient of
$e(n\theta)$ in $P_N(\theta)\Delta_m(d\theta)$ is $\sum_j x_{n-jd}$ over those
$j<m$ with $0\le n-jd<N$, a sum over a progression of step $d$; it is
therefore at most $C\sqrt d$ in absolute value, and it vanishes unless
$0\le n<N+(m-1)d$. By Parseval,
\[
  \frac1N\int_{\T}\abs{\Delta_m(d\theta)}^2\abs{P_N(\theta)}^2\,d\theta
  \le C^2d\,\frac{N+(m-1)d}{N}.
\]
The integrand is a continuous function times $\abs{P_N}^2$, so letting $N\to\infty$
gives $\int\abs{\Delta_m(d\theta)}^2d\mu\le C^2d$. Average over $1\le m\le M$.
If $s\in\Z$ the average of $\abs{\Delta_m(s)}^2=m^2$ is at least $M^2/3$, so
$\mu\{d\theta\in\Z\}\le 3C^2d/M^2$ for every $M$, that is,
$\mu\{d\theta\in\Z\}=0$. If $s\notin\Z$,
$\abs{\Delta_m(s)}^2=(2-2\cos 2\pi ms)/\abs{1-e(s)}^2$, whose Ces\`aro means
converge to $2/\abs{1-e(s)}^2\ge 1/(2\pi^2\dist{s}^2)$, because
$\abs{1-e(s)}=2\abs{\sin\pi s}\le2\pi\dist{s}$. Fatou's lemma gives
$\int\dist{d\theta}^{-2}d\mu\le2\pi^2C^2d$. The second statement has the
same proof.
\end{proof}

\subsection{Two consequences of the moment bound}\label{r:sec-two}

\begin{lemma}\label{r:lem-arc}
If $\mu$ satisfies \eqref{r:eq-moment}, then every arc $I\subset\T$ of
length $r\le1/4$ has $\mu(I)\le4K_0\sqrt r$. In particular $\mu$ has no atoms.
\end{lemma}

\begin{proof}
Let $\theta_0$ be the centre of $I$ and $Q=\lfloor r^{-1/2}\rfloor\ge2$. By
Dirichlet's theorem some $1\le d\le Q$ has $\dist{d\theta_0}\le1/(Q+1)\le\sqrt r$.
For $\theta\in I$ we get $\dist{d\theta}\le\sqrt r+dr/2\le2\sqrt r$. Hence
$\mu(I)\le4r\int\dist{d\theta}^{-2}d\mu\le4rK_0d\le4K_0\sqrt r$.
\end{proof}

Let $H=\SL_2(\R)$, $\Gamma_0=\SL_2(\Z)$ and $X=H/\Gamma_0$, which we identify
with the space of unimodular lattices in $\R^2$ via $h\Gamma_0\mapsto h\Z^2$.
Throughout this section $H$ acts on $X$ \emph{on the left}. Put
\[
  u_\theta=\begin{pmatrix}1&\theta\\0&1\end{pmatrix},\qquad
  a_t=\begin{pmatrix}e^{t}&0\\0&e^{-t}\end{pmatrix},\qquad
  x_t(\theta)=a_tu_\theta\Gamma_0\in X,\qquad
  \lambda_t=(x_t)_*\mu .
\]
(In this part $a_t$ and $H$ have the meaning just given; they differ from the
$a_s=\mathrm{diag}(e^{s/2},e^{-s/2})$ of Part~I and from the envelope $H$.)
Since $u_{\theta+1}\Gamma_0=u_\theta\Gamma_0$, $x_t$ is defined on $\T$; for
real $\theta$ we use the same formula. Note $a_tu_\theta a_{-t}=u_{e^{2t}\theta}$.
Let $\ell(x)$ be the length of a shortest nonzero vector of the lattice $x$.
By Hermite's bound $\ell(x)^2\le2/\sqrt3$, and $\ell(hx)\ge\ell(x)/\abs{h^{-1}}$,
where $\abs{\cdot}$ is the Euclidean operator norm; in particular
$\ell(a_{\pm1}x)\ge e^{-1}\ell(x)$.

\begin{lemma}\label{r:lem-cusp}
If $\mu$ satisfies \eqref{r:eq-moment}, then $\lambda_t\{\ell<\eps\}\le K_0\eps^4$
for all $t\ge0$ and $0<\eps<1$.
\end{lemma}

\begin{proof}
The lattice $x_t(\theta)$ consists of the vectors
$(e^t(m+n\theta),e^{-t}n)$ with $(m,n)\in\Z^2$. If such a vector is nonzero
and shorter than $\eps$, then $n\ne0$ (otherwise its length is
$e^t\abs m\ge1$), $\abs n<\eps e^t$ and $\dist{\abs n\theta}<\eps e^{-t}$.
Writing $d=\abs n$ and using Chebyshev's inequality with \eqref{r:eq-moment},
\[
  \lambda_t\{\ell<\eps\}\le\sum_{1\le d<\eps e^t}\mu\{\dist{d\theta}<\eps e^{-t}\}
  \le\sum_{1\le d<\eps e^t}\eps^2e^{-2t}K_0d\le K_0\eps^4 .\qedhere
\]
\end{proof}

For comparison, let $m_X$ be the $H$-invariant probability on $X$. By
Siegel's mean value theorem \cite{Siegel1945}, the expected number of
primitive vectors of a random lattice in the disc of radius $\eps$ is
$\pi\eps^2/\zeta(2)=6\eps^2/\pi$. For $\eps\le1$ a unimodular lattice has at
most one pair $\pm v$ of primitive vectors of length $<\eps$ (two
non-parallel such vectors would span a sublattice of covolume $<1$), so
\begin{equation}\label{r:eq-haar-cusp}
  m_X\{\ell<\eps\}=3\eps^2/\pi\qquad(0<\eps\le1).
\end{equation}

\subsection{The geodesic limit}\label{r:sec-limit}

Fix $\mu$ satisfying \eqref{r:eq-moment}. By \cref{r:lem-cusp} and Mahler's
compactness criterion \cite{Mahler1946} (the sets $\{\ell\ge\eps\}$ are
compact), the probabilities
\[
  \eta_T=\frac1T\int_0^T\lambda_t\,dt\qquad(T>0)
\]
are tight. Fix integers $N_j\to\infty$ such that $\eta_{N_j}$ converges
weakly to a probability $\eta$ on $X$. Since $(a_s)_*\eta_T$ and $\eta_T$
differ in total variation by at most $2\abs s/T$, $\eta$ is invariant under
the diagonal group $A=\{a_t\}$. Because $\{\ell<\eps\}$ is open,
\begin{equation}\label{r:eq-eta-cusp}
  \eta\{\ell<\eps\}\le\liminf_j\eta_{N_j}\{\ell<\eps\}\le K_0\eps^4 .
\end{equation}
Comparing with \eqref{r:eq-haar-cusp} as $\eps\to0$ we see that $\eta$ has
no Haar component: there is no $c>0$ with $\eta\ge c\,m_X$.

\subsection{Entropy of the geodesic limit}\label{r:sec-entropy}

Put $T=a_1$ and $\xi=\int_0^1\lambda_s\,ds$, so that
$\eta_N=N^{-1}\sum_{i<N}T_*^i\xi$ for integers $N$, and each $T_*^i\xi$ is
again an average of the $\lambda_t$.

\begin{lemma}\label{r:lem-unique}
Let $c_0=1/30$. If $x\in X$, $h_1,h_2\in H$, $\abs{h_i-I}\le c_0\ell(x)^2$
and $h_1x=h_2x$, then $h_1=h_2$.
\end{lemma}

\begin{proof}
Let $v_1$ be a shortest vector of $x$ and complete it to an oriented basis
$v_1,v_2$ with the component of $v_2$ along $v_1$ of length at most
$\ell/2$, where $\ell=\ell(x)$. The perpendicular component has length
$1/\ell$, so $\abs{v_2}\le1.6/\ell$ and the basis matrix $B$ satisfies
$\abs B=\abs{B^{-1}}\le2/\ell$, using $\ell^2\le1.2$. Since
$\abs{h_2^{-1}}\le4/3$, the matrix $g=h_2^{-1}h_1$ has
$\abs{g-I}\le\frac43\cdot2c_0\ell^2$. As $gB\Z^2=B\Z^2$, the matrix
$B^{-1}gB$ is integral, and $\abs{B^{-1}gB-I}\le\frac4{\ell^2}\cdot\frac83c_0\ell^2<1$.
An integral matrix of norm less than one is zero, so $g=I$.
\end{proof}

Put $c_1=e^{-4}c_0/2$ and fix $b\in(1,2)$ such that
$\eta\{\ell=b2^{-j}\}=0$ for all $j\ge0$ (all but countably many $b$
qualify). Define shells $X_0=\{\ell\ge b/2\}$ and
$X_j=\{b2^{-j-1}\le\ell<b2^{-j}\}$ for $j\ge1$.

\begin{lemma}\label{r:lem-partition}
There is a countable Borel partition $\mathcal P$ of $X$, refining the
shells, with the following properties.
\begin{enumerate}[label=\textup{(\alph*)}]
\item If $y,z$ lie in one atom then $z=hy$ for some $h\in H$ with
$\abs{h-I}\le c_1\ell(y)^2$.
\item The shell $X_j$ contains at most $C_*2^{6j}$ atoms, for an absolute $C_*$.
\item Every atom has $\eta$-null boundary.
\end{enumerate}
\end{lemma}

\begin{proof}
For $x\in X$ and $r>0$ put $W(x,r)=\{hx:\abs{h-I}<r\}$. By
\cref{r:lem-unique} the map $h\mapsto hx$ is injective on
$\{\abs{h-I}<c_0\ell(x)^2\}$; being continuous and open, it is a
homeomorphism onto an open subset of $X$, and on that subset
$f_x(hx)=\abs{h-I}$ is continuous. For $r\le c_0\ell(x)^2/2$ the boundary
of $W(x,r)$ lies in $\{f_x=r\}$; these level sets are disjoint for distinct
$r$, so for all but countably many $r$ the boundary is $\eta$-null.

Fix $j$ and put $\rho_j=c_1b^24^{-j-1}/4$, so that $\rho_j\le c_1\ell(y)^2/4$
for $y\in X_j$. Choose a maximal family $\{x_k\}\subset X_j$ for which the
sets $W(x_k,\rho_j/8)$ are pairwise disjoint. Each of them is the injective
image of a matrix ball, so its $m_X$-measure is at least an absolute
multiple of $\rho_j^3$; hence the family has at most $C_*2^{6j}$ members.
If $y\in X_j$, maximality gives $h_1y=h_2x_k$ with
$\abs{h_i-I}<\rho_j/8$, whence $y=h_1^{-1}h_2x_k$ with
$\abs{h_1^{-1}h_2-I}\le\frac43\cdot\frac{\rho_j}4<\frac{\rho_j}2$.
Choose $r_k\in(\rho_j/2,\rho_j)$ with $\eta(\partial W(x_k,r_k))=0$; the sets
$W(x_k,r_k)$ cover $X_j$. The atoms in $X_j$ are
$X_j\cap W(x_k,r_k)\setminus\bigcup_{i<k}W(x_i,r_i)$. Their boundaries lie in
the union of the shell boundaries and the $\partial W(x_k,r_k)$, giving (c).
If $y=h_1x_k$ and $z=h_2x_k$ with $\abs{h_i-I}<\rho_j$, then $z=h_2h_1^{-1}y$
and $\abs{h_2h_1^{-1}-I}\le\frac43\cdot2\rho_j<c_1\ell(y)^2$, giving (a).
\end{proof}

\begin{proposition}\label{r:prop-entropy}
The limit $\eta$ satisfies $h_\eta(T)\ge1$ \textup{(}natural logarithms\textup{)}.
\end{proposition}

\begin{proof}
\emph{Uniform entropy tails.} Let $\nu$ be $\eta$ or any average of the
$\lambda_t$, $t\ge0$. By \cref{r:lem-cusp} and \eqref{r:eq-eta-cusp},
$\beta_j:=\nu(X_j)\le16K_02^{-4j}$ for $j\ge1$. Since $\beta\mapsto\beta\log(m/\beta)$
increases for $\beta\le m/e$, the contribution of shell $j$ to
$H_\nu(\mathcal P)$ is at most
$\beta_j\log(C_*2^{6j}/\beta_j)\le16K_02^{-4j}\log(C_*2^{10j}/16K_0)$ once
$j$ exceeds a threshold $J_0$ depending on $K_0$. For $J\ge J_0$ let
$\tau_J$ be the sum of these upper bounds over $j>J$. Then $\tau_J\to0$.
Let $\mathcal P_J$ be the finite partition obtained
by merging all atoms in $\bigcup_{j>J}X_j$. Then
$H_\nu(\mathcal P\mid\mathcal P_J)\le\tau_J$, and for every $r\ge1$,
\[
  H_\nu(\mathcal P^r\mid\mathcal P_J^r)\le\sum_{i<r}H_{T^i_*\nu}(\mathcal P\mid\mathcal P_J)\le r\tau_J,
  \qquad \mathcal Q^r=\bigvee_{i<r}T^{-i}\mathcal Q,
\]
because $T^i_*\nu$ belongs to the same class of measures. The atoms of
$\mathcal P_J^r$ have $\eta$-null boundaries, by (c) and invariance of
$\eta$, so $H_{\eta_{N_j}}(\mathcal P_J^r)\to H_\eta(\mathcal P_J^r)$. Consequently
\begin{equation}\label{r:eq-entropy-conv}
  \limsup_{j\to\infty}\bigl|H_{\eta_{N_j}}(\mathcal P^r)-H_\eta(\mathcal P^r)\bigr|\le2r\tau_J
  \qquad (J\ge J_0).
\end{equation}
Letting $J\to\infty$ gives $H_{\eta_{N_j}}(\mathcal P^r)\to H_\eta(\mathcal P^r)$.

\emph{Small atoms for $\xi$.} The set $\{a_su_\theta\Gamma_0:0\le s,\theta\le1\}$
is compact; let $\ell_*>0$ be the minimum of $\ell$ on it and
$\delta_*=e^{-2}c_0\ell_*^2/2$. Fix $s\in[0,1]$, $n\ge1$ and an atom
$\bigcap_{i<n}T^{-i}A_i$ of $\mathcal P^n$. Let $\theta<\theta'$ lie in an
interval of length $\delta_*$ and suppose $y_i=T^ix_s(\theta)$ and
$y_i'=T^ix_s(\theta')$ lie in $A_i$ for all $i<n$. Put
$g_i=u_{e^{2(s+i)}(\theta'-\theta)}$, so $y_i'=g_iy_i$. We show by induction
that $\abs{g_i-I}\le c_1\ell(y_i)^2$. By (a) there is $h$ with $y_i'=hy_i$
and $\abs{h-I}\le c_1\ell(y_i)^2$. For $i=0$, $\abs{g_0-I}\le e^2\delta_*\le c_0\ell(y_0)^2$;
for $i\ge1$, $\abs{g_i-I}=e^2\abs{g_{i-1}-I}\le e^2c_1\ell(y_{i-1})^2\le e^4c_1\ell(y_i)^2\le c_0\ell(y_i)^2$.
In either case \cref{r:lem-unique} gives $g_i=h$, completing the induction.
At $i=n-1$ we get $e^{2(n-1)}(\theta'-\theta)\le1.2c_1$. Hence, within each
of the $\lceil1/\delta_*\rceil$ intervals, the parameters $\theta$ with
$x_s(\theta)$ in a given atom of $\mathcal P^n$ lie in an arc of length
$O(e^{-2n})$, and by \cref{r:lem-arc} each atom has $\lambda_s$-measure
$O_{K_0}(e^{-n})$, uniformly in $s$. Integrating over $s$, every atom of
$\mathcal P^n$ has $\xi$-measure $O_{K_0}(e^{-n})$, so
$H_\xi(\mathcal P^n)\ge n-O_{K_0}(1)$.

\emph{Averaging.} Fix $r$. For each offset $0\le k<r$, the partition
$\mathcal P^N$ is refined by the join of the blocks $T^{-(k+ir)}\mathcal P^r$
with $k+ir+r\le N$ and at most $2r$ single partitions $T^{-l}\mathcal P$.
Subadditivity, summation over $k$ and concavity of entropy give
\[
  rH_\xi(\mathcal P^N)\le\sum_{i<N}H_{T^i_*\xi}(\mathcal P^r)+2r^2\sup_{l\ge0}H_{T^l_*\xi}(\mathcal P)
  \le N\,H_{\eta_N}(\mathcal P^r)+O_{K_0,r}(1),
\]
the last supremum being finite by the tail bound. Divide by $N=N_j$, let
$j\to\infty$ using \eqref{r:eq-entropy-conv}, and obtain
$r\le H_\eta(\mathcal P^r)$. Hence $h_\eta(T)\ge h_\eta(T,\mathcal P)=\lim_r H_\eta(\mathcal P^r)/r\ge1$.
\end{proof}

For comparison, $h_{m_X}(T)=2$.

\subsection{Transversals and Hecke recurrence}\label{r:sec-recurrence}

For $q\ge1$ let
\[
  M_q(\mu)=\sup\{\mu(E):E\subset\T\ \text{Borel},\ \theta\mapsto q\theta\ \text{injective on }E\}.
\]
Injectivity of multiplication by $P^{k+1}$ implies injectivity of
multiplication by $P^k$, so $M_{P^k}(\mu)$ decreases in $k$.

\begin{lemma}\label{r:lem-weakstar}
If every $D_S$-transversal is $\mu$-null, then $M_{P^k}(\mu)\to0$.
\end{lemma}

\begin{proof}
Suppose $M_{P^k}(\mu)\ge a>0$ for all $k$ and choose $P^k$-injective Borel
sets $E_k$ with $\mu(E_k)\ge a/2$. Let $\tilde\mu=\sum_{r\in D_S}w_r(\tau_r)_*\mu$,
where $\tau_r(\theta)=\theta+r$ and the weights $w_r>0$ have finite sum.
Translations by $D_S$ preserve the measure class of $\tilde\mu$, so
$g\mapsto g\circ\tau_r$ is weak-star continuous on $L^\infty(\tilde\mu)$, and
$d\mu/d\tilde\mu\in L^1(\tilde\mu)$. By separability of $L^1(\tilde\mu)$, a
subsequence of $\ind_{E_k}$ converges weak-star to some $f$ with $0\le f\le1$
and $\int f\,d\mu\ge a/2$. If $F\subset D_S$ is finite, then
$F\subset P^{-k}\Z/\Z$ for large $k$, and then $\sum_{r\in F}\ind_{E_k}(\theta+r)\le1$:
two distinct points $\theta+r,\theta+r'$ of $E_k$ would have the same image
under multiplication by $P^k$. Passing to the limit,
$\sum_{r\in F}f(\theta+r)\le1$ for $\tilde\mu$-a.e.\ $\theta$. Let $Z$ be the
intersection of the $D_S$-translates of the set where these countably many
inequalities hold; $Z$ is $D_S$-invariant and $\tilde\mu$-conull. The set
$E=Z\cap\{f>a/4\}$ has $\mu(E)\ge a/4$ and meets each coset of $D_S$ in fewer
than $4/a$ points. For $\theta\in E$ let $\operatorname{rk}(\theta)$ be the
number of $r\in D_S$ with $\theta+r\in E$ and $\theta+r<\theta$ (in $[0,1)$);
this is a Borel function, and each set $\{\operatorname{rk}=i\}$ is a
$D_S$-transversal. One of them has positive $\mu$-measure, a contradiction.
\end{proof}

Now put
\[
  L=\prod_{p\in S}\SL_2(\Q_p),\qquad K=\prod_{p\in S}\SL_2(\Z_p),\qquad
  \Gamma=\SL_2(\Z[1/P]),
\]
with $\Gamma$ embedded diagonally in $G=H\times L$. For $\gamma\in\Gamma$ and
$l\in L$ define the sizes
\[
  \abs{\gamma}_S=\max_{p\in S}\max_{i,j}\abs{\gamma_{ij}}_p\ge1,\qquad
  \abs{l}_S=\max_{p\in S}\max_{i,j}\abs{(l_p)_{ij}}_p .
\]
Both are invariant under multiplication on either side by
$\Gamma_0$ (respectively by $K$) and under inversion, since inversion in
$\SL_2$ is the adjugate. The following facts are standard.
\begin{enumerate}[label=(\roman*)]
\item $\Gamma$ is discrete in $G$: an element of $\Gamma$ lying in $U\times K$
with $U\subset H$ bounded has entries in $\Z[1/P]\cap\bigcap_{p\in S}\Z_p=\Z$
and bounded, so there are finitely many. Moreover $\Gamma\cap(\{1\}\times L)=\{1\}$.
\item The projection of $\Gamma$ to $L$ is dense, since $\Z[1/P]$ is dense
in $\prod_{p\in S}\Q_p$ and elementary matrices generate each $\SL_2(\Q_p)$.
Since $K$ is open, every $l\in L$ satisfies $\gamma l\in K$ for some
$\gamma\in\Gamma$, and $\Gamma\cap(H\times K)=\Gamma_0$. Hence
$\Gamma\backslash G/K\cong\Gamma_0\backslash H$, by
$\Gamma(h,l)K\mapsto\Gamma_0\gamma h$ for any $\gamma\in\Gamma$ with $\gamma l\in K$.
Composing with inversion $\Gamma_0 h\mapsto h^{-1}\Gamma_0$ identifies
$\Gamma\backslash G/K$ with $X$, the right action of $a_t$ on the former with the
left action of $a_{-t}$ on $X$.
\item For each $R$ the set $\{\gamma\in\Gamma:\abs\gamma_S\le R\}$ is a finite union
of cosets $\gamma\Gamma_0$: its elements have entries in $P^{-u}\Z$ for some
$u=u(R)$, the lattice $P^u\gamma\Z^2$ is one of the finitely many sublattices of
index $P^{2u}$ in $\Z^2$, and $\gamma\Z^2$ determines $\gamma\Gamma_0$.
\end{enumerate}
Under the identification in (ii), the $L/K$-leaf through the point $h\Gamma_0\in X$
is its Hecke orbit $\{h\gamma\Gamma_0:\gamma\in\Gamma\}$: the parameter $lK$
corresponds to $h\gamma\Gamma_0$ when $l\in\gamma K$. Indeed,
multiplication by $\gamma^{-1}$ on the left takes $(h^{-1},l)$ to
$(\gamma^{-1}h^{-1},\gamma^{-1}l)$ with $\gamma^{-1}l\in K$.
Thus $\abs{l}_S=\abs{\gamma}_S$,
and leaving every compact subset of $L/K$ means $\abs\gamma_S\to\infty$.
Thus Lindenstrauss's recurrence condition \cite[Definition~2.3]{Lindenstrauss2006}
for an $A$-invariant probability $\nu$ on $X$ reads as follows.

\begin{definition}\label{r:def-recurrent}
$\nu$ is \emph{$S$-Hecke recurrent} if for every Borel $B\subset X$ with
$\nu(B)>0$, for $\nu$-a.e.\ $h\Gamma_0\in B$ and every $R$, there is
$\gamma\in\Gamma$ with $\abs\gamma_S>R$ and $h\gamma\Gamma_0\in B$.
\end{definition}

Write $\mathcal E_{(R,R']}$ for the set of pairs $(h\Gamma_0,h\gamma\Gamma_0)$
with $h\in H$, $\gamma\in\Gamma$ and $R<\abs\gamma_S\le R'$. By (iii) and
two-sided $\Gamma_0$-invariance of the size, $\mathcal E_{(R,R']}$ is a finite
union of Hecke correspondences, and it is closed in $X\times X$: if
$(h_n\Gamma_0,h_n\gamma_n\Gamma_0)\to(x,y)$, replace $h_n$ by $h_n\delta_n\to h$
with $\delta_n\in\Gamma_0$ and $x=h\Gamma_0$, note that
$\delta_n^{-1}\gamma_n$ still has size in $(R,R']$, pass to a subsequence on
which it lies in one coset $\gamma\Gamma_0$, and conclude
$y=h\gamma\Gamma_0$. For the same reason the set of points of a Borel set $B$
admitting a Hecke neighbour in $B$ of size in a given range is Borel.

\begin{proposition}\label{r:prop-recurrent}
If every $D_S$-transversal is $\mu$-null, then $\eta$ is $S$-Hecke recurrent.
\end{proposition}

\begin{proof}
If not, there are a Borel set $B$, an integer $R$ and a Borel set
$B'\subset B$ with $\eta(B')>0$ such that no point of $B'$ has a Hecke
neighbour in $B$ of size $>R$. Take a compact $F\subset B'$ with $\eta(F)>0$.
For $k$ with $P^k>R$, the compact set $F\times F$ is disjoint from the closed
set $\mathcal E_{(R,P^k]}$, so $F$ has an open neighbourhood $V_k$ with
$(V_k\times V_k)\cap\mathcal E_{(R,P^k]}=\emptyset$.

Fix $t\ge0$ and let $E=x_t^{-1}(V_k)\subset\T$. If $\theta,\theta'\in E$ and
$P^k\theta=P^k\theta'$, then $\theta'=\theta+r$ with $r\in P^{-k}\Z/\Z$, and
$x_t(\theta')=hu_r\Gamma_0$ with $h=a_tu_\theta$. The size
$\abs{u_r}_S=\max(1,\max_p\abs r_p)$ does not depend on the representative of
$r$ and is at most $P^k$. As both points lie in $V_k$, it is at most $R$. So
$r$ lies in the group $\Lambda_R$ of elements of $D_S$ of order dividing
$J_R=\prod_{p\in S}p^{\lfloor\log_pR\rfloor}$, and every fibre of
$\theta\mapsto P^k\theta$ on $E$ lies in one coset of $\Lambda_R$. Ranking the
points of each fibre, $E$ is a union of at most $J_R$ Borel sets on which
multiplication by $P^k$ is injective. Therefore
$\lambda_t(V_k)=\mu(E)\le J_RM_{P^k}(\mu)$ for all $t$, and the same bound holds
for every $\eta_N$. Since $V_k$ is open,
$\eta(F)\le\eta(V_k)\le\liminf_j\eta_{N_j}(V_k)\le J_RM_{P^k}(\mu)$. By
\cref{r:lem-weakstar} the right side tends to zero as $k\to\infty$,
contradicting $\eta(F)>0$.
\end{proof}

\subsection{Proof of \texorpdfstring{\cref{thm:rigidity-finite}}{the finite-prime theorem}}\label{r:sec-proof}

We use Lindenstrauss's theorem in the following form.

\begin{theorem}[{\cite[Theorem~1.1]{Lindenstrauss2006}}]\label{r:thm-lindenstrauss}
Let $G=\SL_2(\R)\times L$ with $L$ an $S$-algebraic group, $K<L$ compact and
$\Gamma<G$ discrete with $\Gamma\cap L$ finite. Let $\nu$ be a probability on
$\Gamma\backslash G/K$ invariant under the diagonal subgroup $A<\SL_2(\R)$
such that \textup{(1)} almost every $A$-ergodic component of $\nu$ has
positive entropy with respect to some \textup{(}equivalently every\textup{)}
nontrivial element of $A$, and \textup{(2)} $\nu$ is $L/K$-recurrent in the
sense of \cite[Definition~2.3]{Lindenstrauss2006}. Then $\nu$ is a convex
combination of algebraic measures invariant under $\SL_2(\R)$.
\end{theorem}

Here $L=\prod_{p\in S}\SL_2(\Q_p)$ is a finite product of algebraic groups
over local fields, hence $S$-algebraic; $K$ is compact; and $\Gamma$ is
discrete with $\Gamma\cap L$ trivial, by (i) above.

\begin{proof}[Proof of \cref{thm:rigidity-finite}]
Suppose every $D_S$-transversal is $\mu$-null. By
\cref{r:prop-recurrent}, $\eta$ is $S$-Hecke recurrent. Let
$\eta=\int\eta_x^A\,d\eta(x)$ be the $A$-ergodic decomposition. By Jacobs'
theorem \cite{Jacobs1963}, applied to the $T$-ergodic decompositions of
$\eta$ and of the $\eta^A_x$, $h_\eta(T)=\int h_{\eta^A_x}(T)\,d\eta(x)$,
which is at least $1$ by \cref{r:prop-entropy}. Hence the $A$-invariant
Borel set $Y=\{x:h_{\eta^A_x}(T)>0\}$ has $\eta(Y)>0$. Let
$\eta_+=\eta(\cdot\cap Y)/\eta(Y)$. Its $A$-ergodic components all have
positive entropy, and it is $S$-Hecke recurrent: if $\eta_+(B)>0$, apply the
recurrence of $\eta$ to $B\cap Y$. Transport $\eta_+$ to $\Gamma\backslash G/K$
by the identification in (ii). Recurrence becomes
\cite[Definition~2.3]{Lindenstrauss2006} by the discussion preceding
\cref{r:def-recurrent}, and invariance and entropy are unchanged, since the
identification conjugates $a_t$ to $a_{-t}$. By \cref{r:thm-lindenstrauss}
$\eta_+$ is $\SL_2(\R)$-invariant, hence $\eta_+=m_X$ because $H$ acts
transitively on $X$. Then $\eta\ge\eta(Y)\,m_X$, contradicting the absence of a Haar
component (\cref{r:sec-limit}). So some $D_S$-transversal $E$ has
$\mu(E)>0$, and by inner regularity some compact $F\subset E$ has
$\mu(F)>0$.

For the countable cover, let $s$ be the supremum of $\mu(U)$ over countable
unions $U$ of compact $D_S$-transversals, and take such unions $U_n$ with
$\mu(U_n)\to s$; then $U=\bigcup U_n$ attains $s$. If $\mu(\T\setminus U)>0$,
the normalized restriction $\mu'$ of $\mu$ to $\T\setminus U$ satisfies
\eqref{r:eq-moment} with $K_0/\mu(\T\setminus U)$ in place of $K_0$, so by
what we proved it gives positive mass to a compact transversal
$F'\subset\T\setminus U$ (intersect with a compact subset of $\T\setminus U$).
Then $U\cup F'$ contradicts the maximality of $s$. Hence $\mu(U)=1$.
\end{proof}

\begin{remark}\label{r:rem-projective-finite}
For finite $S$ the same rigidity input is available for the larger
\emph{projective} Hecke relation, in which $\Gamma$ is replaced by the image
of $\GL_2(\Z[1/P])$ with positive determinant in $\PGL_2$: one takes
$L=\prod_{p\in S}\PGL_2(\Q_p)$, again $S$-algebraic, and
$K=\prod_{p\in S}\PGL_2(\Z_p)$, and \cite[Theorem~1.1]{Lindenstrauss2006}
can be applied in the same way after the routine passage from $\SL_2(\R)$ to
$\mathrm{PSL}_2(\R)$. We do not use this remark. This relation also links $x_t(\theta)$ with
$x_{t-\lambda}(a\theta+r)$ for $S$-units $a>0$, $r\in\Z[1/P]$ and
$\lambda=\frac12\log a$; see \eqref{r:eq-B} below.
\end{remark}

\subsection{Aligned blocks}\label{r:sec-blocks}

\begin{lemma}\label{r:lem-block-sup}
If $D_x(d)\le C\sqrt d$ for all $d$, then every block
$w=(x_c,\dots,x_{c+q-1})$ satisfies
$\sup_\theta\bigl|\sum_{i<q}w_ie(i\theta)\bigr|\le(1+4\pi)Cq^{3/4}$.
\end{lemma}

\begin{proof}
Let $Q=\lfloor\sqrt q\rfloor$ and, by Dirichlet, pick $1\le d\le Q$ with
$\beta:=\dist{d\theta}\le1/(Q+1)<q^{-1/2}$. Split the sum by residue
classes $i\equiv c'\pmod d$. On a class, $\sum_jw_{c'+jd}e((c'+jd)\theta)$
is $e(c'\theta)$ times $\sum_{j<J}w_{c'+jd}e(\pm j\beta)$ with $J\le q/d+1$.
Partial sums of $w$ along the class are progression sums of $x$, bounded by
$C\sqrt d$, so summation by parts bounds the class sum by
$C\sqrt d(1+2\pi J\beta)$. Summing over the $d$ classes,
\[
  \Bigl|\sum_{i<q}w_ie(i\theta)\Bigr|\le C\sqrt d\,(d+2\pi(q+d)\beta)
  \le Cq^{1/4}(\sqrt q+4\pi\sqrt q). \qedhere
\]
\end{proof}

\begin{proof}[Proof of \cref{cor:aligned-blocks}]
Let $P_N(\theta)=\sum_{n<N}x_ne(n\theta)$ and fix a sequence $N_i\to\infty$
along which $\abs{P_{N_i}}^2d\theta/N_i$ converges weakly to a probability
$\mu$. By \cref{r:lem-spectral} $\mu$ satisfies \eqref{r:eq-moment}, and by
\cref{thm:rigidity-finite} there is a compact $D_S$-transversal $F$ with
$a=\mu(F)>0$. Put $A_0=1+4\pi$, $c=a/(4A_0^2C^2)$ and $\rho=a/32$. These
depend only on $x$, $C$ and $S$ (through the fixed choices of $\mu$ and $F$).

For $q=1$ the assertion holds because at least one ball is needed and $c\le1$.
Fix $q\ge2$ with prime factors in $S$ and $b\ge0$. The compact sets
$F+j/q$, $0\le j<q$, are pairwise disjoint because $j/q\in D_S$; let
$2\delta>0$ be the least distance between two of them and let $U_q$ be the
open $\delta/2$-neighbourhood of $F$. If $\theta,\theta'\in U_q$ and
$q\theta=q\theta'$, then $\theta'=\theta+j/q$ and $F+j/q$ comes within
$\delta$ of $F$, so $j=0$. Thus multiplication by $q$ is injective on $U_q$,
and for every nonnegative $g$ on $\T$,
\begin{equation}\label{r:eq-injective}
  \int_{U_q}g(q\theta)\,d\theta\le\frac1q\int_{\T}g(t)\,dt .
\end{equation}

Suppose the blocks $w_j$ lie in the union of $M$ Hamming balls of radius
$\rho q$. In each ball containing a block choose one block in it as
representative; every block is within Hamming distance $2\rho q$ of the
representative of a ball containing it. For each $i$ let
$\Lambda_i=\lfloor(N_i-b)/q\rfloor$, $N_i'=\Lambda_iq$ and
$\tilde P_i(\theta)=\sum_{n<N_i'}x_{b+n}e(n\theta)$. Then
$\|\,\abs{P_{N_i}}-\abs{\tilde P_i}\,\|_2^2\le b+q$, so
$\abs{\tilde P_i}^2d\theta/N_i'$ also converges weakly to $\mu$. Let $Q_i$ be
the polynomial obtained by replacing each block $w_j$, $j<\Lambda_i$, by its
representative. At most $2\rho N_i'$ coefficients change, each by at most
$2$, so $\|\tilde P_i-Q_i\|_2\le\sqrt{8\rho N_i'}$.

Group the blocks by representative: with $\mathcal W$ the set of
representatives ($\abs{\mathcal W}\le M$),
\[
  Q_i(\theta)=\sum_{w\in\mathcal W}P_w(\theta)R_w(q\theta),\qquad
  P_w(\theta)=\sum_{k<q}w_ke(k\theta),\quad R_w(t)=\sum_{j<\Lambda_i:\ w_j\mapsto w}e(jt).
\]
By Cauchy--Schwarz, \cref{r:lem-block-sup}, \eqref{r:eq-injective} and
$\sum_w\|R_w\|_2^2=\Lambda_i$,
\[
  \frac1{N_i'}\int_{U_q}\abs{Q_i}^2d\theta
  \le\frac{MA_0^2C^2q^{3/2}}{\Lambda_iq}\sum_w\int_{U_q}\abs{R_w(q\theta)}^2d\theta
  \le\frac{MA_0^2C^2}{\sqrt q}.
\]
By the triangle inequality in $L^2(U_q)$ and the weak convergence on the open
set $U_q\supset F$,
\[
  \sqrt a\le\sqrt{\mu(U_q)}\le\liminf_i\Bigl(\frac1{N_i'}\int_{U_q}\abs{\tilde P_i}^2\Bigr)^{1/2}
  \le A_0C\sqrt M\,q^{-1/4}+\sqrt{8\rho}.
\]
As $\sqrt{8\rho}=\sqrt a/2$, this gives $M\ge a\sqrt q/(4A_0^2C^2)=c\sqrt q$.
\end{proof}

The proof uses no stationarity or unique ergodicity of the orbit closure
of $x$; one weak limit $\mu$ and one transversal $F$ serve all $q$ and $b$.

\subsection{A conjecture and conditional results}\label{r:sec-cond}

\Cref{thm:rigidity-finite} is too weak for applications to multiplicative
functions in two ways: it concerns translations only, and the prime set
is fixed. Here we formulate the needed extension, prove what follows from
it, and state exactly what is missing.

From now on let $H=\mathrm{PSL}_2(\R)$, $\Gamma_0=\mathrm{PSL}_2(\Z)$ and
$X=H/\Gamma_0$ (the same space as before, with the same flow), and let
$\Gamma=\PGL_2^+(\Q)$, embedded in $H$ by scaling to determinant one. For
$g\in\Gamma$ let $D(g)$ be the determinant of a primitive integral
representative; $D$ is a positive integer, $D(g^{-1})=D(g)$, $D$ is invariant
under multiplication by $\Gamma_0$ on either side, and only finitely many
cosets $g\Gamma_0$ have $D(g)\le R$. As in \cref{r:sec-recurrence}, the set of
pairs $(h\Gamma_0,hg\Gamma_0)$ with $D(g)$ in a fixed bounded set is closed.
For $\gamma\in\SL_2(\Q)$ with least denominator $b$ one has $D(\gamma)=b^2$,
so this relation contains the determinant-one rational Hecke relation for all
primes, together with the correspondences $T_n$ of non-square degree $n$.

\begin{definition}\label{r:def-proj-recurrent}
An $A$-invariant probability $\nu$ on $X$ is \emph{projectively Hecke
recurrent} if for every Borel $B$ with $\nu(B)>0$, for $\nu$-a.e.\
$h\Gamma_0\in B$ and every $R$, there is $g\in\Gamma$ with $D(g)>R$ and
$hg\Gamma_0\in B$.
\end{definition}

\begin{hypothesis}[Projective Hecke rigidity]\label{hyp:hecke}
Let $\nu$ be an $A$-invariant probability on $X$ almost all of whose
$A$-ergodic components have positive entropy. If $\nu$ is projectively Hecke
recurrent, then $\nu=m_X$.
\end{hypothesis}

\begin{remark}[What is missing]\label{r:rem-missing}
For a finite set of primes the analogue of \cref{hyp:hecke} is
\cref{r:thm-lindenstrauss} (see \cref{r:rem-projective-finite}). The
relation in \cref{hyp:hecke} involves all primes at once; the corresponding
group, the restricted product $\PGL_2(\mathbb A_f)$, is not $S$-algebraic, so
\cite[Theorem~1.1]{Lindenstrauss2006} and \cite[Theorem~7.1]{Lindenstrauss2006}
do not apply as stated. Lindenstrauss remarks \cite[p.~200]{Lindenstrauss2006}
that \cite[Theorem~7.6]{Lindenstrauss2006} is the only place in the proof of
\cite[Theorem~7.1]{Lindenstrauss2006} where $S$-algebraicity is used, and in our
reading of the argument that theorem would be needed in the present situation
only on $\Gamma_0\backslash\mathrm{PSL}_2(\R)$, with trivial auxiliary group,
where it holds (this is our inference, not a statement of
\cite{Lindenstrauss2006}). Sections~2--6 of \cite{Lindenstrauss2006} are formulated for general
locally compact leaf spaces, and the countable leaf space
$\Gamma_0\backslash\Gamma$ with metric $\log D(gg'^{-1})$ has the required
properties (finite balls, transitive isometries, product charts, and
embedded leaves almost everywhere). \textbf{The unproved step is the
extension of \cite[Theorem~7.1]{Lindenstrauss2006}, through the shearing
argument of its Section~7, to this non-$S$-algebraic full projective rational
Hecke relation.} We have written such an argument but have not verified it
to the standard of the rest of this paper, and we use \cref{hyp:hecke} only
in this subsection, always explicitly.
\end{remark}

Let $\mathcal G$ be the group of maps $\theta\mapsto a\theta+r$ of $\R$ with
$a\in\Q_{>0}$, $r\in\Q$. A set $F\subset[0,1)$ of irrationals is
\emph{$\mathcal G$-separated} if it meets each $\mathcal G$-orbit in at most
one point; equivalently, for $\theta,\phi\in F$ and positive integers $d,e$,
\begin{equation}\label{r:eq-sep}
  d\theta\equiv e\phi\pmod1\ \Longrightarrow\ d=e\ \text{and}\ \theta=\phi .
\end{equation}
(If $\theta\ne\phi$ lie in one orbit, write $\phi=(d\theta+k)/e$ with
integers $d,e\ge1$ and $k$; then $e\phi\equiv d\theta$ with $\theta\ne\phi$,
violating \eqref{r:eq-sep}. Conversely, if $d\theta\equiv e\phi$ then
$\phi$ lies in the orbit of $\theta$, so $\phi=\theta$ by separation, and
$(d-e)\theta\in\Z$ forces $d=e$ since $\theta$ is irrational.)

\begin{conjecture}[Rational affine transversals]\label{conj:transversal}
Let $\mu$ be a probability on $\T$ satisfying \eqref{r:eq-moment}. Then
$\mu$-almost all of $\T$ is covered by countably many compact
$\mathcal G$-separated sets.
\end{conjecture}

For the next statement let $\mathcal A_N(C)$ be the set of
$x\in\{-1,1\}^N$, indexed by $1\le n\le N$, all of whose internal progression
sums of step $d$ are at most $C\sqrt d$ in absolute value, and let
$\mathcal W_N(C)\supset\mathcal A_N(C)$ be the analogous set of complex words
with $\abs{x_n}\le1$. Let $\mathcal M$ be the set of $f:\N\to\CC$ with
$\abs f\le1$ and $f(mn)=f(m)f(n)$ whenever $\gcd(m,n)=1$.

\begin{conjecture}[Uniform multiplicative orthogonality]\label{conj:uniform-orth}
For every fixed $C$,
\[
  \lim_{N\to\infty}\ \sup_{x\in\mathcal A_N(C),\ f\in\mathcal M}\
  \frac1N\Bigl|\sum_{n=1}^Nx_nf(n)\Bigr|=0,
\]
with the supremum over an empty set read as $0$.
\end{conjecture}

For a multiplicative sign function $f$, such as the Liouville function, this
would say that every endpoint word agrees with $f$ in $N/2+o(N)$ places.

\begin{proposition}\label{prop:conditional}
\begin{enumerate}[label=\textup{(\roman*)}]
\item \Cref{hyp:hecke} implies \cref{conj:transversal}.
\item \Cref{conj:transversal} implies \cref{conj:uniform-orth}, and in fact
the stronger statement with $\mathcal W_N(C)$ in place of $\mathcal A_N(C)$.
\end{enumerate}
\end{proposition}

Part (ii) is conditional on \cref{conj:transversal}. The only estimate
for multiplicative functions used in its proof is the Tur\'an--Kubilius inequality.

\begin{proof}[Proof of \textup{(i)}]
Rational points are $\mu$-null by \cref{r:lem-arc}, and normalized
restrictions of $\mu$ to Borel sets of positive measure satisfy
\eqref{r:eq-moment} with a larger constant. By the exhaustion argument at the
end of \cref{r:sec-proof} and inner regularity it therefore suffices to find
one $\mathcal G$-separated Borel set of positive $\mu$-measure.

Let $\eta$ be the geodesic limit of \cref{r:sec-limit}, a weak limit of
$\eta_{T_j}$; it is $A$-invariant, has no Haar component, and $h_\eta(T)\ge1$.
As in the proof of \cref{thm:rigidity-finite}, if $\eta$ were projectively
Hecke recurrent then so would be its normalized restriction $\eta_+$ to the
positive-entropy components, and \cref{hyp:hecke} would give $\eta_+=m_X$,
which is impossible. Negating recurrence and using countability, there are an
integer $R$ and a Borel set $B$ with $\eta(B)>0$ containing no pair
$(h\Gamma_0,hg\Gamma_0)$ with $D(g)>R$. Fix a compact $B_0\subset B$ with
$\eta(B_0)>0$.

\emph{Shifted averages.} For each integer $m>R$ choose an open
$V_m\supset B_0$ such that $V_m\times V_m$ contains no pair of height in
$(R,m]$ (compactness and closedness). \emph{Then}, using the open-set
inequality for the weak limit, choose $T_m\ge m$ from the sequence $T_j$
with
\[
  w_m(\theta)=\frac1{T_m}\int_0^{T_m}\ind_{V_m}(x_t(\theta))\,dt,\qquad
  \int w_m\,d\mu\ge\eta(B_0)/2 .
\]
For $A(\theta)=a\theta+r$ in $\mathcal G$ put $\lambda_A=\frac12\log a$ and
$g_A=a_{-\lambda_A}u_r$, which represents
$\bigl(\begin{smallmatrix}1&r\\0&a\end{smallmatrix}\bigr)\in\Gamma$. Using
$a_\lambda u_\theta a_{-\lambda}=u_{e^{2\lambda}\theta}$ and multiplying matrices,
\begin{equation}\label{r:eq-B}
  x_{t-\lambda_A}(A\theta)=a_tu_\theta g_A\Gamma_0,\qquad
  g_{A_i}^{-1}g_{A_j}=g_{A_j\circ A_i^{-1}} .
\end{equation}
Let $\mathcal B_R$ be the finite set of nonidentity $B\in\mathcal G$ with
$D(g_B)\le R$ and $B([0,1))\cap[0,1)\ne\emptyset$ (a primitive representative
$\bigl(\begin{smallmatrix}u&v\\0&w\end{smallmatrix}\bigr)$ has $uw\le R$ and
$\abs v\le u+w$). Nonidentity elements of $\mathcal G$ have no irrational
fixed points, so the graph on the irrationals of $[0,1)$ joining $\phi$ to
$B\phi$ ($B\in\mathcal B_R\cup\mathcal B_R^{-1}$, $B\phi\in[0,1)$) has no loops
and degree at most $\Delta=2\abs{\mathcal B_R}$. It has a Borel proper colouring
with $\Delta+1$ colours (\cite[Proposition~4.6]{KST1999}; directly: let
$Y_n$ be the set of $\phi$ for which the $n$-th rational interval is the first
one containing $\phi$ and none of its neighbours, and colour
$Y_1,Y_2,\dots$ in turn greedily). Choose a colour class $C_m$ maximizing
$\int_{C_m}w_m\,d\mu$, and let $f_m=\ind_{C_m}w_m$, extended by $0$ to $\R$.
Then $0\le f_m\le1$ and $\int f_m\,d\mu\ge c:=\eta(B_0)/(2\Delta+2)$.

Let $A_1,\dots,A_k\in\mathcal G$ be distinct, and let $m$ exceed all heights
$D(g_{A_j\circ A_i^{-1}})$. For irrational $\theta$ and every $t$,
\begin{equation}\label{r:eq-C}
  \sum_{i=1}^k\ind_{C_m}(A_i\theta)\,\ind_{V_m}\bigl(x_{t-\lambda_{A_i}}(A_i\theta)\bigr)\le1 .
\end{equation}
Indeed the points $A_i\theta$ are distinct. If the terms $i\ne j$ both equal
$1$, then by \eqref{r:eq-B} the two points of $V_m$ are related by
$g_{A_j\circ A_i^{-1}}$; its height is not in $(R,m]$, so it is at most $R$,
and then $A_j\circ A_i^{-1}\in\mathcal B_R$ joins the two points $A_i\theta$,
$A_j\theta$ of $C_m\subset[0,1)$, contradicting the colouring. Integrating
\eqref{r:eq-C} over $0\le t\le T_m$ and comparing $[-\lambda,T_m-\lambda]$
with $[0,T_m]$,
\begin{equation}\label{r:eq-D}
  \sum_{i=1}^kf_m(A_i\theta)\le1+\frac2{T_m}\sum_{i=1}^k\abs{\lambda_{A_i}} .
\end{equation}

\emph{Extraction.} Regard $\mu$ as a measure on $[0,1)\subset\R$ and let
$\tilde\mu=\sum_{A\in\mathcal G}c_AA_*\mu$ with $c_A>0$ summable. Every
$A\in\mathcal G$ preserves the measure class of $\tilde\mu$, so
$v\mapsto v\circ A$ is weak-star continuous on $L^\infty(\tilde\mu)$. A
subsequence of $f_m$ converges weak-star to $f$ with $0\le f\le1$,
$\int f\,d\mu\ge c$ and $f=0$ a.e.\ off $[0,1)$. Letting $m\to\infty$ in
\eqref{r:eq-D}, for every finite tuple of distinct $A_i$,
$\sum_if(A_i\theta)\le1$ for $\tilde\mu$-a.e.\ $\theta$. Let $Z$ be a
$\mathcal G$-invariant $\tilde\mu$-conull set of irrationals on which all these
countably many inequalities hold. The set $E=Z\cap\{f>c/2\}$ has
$\mu(E)\ge c/2$ and meets each $\mathcal G$-orbit in fewer than $2/c$ points.
Ranking the points of each orbit in $E$ by their order in $[0,1)$ (a Borel
function, since $\mathcal G$ is countable and acts freely on irrationals),
some rank class is a $\mathcal G$-separated Borel set of positive measure.
\end{proof}

For the proof of (ii) we need a dilation identity. For $y\in\ell^2(\Z)$ write
$\hat y(t)=\sum_ny_ne(nt)$ and $(D_dy)_n=y_{dn}$.

\begin{lemma}\label{r:lem-dilation}
Let $F$ be a compact $\mathcal G$-separated set and $\mathcal D$ a finite set
of positive integers. There is an open $U\supset F$ such that each
$d\in\mathcal D$ is injective on $U$ and the sets $dU$, $d\in\mathcal D$, are
pairwise disjoint. For such $U$, every $y\in\ell^2(\Z)$ with $\hat y$
supported in $U$ and all complex $c_d$ satisfy
\begin{equation}\label{r:eq-E}
  \Bigl\|\sum_{d\in\mathcal D}c_dD_dy\Bigr\|_2^2=\Bigl(\sum_{d\in\mathcal D}\frac{\abs{c_d}^2}d\Bigr)\|y\|_2^2 .
\end{equation}
\end{lemma}

\begin{proof}
By \eqref{r:eq-sep} the compact sets $dF$, $d\in\mathcal D$, are pairwise
disjoint, and $F\cap(F+j/d)=\emptyset$ for $0<j<d$. By compactness both
properties persist on a small neighbourhood, as in the proof of
\cref{cor:aligned-blocks}. For finitely supported $y$ one checks directly that
$\widehat{D_dy}(t)=d^{-1}\sum_{j<d}\hat y((t+j)/d)$; both sides are bounded
operators on $L^2$, so the identity holds for all $y\in\ell^2$. If $\hat y$
vanishes off $U$, at most one term is nonzero for each $t$, so
$\|D_dy\|_2^2=d^{-2}\int_{dU}\abs{\hat y(\theta_t)}^2dt=\|y\|_2^2/d$ by the
change of variables $t=d\theta$, and the $D_dy$ are orthogonal because their
Fourier transforms have disjoint supports $dU$.
\end{proof}

\begin{proof}[Proof of \textup{(ii)}]
Suppose the strengthened statement fails. Then there are $\delta_0>0$,
lengths $N\to\infty$ along a sequence, words $x=x^{(N)}\in\mathcal W_N(C)$ and
$f=f_N\in\mathcal M$ with $\abs{\sum_{n\le N}x_nf(n)}\ge\delta_0N$. Extend $x$
by zero to $\Z$. Passing to a subsequence, $\abs{\hat x}^2dt/N$ converges
weakly to a measure $\mu$ of mass at most $1$. By \cref{r:lem-spectral} it
satisfies \eqref{r:eq-moment} with $K_0=2\pi^2C^2$; we may assume
$\mu\ne0$, for otherwise $\|x\|_2=o(\sqrt N)$ and Cauchy--Schwarz contradicts
the choice of $x$.

Fix $\eps>0$. By \cref{conj:transversal} applied to $\mu/\mu(\T)$ (and
rational points being null) there are pairwise disjoint compact
$\mathcal G$-separated sets $F_1,\dots,F_J$ with
$\mu(\T\setminus\bigcup F_j)\le\eps^2$. \emph{With $J$ fixed}, choose a
finite set of primes $\mathcal P$ with $\Lambda=\sum_{p\in\mathcal P}1/p$ so
large that $J(2\sqrt\Lambda+2)/\Lambda<\eps$. Then choose pairwise disjoint
open $U_j\supset F_j$ as in \cref{r:lem-dilation} with $\mathcal D=\mathcal P$,
and smooth $\psi_j:\T\to[0,1]$ supported in $U_j$ with $\psi_j=1$ on $F_j$.
Define $y_j$ by $\hat y_j=\psi_j\hat x$, so $y_j=x*\kappa_j$ with $\kappa_j$ the
rapidly decreasing Fourier coefficients of $\psi_j$, and $\|y_j\|_2\le\sqrt N$.
Since $0\le1-\sum_j\psi_j\le\ind_{\T\setminus\bigcup F_j}$,
\[
  \limsup\frac1N\Bigl\|x-\sum_jy_j\Bigr\|_2^2
  =\int\Bigl(1-\sum_j\psi_j\Bigr)^2d\mu\le\eps^2 .
\]
For $n\notin[1,N]$ at distance $s$ from $[1,N]$,
$\abs{y_{j,n}}\le\sum_{\abs k\ge s}\abs{\kappa_j(k)}$; these tails are square
summable, so $\|\ind_{\Z\setminus[1,N]}y_j\|_2=O_{\psi_j}(1)$.

Fix $j$, write $y=y_j$, $z=\ind_{[1,N]}y$ and $\omega(n)=\#\{p\in\mathcal P:p\mid n\}$.
Counting multiples,
\[
  \sum_{n\le N}(\omega(n)-\Lambda)^2\le N\Lambda+2\Lambda\abs{\mathcal P},\qquad
  \sum_{n\le N}\#\{p\in\mathcal P:p^2\mid n\}^2\le N\Bigl(s+s^2\Bigr)\le N,
\]
where $s=\sum_p p^{-2}<1/2$; the first is the Tur\'an--Kubilius computation.
Now
\[
  \Lambda\sum_nz_nf(n)=\sum_nz_nf(n)\omega(n)+\sum_nz_nf(n)(\Lambda-\omega(n)),
\]
and by Cauchy--Schwarz the second sum is at most
\[
  \|z\|_2\sqrt{N\Lambda+O_{\mathcal P}(1)}\le N\sqrt{\Lambda+o(1)} .
\]
The first equals $\sum_{p\in\mathcal P}\sum_mz_{pm}f(pm)$. Replacing $f(pm)$
by $f(p)f(m)$ is exact unless $p\mid m$, in which case $p^2\mid pm$; by
Cauchy--Schwarz and the second count the total change is at most
$2\|z\|_2\sqrt N\le2N$. What remains is
\[
  \sum_{m\le N}f(m)\sum_{p\in\mathcal P}f(p)z_{pm},
\]
which is at most $\sqrt N\,\|\sum_pf(p)D_pz\|_2$. By \eqref{r:eq-E} and the
tail bound,
$\|\sum_pf(p)D_pz\|_2\le\|\sum_pf(p)D_py\|_2+\sum_p\|D_p(y-z)\|_2\le\sqrt{\Lambda N}+O_{\mathcal P,\psi_j}(1)$.
Collecting terms, uniformly in $f\in\mathcal M$,
\[
  \limsup_N\frac1N\Bigl|\sum_{n\le N}y_{j,n}f(n)\Bigr|\le\frac{2\sqrt\Lambda+2}\Lambda .
\]
Finally
$\frac1N\abs{\sum_{n\le N}x_nf(n)}\le\frac1{\sqrt N}\|x-\sum_jy_j\|_2+\sum_j\frac1N\abs{\sum_{n\le N}y_{j,n}f(n)}$,
whose $\limsup$ is at most $\eps+J(2\sqrt\Lambda+2)/\Lambda<2\eps$. Taking
$\eps<\delta_0/2$ gives a contradiction.
\end{proof}

\begin{remark}[Why finite prime sets do not suffice]\label{r:rem-finite-insufficient}
In the proof of (ii) the number $J$ of pieces is fixed by $\mu$ and $\eps$
\emph{before} the prime set $\mathcal P$ is chosen, and the saving
$J/\sqrt\Lambda$ requires $\Lambda=\sum_{p\in\mathcal P}1/p\to\infty$. A finite-prime
input, whether \cref{thm:rigidity-finite} or its projective form in
\cref{r:rem-projective-finite}, only produces pieces adapted to a fixed $S$,
with no control on their number as $S$ grows; and translations alone never
give the disjointness of the images $pU$, $qU$ in \cref{r:lem-dilation},
which is a statement about the affine relation $p\theta\equiv q\phi$. This is why the proof uses \cref{hyp:hecke} for all primes at once.
\end{remark}

\begin{remark}\label{r:rem-cond-variants}
Under \cref{conj:transversal} the proof of (ii) also shows that every weak
limit of $\abs{\hat v_N}^2dt/N$, where $v_N$ is the restriction to $[1,N]$ of
an arbitrary $f_N\in\mathcal M$, gives zero mass to every compact
$\mathcal G$-separated set, and so is mutually singular with every measure
satisfying \eqref{r:eq-moment}. For a single point the conclusion of (ii) is
consistent with the theorem of Daboussi and Delange \cite{DaboussiDelange}.
Replacing $f(n)$ by $f(an+b)$ for fixed $a\ge1$ and $0\le b\le BN$ reduces to
the stated case by placing $x_n$ at position $an+b$, which does not change
$C$.
\end{remark}

\section{Computations and formal verification}\label{sec:verification}

\noindent The proofs of Theorems~A--D and the arc estimates in
\cref{sec:arc-tests} are independent of the computations. The
\href{https://github.com/DevSingh05/math/tree/0ac8f8106dccb42c01ca2364d17ea5b4011518e4/erdos-177}{supplement}~\cite{SinghVerification}
contains the Lean proofs of selected finite lemmas, a Python script
and instructions for reproducing the checks.

\subsection{Finite lemmas in Lean}
The formalizations use only the standard library of Lean~4.28.0.
They work over $\N$ and $\Z$, clearing denominators for rational data.
\begin{itemize}[leftmargin=1.5em]
\item \href{https://github.com/DevSingh05/math/blob/0ac8f8106dccb42c01ca2364d17ea5b4011518e4/erdos-177/Lean/Refine.lean}{\texttt{Refine}} proves
 $(\sum_{i=1}^n x_i)^2\le n\sum_{i=1}^n x_i^2$ for $x_i\in\N$
 and the implication $t\le A+u,\ u^2\le tB\Rightarrow t\le2A+4B$.
 These are the algebraic steps in the diameter bound in Part~I.
\item \href{https://github.com/DevSingh05/math/blob/0ac8f8106dccb42c01ca2364d17ea5b4011518e4/erdos-177/Lean/Pruning.lean}{\texttt{Pruning}} proves the
 overloaded-bin estimate used in \cref{thm:vector-measure}.
 From $2r\le T+2e$ it deduces $T\,r\,\ind[r>T]\le4e^2$ and sums
 the bound over bins and thresholds.
\item \href{https://github.com/DevSingh05/math/blob/0ac8f8106dccb42c01ca2364d17ea5b4011518e4/erdos-177/Lean/Local.lean}{\texttt{Local}} treats the quadratic law in
 \cref{v:prop:quadratic} for rational coefficients. It proves nonnegativity,
 invariance under permutation, consistency under deletion of a site and
 the pair-correlation identity.
\item \href{https://github.com/DevSingh05/math/blob/0ac8f8106dccb42c01ca2364d17ea5b4011518e4/erdos-177/Lean/Defects.lean}{\texttt{Defects}} checks the
 auxiliary law on sets of at most two flips in the proof of
 \cref{thm:local-laws}. It verifies nonnegativity, total mass, the
 deletion identities and the two-site expectation. The subsequent
 mixture and integration over the base process are outside the formalization.
\item \href{https://github.com/DevSingh05/math/blob/0ac8f8106dccb42c01ca2364d17ea5b4011518e4/erdos-177/Lean/Dyadic.lean}{\texttt{Dyadic}} proves the weighted
 summation inequality used after the pigeonhole argument in the proof of
 \cref{thm:lower-bound-local}.
\end{itemize}
The five files contain $29$ theorem declarations.
For the $20$ results listed in the supplement's axiom check,
Lean reports only axioms from the set
$\{\texttt{propext},\texttt{Classical.choice},\texttt{Quot.sound}\}$.
The independent kernel implementation \texttt{nanoda} rechecked all
$1{,}769$ declarations in the exported environment.

\subsection{Finite checks in Python}
The script \href{https://github.com/DevSingh05/math/blob/0ac8f8106dccb42c01ca2364d17ea5b4011518e4/erdos-177/Checks/validate.py}{\texttt{validate.py}}
requires Python~3.10 or later and uses only the standard library.
For small denominators it compares the centres and radii of the arcs
on the two sides of \eqref{eq:c-dilation-identity} and in the dilation
step of \cref{lem:c-dilation}, using exact rational arithmetic.
For $1\le m\le79$ and each reduced $a_*/q\in[0,1)$ with $q\le34$,
it checks that the reduced denominator of $w/m-a_*/q$ depends only
on $w\bmod\gcd(m,q)$ when $\gcd(w,m)=1$.
For the auxiliary law in \cref{sec:v:local-proof}, the script takes
$p=1/100$ and $b_{ij}=p^2+\ind[3\mid i+j]/1000$ and checks consistency
under restriction to every subset of $\Z\cap[0,n)$ for $0\le n\le8$.

For the root average in the proof of \cref{v:lem:lifts}, the script fixes
$T=\sqrt{2}/3$ and tests all $1\le d,q\le59$ in floating-point arithmetic.
The \href{https://github.com/DevSingh05/math/blob/0ac8f8106dccb42c01ca2364d17ea5b4011518e4/erdos-177/Checks/Results.txt}{reference run}
gave a maximum relative error of $3.7\times10^{-11}$ over these $3{,}481$ cases.

\begingroup
\small
\subsection*{Acknowledgement}
AI tools like Astra were used in the computation and drafting of the paper.\par
\endgroup

\clearpage
\raggedbottom
\bibliographystyle{amsplain}
\bibliography{refs,sections/refs-vector,sections/refs-rigidity}

\providecommand{\bysame}{\leavevmode\hbox to3em{\hrulefill}\thinspace}
\providecommand{\MR}{\relax\ifhmode\unskip\space\fi MR }
\providecommand{\MRhref}[2]{%
  \href{http://www.ams.org/mathscinet-getitem?mr=#1}{#2}
}
\providecommand{\href}[2]{#2}
\begin{thebibliography}{10}

\bibitem{Beck2017}
J.~Beck, \emph{A discrepancy problem: balancing infinite dimensional vectors},
  Number Theory---Diophantine Problems, Uniform Distribution and Applications,
  Springer, Cham, 2017, pp.~61--82.

\bibitem{BeckSpencer1984}
J.~Beck and J.~Spencer, \emph{Well-distributed 2-colorings of integers relative
  to long arithmetic progressions}, Acta Arith. \textbf{43} (1984), no.~3,
  287--294.

\bibitem{Bloom177}
T.~F. Bloom, \emph{Erd{\H{o}}s {P}roblem \#177},
  \url{https://www.erdosproblems.com/177}, Last edited 20 December 2026;
  accessed 27 December 2026.

\bibitem{BSW}
A.~Borichev, M.~Sodin, and B.~Weiss, \emph{Spectra of stationary processes on
  {$\mathbb Z$}}, 50 Years with {H}ardy Spaces, Oper. Theory Adv. Appl., vol.
  261, Birkh\"auser/Springer, Cham, 2018, arXiv:1701.03407, pp.~141--157.

\bibitem{BGS}
J.~Bourgain, A.~Gamburd, and P.~Sarnak, \emph{Generalization of {S}elberg's
  {$\frac{3}{16}$} theorem and affine sieve}, Acta Math. \textbf{207} (2011),
  no.~2, 255--290.

\bibitem{BourgainKontorovich}
J.~Bourgain and A.~Kontorovich, \emph{On {Z}aremba's conjecture}, Ann. of Math.
  (2) \textbf{180} (2014), no.~1, 137--196, arXiv:1107.3776.

\bibitem{BSZ}
J.~Bourgain, P.~Sarnak, and T.~Ziegler, \emph{Disjointness of {M}oebius from
  horocycle flows}, From {F}ourier Analysis and Number Theory to {R}adon
  Transforms and Geometry, Dev. Math., vol.~28, Springer, New York, 2013,
  pp.~67--83.

\bibitem{DaboussiDelange}
H.~Daboussi and H.~Delange, \emph{On multiplicative arithmetical functions
  whose modulus does not exceed one}, J. London Math. Soc. (2) \textbf{26}
  (1982), no.~2, 245--264.

\bibitem{DavisArcMass}
C.~Davis, \emph{Fourier mass in every arc for a finite sign word},
  \href{https://itsdavis.com/solved-conjectures/}{Solved-conjectures
  collection}, issue \#1346,
  \href{https://github.com/1337isnot1337/solved-conjectures/blob/19f8714f5ed506475194cf7ad2372417f972e8fc/research/erdos-177-discrepancy/arc-mass.md}{\texttt{arc-mass.md}},
  commit \texttt{19f8714f5}, 2026, Dated 27 December 2026. The note credits
  {OpenAI Codex} with the derivation.

\bibitem{DavisRational}
\bysame, \emph{A lower bound for the dimension of aligned blocks, and
  {R}ational translates and approximate block dimension (unreviewed drafts)},
  \href{https://itsdavis.com/solved-conjectures/}{Solved-conjectures
  collection}, issue \#1346,
  \href{https://github.com/1337isnot1337/solved-conjectures/blob/c8ee57fbebc8e98f8f20b79a2f6a4168710dae77/research/erdos-177-discrepancy/BLOCKS.md}{\texttt{BLOCKS.md}}
  (\texttt{c8ee57fbe}) and
  \href{https://github.com/1337isnot1337/solved-conjectures/blob/b477e801e4749d6a256cd3a1a571ff78faf7f231/research/erdos-177-discrepancy/RATIONAL.md}{\texttt{RATIONAL.md}}
  (\texttt{b477e801e}), 2026, Dated 12 December 2026.

\bibitem{DavisCollection}
\bysame, \emph{Solved-conjectures collection: {E}rd{\H{o}}s problem 177
  (entropy, finite counting, fixed-step and orthogonality pages)},
  \url{https://itsdavis.com/solved-conjectures/}, results page
  \url{https://itsdavis.com/solved-conjectures/results/erdos-177-discrepancy/},
  2026, Research commits dated 11 December 2026; accessed 27 December 2026.

\bibitem{DavisVectorDraft}
\bysame, \emph{The square-root bound for unit vectors (unreviewed working
  draft)}, \href{https://itsdavis.com/solved-conjectures/}{Solved-conjectures
  collection}, issue \#1346,
  \href{https://github.com/1337isnot1337/solved-conjectures/tree/2e8c41a7e1565e0fb4b33a188638fb5485cfe781/research/erdos-177-discrepancy/endpoint}{vector
  draft and supporting files}, commit \texttt{2e8c41a7e}, 2026, Dated 12
  December 2026.

\bibitem{EFS}
M.~Einsiedler, L.~Fishman, and U.~Shapira, \emph{Diophantine approximations on
  fractals}, Geom. Funct. Anal. \textbf{21} (2011), no.~1, 14--35,
  arXiv:0908.2350.

\bibitem{ALR}
E.~H. el~Abdalaoui, M.~Lema{\'n}czyk, and T.~de~la Rue, \emph{On spectral
  disjointness of powers for rank-one transformations and {M}\"obius
  orthogonality}, J. Funct. Anal. \textbf{266} (2014), no.~1, 284--317,
  arXiv:1301.0134.

\bibitem{AbdalaouiNerurkar}
E.~H. el~Abdalaoui and M.~Nerurkar, \emph{Sarnak's {M}\"obius disjointness for
  dynamical systems with singular spectrum and dissection of {M}\"obius flow},
  arXiv:2006.07646v2, 2026, v1 2020, v2 30 July 2026; not refereed.

\bibitem{Erdos1966}
P.~Erd{\H{o}}s, \emph{Remarks on number theory. {V}. {E}xtremal problems in
  number theory. {II}}, Mat. Lapok \textbf{17} (1966), 135--155, MR 0217038.

\bibitem{Erdos1973}
\bysame, \emph{Problems and results on combinatorial number theory}, A Survey
  of Combinatorial Theory ({P}roc. {I}nternat. {S}ympos., {C}olorado {S}tate
  {U}niv., {F}ort {C}ollins, {C}olo., 1971), North-Holland, Amsterdam, 1973, MR
  0360509, pp.~117--138.

\bibitem{ErdosGraham1979}
P.~Erd{\H{o}}s and R.~L. Graham, \emph{Old and new problems and results in
  combinatorial number theory: van der {W}aerden's theorem and related topics},
  Enseign. Math. (2) \textbf{25} (1979), 325--344, MR 0570317.

\bibitem{ErdosGraham1980}
\bysame, \emph{Old and new problems and results in combinatorial number
  theory}, Monographies de L'Enseignement Math\'ematique, vol.~28, Universit\'e
  de Gen\`eve, 1980, MR 0592420.

\bibitem{Estermann1961}
T.~Estermann, \emph{On {K}loosterman's sum}, Mathematika \textbf{8} (1961),
  83--86.

\bibitem{Hensley1992}
D.~Hensley, \emph{Continued fraction {C}antor sets, {H}ausdorff dimension, and
  functional analysis}, J. Number Theory \textbf{40} (1992), no.~3, 336--358.

\bibitem{Hofbauer1992}
F.~Hofbauer, \emph{Hausdorff and conformal measures for expanding piecewise
  monotonic maps of the interval}, Studia Math. \textbf{103} (1992), no.~2,
  191--206.

\bibitem{Ivaj1}
{Ivaj1}, \emph{Progression discrepancy at the square-root scale: prediction,
  rounding and exact signed copies},
  \href{https://github.com/Ivaj1/erdos-177-discrepancy/blob/fb120c277bce065bb4077b1c65311b2f1f3c3604/docs/endpoint.tex}{\texttt{Ivaj1/erdos-177-discrepancy},
  technical note}, commit \texttt{fb120c277}, 2026, Dated 24 December 2026.

\bibitem{IwaniecKowalski}
H.~Iwaniec and E.~Kowalski, \emph{Analytic number theory}, Amer. Math. Soc.
  Colloq. Publ., vol.~53, Amer. Math. Soc., Providence, RI, 2004.

\bibitem{Jacobs1963}
K.~Jacobs, \emph{Ergodic decomposition of the {K}olmogoroff--{S}inai
  invariant}, Ergodic Theory ({P}roc. {I}nternat. {S}ympos., {T}ulane {U}niv.,
  {N}ew {O}rleans, {L}a., 1961), Academic Press, New York, 1963, pp.~173--190.

\bibitem{JordanSahlsten}
T.~Jordan and T.~Sahlsten, \emph{Fourier transforms of {G}ibbs measures for the
  {G}auss map}, Math. Ann. \textbf{364} (2016), no.~3-4, 983--1023,
  arXiv:1312.3619.

\bibitem{Katai1986}
I.~K{\'a}tai, \emph{A remark on a theorem of {H}. {D}aboussi}, Acta Math.
  Hungar. \textbf{47} (1986), no.~1-2, 223--225.

\bibitem{Kaufman1980}
R.~Kaufman, \emph{On the theorem of {J}arn\'ik and {B}esicovitch}, Acta Arith.
  \textbf{39} (1981), no.~3, 265--267.

\bibitem{KST1999}
A.~S. Kechris, S.~Solecki, and S.~Todorcevic, \emph{Borel chromatic numbers},
  Adv. Math. \textbf{141} (1999), no.~1, 1--44.

\bibitem{Khinchin}
A.~Ya. Khinchin, \emph{Continued fractions}, University of Chicago Press,
  Chicago, 1964, Translated from the third Russian edition.

\bibitem{Korsky2026}
S.~Korsky, \emph{The sharp exponent for arithmetic progression discrepancy},
  Hexagon preprint 2612.00414v1,
  \url{https://hexagonmath.org/pdf/2612.00414v1}, 2026, Dated 3 December 2026.

\bibitem{Lindenstrauss2006}
E.~Lindenstrauss, \emph{Invariant measures and arithmetic quantum unique
  ergodicity}, Ann. of Math. (2) \textbf{163} (2006), no.~1, 165--219.

\bibitem{LMW}
E.~Lindenstrauss, A.~Mohammadi, and Z.~Wang, \emph{Effective equidistribution
  for some one parameter unipotent flows}, Ann. of Math. (2) \textbf{204}
  (2026), no.~2, 603--740, arXiv:2211.11099.

\bibitem{Lubotzky}
A.~Lubotzky, \emph{Expander graphs in pure and applied mathematics}, Bull.
  Amer. Math. Soc. (N.S.) \textbf{49} (2012), no.~1, 113--162, arXiv:1105.2389.

\bibitem{MageeOhWinter}
M.~Magee, H.~Oh, and D.~Winter, \emph{Uniform congruence counting for
  {S}chottky semigroups in {${\rm SL}_2(\mathbf Z)$}}, J. Reine Angew. Math.
  \textbf{753} (2019), 89--135, arXiv:1601.03705.

\bibitem{Mahler1946}
K.~Mahler, \emph{On lattice points in {$n$}-dimensional star bodies. {I}.
  {E}xistence theorems}, Proc. Roy. Soc. London Ser. A \textbf{187} (1946),
  151--187.

\bibitem{MauldinUrbanski1996}
R.~D. Mauldin and M.~Urba{\'n}ski, \emph{Dimensions and measures in infinite
  iterated function systems}, Proc. London Math. Soc. (3) \textbf{73} (1996),
  no.~1, 105--154.

\bibitem{QueffelecRamare}
M.~Queff{\'e}lec and O.~Ramar{\'e}, \emph{Analyse de {F}ourier des fractions
  continues \`a quotients restreints}, Enseign. Math. (2) \textbf{49} (2003),
  no.~3-4, 335--356.

\bibitem{Roth1964}
K.~F. Roth, \emph{Remark concerning integer sequences}, Acta Arith. \textbf{9}
  (1964), 257--260.

\bibitem{Siegel1945}
C.~L. Siegel, \emph{A mean value theorem in geometry of numbers}, Ann. of Math.
  (2) \textbf{46} (1945), 340--347.

\bibitem{SinghVerification}
D.~P. Singh, \emph{Square-root progression discrepancy: verification files},
  {Lean} and {Python} source code,
  \href{https://github.com/DevSingh05/math/tree/0ac8f8106dccb42c01ca2364d17ea5b4011518e4/erdos-177}{\texttt{github.com/DevSingh05/math}},
  directory \texttt{erdos-177}, commit \texttt{0ac8f8106dcc}, 2026.

\bibitem{TaoEDP}
T.~Tao, \emph{The {E}rd{\H{o}}s discrepancy problem}, Discrete Anal. (2016),
  Paper No. 1, 27 pp., arXiv:1509.05363.

\bibitem{Weil1948}
A.~Weil, \emph{On some exponential sums}, Proc. Nat. Acad. Sci. U.S.A.
  \textbf{34} (1948), 204--207.

\end{thebibliography}

\end{document}